\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{array,booktabs,tabularx}
\usepackage{cite}
\usepackage{xcolor}
\definecolor{referenceblue}{RGB}{0,0,153}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=referenceblue]{hyperref}
\numberwithin{equation}{section}
\hypersetup{
  pdftitle={The Permanent Minimum for Zero-Diagonal Doubly Stochastic Matrices},
  pdfauthor={Yair Lavi}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[1]
\title{The Permanent Minimum for Zero-Diagonal Doubly Stochastic Matrices}
\author{Yair Lavi}
\date{29 November 2026}
\newcommand{\supplementdoi}{10.5281/zenodo.24656925}
\begin{document}
\maketitle

\begin{abstract}
We prove that, for every integer $n\ge2$, the permanent of a
nonnegative $n\times n$ matrix with zero diagonal and all row and column sums
equal to one is at least $D_n/(n-1)^n$, where $D_n$ is the number of
permutations of $n$ elements without fixed points. Equality holds precisely
when every off-diagonal entry is $1/(n-1)$. This resolves the zero-trace
minimum conjecture recorded in Minc's list of problems on permanents.
The proof combines analytic estimates with finite exact certificates.
\end{abstract}



\section{Introduction and main result}\label{sec:1}

For an integer $n\ge2$, write $[n]=\{1,\allowbreak \ldots,\allowbreak n\}$ and let $S_n$ denote
its permutation group. The \textbf{permanent} of $A=(a_{ij})$ is
\begin{equation}
\operatorname{per}A=\sum_{\pi\in S_n}\prod_{i=1}^n a_{i,\pi(i)}.
\label{eq:1.1}
\end{equation}
A matrix is \textbf{doubly stochastic} if its entries are nonnegative and each
row and each column sums to one. Let $\Omega_n^0$ be the set of doubly
stochastic matrices with zero diagonal. For nonnegative matrices, zero
diagonal is equivalent to zero trace. With $J=\mathbf1\mathbf1^{\mathsf T}$
the all-ones matrix and $I$ the identity, put
\begin{equation}
U_n=\frac{J-I}{n-1},\qquad
D_n=\bigl|\{\pi\in S_n:\pi(i)\ne i\ (i\in[n])\}\bigr|,\qquad
T_n=\frac{D_n}{(n-1)^n}.
\label{eq:1.2}
\end{equation}
Exactly the derangements contribute to $\operatorname{per}U_n$, so that
$\operatorname{per}U_n=T_n$.

The assertion that $U_n$ uniquely minimizes the permanent on $\Omega_n^0$
appears as Conjecture 44 in Minc's 1987 survey \cite[p. 135]{ref1}. Minc described
the conjecture as well known. Cheon and Wanless retained it as Conjecture 44
in their update of Minc's catalogue \cite[p. 334]{ref4}, with a folklore attribution
and a reference to Minc. Bapat's review again records it as Conjecture 1
\cite{ref8}. Thus the attribution here concerns its place in Minc's list, rather
than a claim that Minc first proposed it.

London and Minc proved the unique minimum for $2\le n\le4$ \cite{ref2}.
Burghduff proved that $U_n$ is a strict local minimum in every order \cite{ref3}.
Davis's research notes \cite{ref10} prove that $U_n$ is the unique global
minimizer for every $n\ge2\cdot10^{13}$.
Zhu and Wang \cite{ref11} give computer-assisted proofs of the minimum and
uniqueness at orders seven and eight. We prove these two cases separately
within the all-order argument below. A proof valid in every order must
control the global comparison beyond the local neighborhood of $U_n$.
The prescribed-diagonal problem belongs to the broader program of minimizing
permanents on faces of the doubly stochastic polytope; Minc \cite{ref9} treats
several other numbers of prescribed diagonal zeros. Our result concerns
the face on which all diagonal entries vanish.

\begin{theorem}\label{stmt:1.1}

For every integer $n\ge2$ and every $A\in\Omega_n^0$,
\begin{equation}
\operatorname{per}A\ge\frac{D_n}{(n-1)^n},\qquad
\operatorname{per}A=\frac{D_n}{(n-1)^n}
\quad\Longleftrightarrow\quad A=\frac{J-I}{n-1}.
\label{eq:1.3}
\end{equation}
All boundary matrices are included. No symmetry, irreducibility or rank
hypothesis is imposed.

\end{theorem}

Here is the structure of the proof. Write $P=J/n$, $d_m=m!/m^m$ for
$m\ge1$, and use the Frobenius norm
$\|X\|_F^2=\sum_{i,j}x_{ij}^2$ and inner product
$\langle X,\allowbreak Y\rangle_F=\sum_{i,j}x_{ij}y_{ij}$. We show that a matrix
satisfying $\operatorname{per}A\le T_n$ must lie close to $U_n$.
A capacity inequality supplies an outer radius. Inside a smaller radius,
a positive quadratic remainder proves strict minimality. The region
between these radii is excluded by estimates for centered matching
coefficients. All logarithms are natural.

For large orders the same estimates suffice uniformly:

\begin{theorem}\label{stmt:1.2}

Let $n\ge600$ and let $A$ be doubly stochastic.

\begin{enumerate}
\item If $r=\|A-P\|_F\le1/4$, then
   \begin{equation}
\operatorname{per}A\ge d_n(1+r^2/4).
\label{eq:1.4}
\end{equation}
\item If also $A\in\Omega_n^0$ and $r\le1/12$, then
   \begin{equation}
\operatorname{per}A\ge T_n+\tfrac13d_n\|A-U_n\|_F^2.
\label{eq:1.5}
\end{equation}
\end{enumerate}

\end{theorem}

The constants are chosen for short elementary estimates. Section \ref{sec:6} uses
them to prove Theorem \ref{stmt:1.1} for $n\ge600$. The finite part is exact:
weighted-square identities handle orders 5 and 6, rational radius
iterations handle 201--599, and closed interval certificates handle 7--200.
Section \ref{sec:8} explains the verification implication and all joins. The
mathematical inequalities behind the interval certificates are proved in
Appendices \ref{sec:B}--\ref{sec:K}. Their rational data and verifiers are included in the
electronic supplement, \path{supplement-v2.tar.gz}; they are part of the proof.
The supplement is archived together with this paper on Zenodo at
\href{https://doi.org/\supplementdoi}{https://doi.org/\supplementdoi}.

The centered Gaussian representation used in Appendix \ref{sec:B} was obtained from
Cinna Davis's research notes \cite{ref10}. We give the derivation
and the finite-dimensional coefficient estimate used here. The selected-column
capacity argument uses the inequalities of Gurvits \cite{ref5} and Anari and
Oveis Gharan \cite{ref6}. We use the real Hilbert-space polarization theorem in
the form discussed by Carando and Rodríguez \cite{ref7}.

Sections \ref{sec:2}--\ref{sec:5} develop localization and coefficient estimates. Section \ref{sec:6}
proves the result for $n\ge600$. Section \ref{sec:7} treats orders 2--6.
Section \ref{sec:8} treats the remaining orders: radius iteration covers 201--599
(\S{}8.2), and inner estimates with closed annular certificates cover 7--200
(\S{}\S{}8.3--8.5). Section \ref{sec:9} assembles the proof. The
appendices give the constant arithmetic and the refinements needed for
the finite interval verification.

\section{A global capacity bound and localization}\label{sec:2}

\subsection{Partial coefficient extraction}\label{sec:2.1}

A polynomial with real coefficients is \textbf{real stable} if it is identically
zero or is nonzero whenever all its variables have strictly positive
imaginary parts. It is \textbf{multiaffine} if its degree in each variable is at
most one, and \textbf{homogeneous of degree \(m\)} if all its nonzero monomials
have total degree \(m\).

For a polynomial \(p\) with nonnegative coefficients and a nonnegative exponent vector
\(\alpha=(\alpha_1,\allowbreak \ldots,\allowbreak \alpha_N)\), define

\begin{equation}
\operatorname{Cap}_{\alpha}(p)
=\inf_{x_1,\ldots,x_N>0}
\frac{p(x_1,\ldots,x_N)}{\prod_{\ell=1}^N x_\ell^{\alpha_\ell}}.
\label{eq:2.1}
\end{equation}

For a polynomial of degree \(m\) in \(m\) variables, write
\(\operatorname{Cap}(p)=\operatorname{Cap}_{\mathbf1}(p)\).
The notation \([x_1\cdots x_m]p\) denotes the coefficient of
\(x_1\cdots x_m\) in \(p\).

We use two stable-polynomial inequalities. Gurvits \cite[Corollary 2.5]{ref5}
proved that, for a homogeneous real-stable polynomial of degree \(m\) in
\(m\) variables with nonnegative coefficients,

\begin{equation}
[x_1\cdots x_m]p\ge \frac{m!}{m^m}\operatorname{Cap}(p).
\label{eq:2.2}
\end{equation}

Gurvits states this result for H-stable polynomials, which are nonvanishing
when every variable has positive real part. For nonzero homogeneous
polynomials this is equivalent to real stability: multiplication by $i$
maps the right half-plane to the upper half-plane, and $p(iz)=i^m p(z)$.

For polynomials \(f,\allowbreak g\) in the same variables, their \textbf{differential pairing}
is \(g(\partial)f|_0\): replace each variable of \(g\) by the corresponding
partial derivative, apply the resulting operator to \(f\), and evaluate at
zero. Anari and Oveis Gharan \cite[arXiv v1, Theorem 1.1, equation (4)]{ref6} proved that if
\(f,\allowbreak g\) are multiaffine, real stable and have nonnegative coefficients,
then, for every \(\alpha\in[0,\allowbreak 1]^N\),

\begin{equation}
g(\partial)f|_0\ge
\left(\prod_{\ell=1}^N
\alpha_\ell^{\alpha_\ell}(1-\alpha_\ell)^{1-\alpha_\ell}\right)
\operatorname{Cap}_\alpha(f)\operatorname{Cap}_\alpha(g).
\label{eq:2.3}
\end{equation}

We use the continuous convention \(0^0=1\). Partial differentiation and
specialization of a variable at a real value preserve real stability or
give the zero polynomial; these standard closure properties are also used
in the proof of \eqref{eq:2.2}.

\begin{lemma}\label{stmt:2.1}

Let \(A\) be doubly stochastic, and let \(K\subset[n]\) have
\(1\le k<n\) elements. Then

\begin{equation}
\operatorname{per}A\ge d_{n-k}
\prod_{j\in K}\prod_{i=1}^n(1-a_{ij})^{1-a_{ij}}.
\label{eq:2.4}
\end{equation}

\end{lemma}

\begin{proof}

First suppose all entries of \(A\) are positive. Fix positive
variables \(x_\ell\), \(\ell\notin K\), and put

\[
s_i=\sum_{j\in K}a_{ij},\qquad
L_i=\sum_{\ell\notin K}a_{i\ell}x_\ell.
\]

In separate variables \(z_{ij}\), \(i\in[n]\), \(j\in K\), define

\begin{equation}
f(z)=\prod_{i=1}^n
\left(L_i+\sum_{j\in K}a_{ij}z_{ij}\right),
\qquad
g(z)=\prod_{j\in K}\left(\sum_{i=1}^n z_{ij}\right).
\label{eq:2.5}
\end{equation}

Both polynomials satisfy the hypotheses of \eqref{eq:2.3}. Each variable occurs
in only one linear factor of either polynomial. Every linear factor is
nonzero when all variables have positive imaginary parts, since its
nonconstant coefficients are positive.

Use \(\alpha_{ij}=a_{ij}\). Weighted arithmetic--geometric mean in each
row factor of \(f\), with weights \(1-s_i\) and \(a_{ij}\), gives

\[
\operatorname{Cap}_{\alpha}(f)\ge
\prod_i\left(\frac{L_i}{1-s_i}\right)^{1-s_i}.
\]

In each factor of \(g\), the weights \(a_{ij}\) sum to one. Thus

\[
\operatorname{Cap}_{\alpha}(g)\ge
\prod_{j\in K}\prod_{i=1}^{n}a_{ij}^{-a_{ij}}.
\]

The pairing \(g(\partial)f|_0\) is the polynomial \(q_K(x)\) obtained by
extracting each selected column exactly once from the row product
\(\prod_i\sum_j a_{ij}x_j\). Terms choosing a row twice vanish because the
corresponding row factor is linear. Equation \eqref{eq:2.3} therefore gives

\[
q_K(x)\ge
\prod_{j\in K}\prod_{i=1}^{n}(1-a_{ij})^{1-a_{ij}}
\prod_i\left(\frac{L_i}{1-s_i}\right)^{1-s_i}.
\]

Another application of weighted arithmetic--geometric mean, now to the
remaining entries in each row, gives

\[
\left(\frac{L_i}{1-s_i}\right)^{1-s_i}
\ge\prod_{\ell\notin K}x_\ell^{a_{i\ell}}.
\]

Multiplication over the rows yields \(\prod_{\ell\notin K}x_\ell\), since
each remaining column sums to one. Hence the capacity of \(q_K\) is at
least the product in \eqref{eq:2.4}. The polynomial \(q_K\) is real stable,
homogeneous of degree \(n-k\), and its coefficient of
\(\prod_{\ell\notin K}x_\ell\) is \(\operatorname{per}A\).
Apply \eqref{eq:2.2}.

For a boundary matrix, apply the established inequality to
\((1-\varepsilon)A+\varepsilon P\) and let \(\varepsilon\downarrow0\).
Both sides of \eqref{eq:2.4} are continuous, including at entries equal to one.
This proves the claim throughout the doubly stochastic polytope.

\end{proof}

\subsection{The gain from a nonuniform column}\label{sec:2.2}

For real \(x>1\), define \(G(x)=((x-1)/x)^{x-1}\), and set \(G(1)=1\).
Let \(b_1,\allowbreak \ldots,\allowbreak b_m\ge0\), \(\sum_i b_i=1\), with \(m\ge2\), and put
\(v=\sum_i b_i^2-1/m\). The endpoint-valid series

\begin{equation}
(1-x)\log(1-x)=-x+
\sum_{\ell\ge2}\frac{x^\ell}{\ell(\ell-1)}
\qquad(0\le x\le1)
\label{eq:2.6}
\end{equation}

uses the continuous value zero at \(x=1\). Convexity gives
\(\sum_i b_i^\ell\ge m^{1-\ell}\). Moreover, Jensen's inequality with
weights \(b_i\) gives

\[
\sum_i b_i^3\ge\left(\sum_i b_i^2\right)^2
=\frac1{m^2}+\frac{2v}{m}+v^2.
\]

Subtracting the value at the uniform probability vector in \eqref{eq:2.6} yields

\begin{equation}
\sum_i(1-b_i)\log(1-b_i)
\ge \log G(m)+\left(\frac12+\frac1{3m}\right)v+\frac16v^2.
\label{eq:2.7}
\end{equation}

For \(n\ge3\) and \(A\in\Omega_n^0\), each column has \(m=n-1\) allowed entries.
Its value of \(v\) is its squared distance from the corresponding column
of \(U_n\). Put \(s=\|A-U_n\|_F\), and select the \(k\) columns with the
largest values of \(v\). Their sum is at least \(ks^2/n\). Dropping the
last nonnegative term in \eqref{eq:2.7}, Lemma \ref{stmt:2.1} gives

\begin{equation}
\operatorname{per}A\ge
d_{n-k}G(n-1)^k
\exp\left[\frac{k}{n}
\left(\frac12+\frac1{3(n-1)}\right)s^2\right].
\label{eq:2.8}
\end{equation}

\subsection{An explicit localization radius}\label{sec:2.3}

\begin{lemma}\label{stmt:2.2}

If \(A\in\Omega_n^0\) and
\(\operatorname{per}A\le T_n\), then, for every \(2\le k<n\),

\begin{equation}
s^2\le
\frac{n}{k(n-1)}+\frac{6n}{k(n+1)!}
+\frac{n(k-1)(k-2)}{2k(n-k)(n-k+1)}.
\label{eq:2.9}
\end{equation}

\end{lemma}

\begin{proof}

Inclusion--exclusion gives
\(D_n/n!=\sum_{j=0}^n(-1)^j/j!\). The alternating-series remainder and
\(e<3\) imply

\begin{equation}
\log\frac{T_n}{d_n}
\le\frac1{2(n-1)}+\frac3{(n+1)!}.
\label{eq:2.10}
\end{equation}

Indeed, the derangement factor contributes at most
\(-1+3/(n+1)!\), and
\((1+x)\log(1+x)-x\le x^2/2\), with \(x=1/(n-1)\), bounds the
remaining term. The latter inequality follows by differentiation.

The identity \(d_m/d_{m-1}=G(m)\) gives

\[
\log\frac{d_n}{d_{n-k}G(n-1)^k}
=\sum_{m=n-k+1}^n\bigl(\log G(m)-\log G(n-1)\bigr).
\]

Also, for \(x>1\),

\[
-\frac{d}{dx}\log G(x)
=-\log(1-1/x)-1/x
\le\frac1{2x(x-1)}.
\]

Discard the negative summand at \(m=n\); the summand at \(m=n-1\)
vanishes. For each remaining summand, integrate the derivative bound
and replace its denominator by \(2(n-k)(n-k+1)\). Summing
\(n-1-m\) gives

\begin{equation}
\log\frac{d_n}{d_{n-k}G(n-1)^k}
\le\frac{(k-1)(k-2)}{4(n-k)(n-k+1)}.
\label{eq:2.11}
\end{equation}

Take logarithms in \eqref{eq:2.8}, use \(\operatorname{per}A\le T_n\), and bound
\(\frac12+\frac1{3(n-1)}\) below by \(1/2\). Equations
\eqref{eq:2.10}--\eqref{eq:2.11} give \eqref{eq:2.9}.

\end{proof}

\section{Dimension-independent coefficient bounds}\label{sec:3}

\subsection{The centered expansion and its first terms}\label{sec:3.1}

For subsets \(S,\allowbreak T\subset[n]\) of the same size, let \(B[S,\allowbreak T]\) be the
submatrix with those row and column sets. For \(0\le k\le n\), define

\begin{equation}
\sigma_k(B)=
\sum_{\substack{S,T\subset[n]\\ |S|=|T|=k}}
\operatorname{per}B[S,T],\qquad \sigma_0(B)=1.
\label{eq:3.1}
\end{equation}

A matrix has \textbf{zero margins} if each of its row and column sums is zero.
For \(0\le k\le n\), define the falling factorial
\((n)_k=n(n-1)\cdots(n-k+1)\), with \((n)_0=1\), and put
\(a_{n,k}=n^k/(n)_k\).

Choosing the entries taken from \(B\) in the permanent expansion gives

\begin{equation}
\frac{\operatorname{per}(P+B)}{d_n}
=\sum_{k=0}^n a_{n,k}\sigma_k(B).
\label{eq:3.2}
\end{equation}

There are \((n-k)!\) completions of a chosen \(k\)-row, \(k\)-column
matching, each with remaining weight \(n^{-(n-k)}\); this proves \eqref{eq:3.2}.
For a zero-margin matrix of order \(n\ge3\), direct cancellation gives

\begin{equation}
\sigma_1(B)=0,\qquad
\sigma_2(B)=\frac12\|B\|_F^2,\qquad
\sigma_3(B)=\frac23\sum_{i,j}b_{ij}^3.
\label{eq:3.3}
\end{equation}

For \(n\ge4\), we will also use the following quartic identity. In a rectangle
\(i<h,\allowbreak \ j<\ell\), put \(u=b_{ij}b_{h\ell}\) and
\(v=b_{i\ell}b_{hj}\). Then

\begin{equation}
\sigma_4(B)+\frac38\|B\|_F^4
=\frac34\sum_{i,j}b_{ij}^4
+\sum_{\substack{i<h\\ j<\ell}}(u^2+uv+v^2)\ge0.
\label{eq:3.4}
\end{equation}

To expose the cancellations in \eqref{eq:3.4}, write
\(R_i=\sum_jb_{ij}^2,\allowbreak \ C_j=\sum_ib_{ij}^2\), and \(V=\sum_{i,j}b_{ij}^4\).
The distinct-label expansion through degree four gives

\[
\sigma_4(B)=\frac18\|B\|_F^4
-\frac12\left(\sum_iR_i^2+\sum_jC_j^2\right)
+\frac54V+\sum_{\substack{i<h\\j<\ell}}uv.
\]

Also,
\(\sum_{i<h,j<\ell}(u^2+v^2)
=(\|B\|_F^4-\sum_iR_i^2-\sum_jC_j^2+V)/2\).
Combining the two formulas proves \eqref{eq:3.4}.
The inclusion--exclusion argument below gives \eqref{eq:3.3} and the
distinct-label expansion just used.

\subsection{Partition bounds and a short low-degree table}\label{sec:3.2}

\begin{lemma}\label{stmt:3.1}

Define \(S_0=1,\allowbreak \ S_1=0\), and, for \(k\ge2\),

\begin{equation}
S_k=\sum_{h=2}^k\binom{k-1}{h-1}(h-1)S_{k-h}.
\label{eq:3.5}
\end{equation}

For every real zero-margin matrix \(B\) and \(2\le k\le n\),

\begin{equation}
|\sigma_k(B)|\le \frac{S_k^2}{k!}\|B\|_F^k.
\label{eq:3.6}
\end{equation}

For \(k=5,\allowbreak \ldots,\allowbreak 10\), the following smaller constants are valid:

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(k\) & 5 & 6 & 7 & 8 & 9 & 10 \\
\midrule
Upper bound for \(|\sigma_k(B)|/\|B\|_F^k\) & \(2\) & \(5\) & \(11\) & \(22\) & \(47\) & \(113\) \\
\bottomrule
\end{tabular}
\end{center}

\end{lemma}

\begin{proof}

A partition of \([k]\) is a collection of disjoint nonempty
blocks with union \([k]\). For two partitions \(\alpha,\allowbreak \delta\), let

\[
I_{\alpha,\delta}(B)=
\sum_{\substack{\text{distinct }i_C,\ C\in\alpha\\
                 \text{distinct }j_D,\ D\in\delta}}
\prod_{t=1}^k b_{i_{\alpha(t)},j_{\delta(t)}},
\]

where \(\alpha(t)\) and \(\delta(t)\) are the blocks containing \(t\).
Define
\(\nu(\alpha)=\prod_{C\in\alpha}(-1)^{|C|-1}(|C|-1)\).
The zero-margin inclusion--exclusion identity is

\begin{equation}
k!\sigma_k(B)=
\sum_{\alpha,\delta}\nu(\alpha)\nu(\delta)
I_{\alpha,\delta}(B).
\label{eq:3.7}
\end{equation}

For completeness, ordinary inclusion--exclusion on row and column
equality partitions starts with block weight
\((-1)^{h-1}(h-1)!\). Unrestricted contractions with singleton blocks
vanish by a margin sum. Regroup the remaining contractions by their
actual equality partitions. The sum of the surviving refinement
weights on a block of size \(h\) is \((-1)^{h-1}(h-1)\), since its
exponential generating function is

\[
\exp\left(\sum_{h\ge2}(-1)^{h-1}\frac{z^h}{h}\right)
=(1+z)e^{-z}.
\]

This proves \eqref{eq:3.7}. A singleton has weight zero, so only blocks of size at
least two remain.

Put \(c_j=(\sum_i|b_{ij}|^2)^{1/2}\). For a row block of size \(h\ge2\),
Hölder's inequality gives
\(\sum_i\prod_{t=1}^h|b_{i,j_t}|\le\prod_{t=1}^h c_{j_t}\).
After discarding row distinctness, summing a column block of size \(h\)
costs at most \(\sum_jc_j^h\le\|B\|_F^h\). Thus
\(|I_{\alpha,\delta}(B)|\le\|B\|_F^k\).
The sum of \(|\nu(\alpha)|\) is \(S_k\): choose the block containing
the first label to obtain \eqref{eq:3.5}. Equation \eqref{eq:3.6} follows.

To improve the low-degree constants, retain column distinctness in that
argument. If \(B\ne0\), put \(p_j=c_j^2/\|B\|_F^2\). For a list
\(h=(h_1,\allowbreak \ldots,\allowbreak h_t)\) of block sizes at least two, define

\[
V_h(p)=\sum_{\text{distinct }j_1,\ldots,j_t}
\prod_{\ell=1}^t p_{j_\ell}^{h_\ell/2}.
\]

Here \(\sum_jp_j=1\). Define \(E(h)=1\) for empty or one-element
lists. For \(t\ge2\), with \(k=\sum_\ell h_\ell\), define

\begin{equation}
E(h)=\min\left\{1,\
E(h\setminus h_\ell)
\left(\frac{h_\ell-2}{k-2}\right)^{h_\ell-2}
\left(\frac{k-h_\ell}{k-2}\right)^{k-h_\ell}:
h_\ell>2\right\}.
\label{eq:3.8}
\end{equation}

The minimum is one if there is no \(h_\ell>2\).
Induction shows \(V_h(p)\le\sqrt{E(h)}\). To see the recursive step,
fix the label in the \(h_\ell\) block and apply the induction hypothesis
to the remaining mass \(1-p_j\). The remaining sum is bounded by

\[
\sqrt{E(h\setminus h_\ell)}
\sum_jp_j\,p_j^{(h_\ell-2)/2}(1-p_j)^{(k-h_\ell)/2}.
\]

The maximum of the last two factors on \([0,\allowbreak 1]\), squared, is precisely
the product in \eqref{eq:3.8}. The bound \(V_h(p)\le1\) follows by dropping
distinctness and using \(h_\ell/2\ge1\). This also establishes the
initial cases.

The transposed argument retains row distinctness. Hence the bound for
\(I_{\alpha,\delta}\) is improved to
\(\min\{\sqrt{E(h)},\allowbreak \sqrt{E(g)}\}\|B\|_F^k\), where \(h,\allowbreak g\) are
the two block-size lists.

It remains only finite arithmetic. For each nondecreasing list \(h\)
of total size \(k\), let \(m_r\) be the number of its entries equal to
\(r\), and put

\begin{equation}
W(h)=\frac{k!\prod_\ell(h_\ell-1)}
{\prod_\ell h_\ell!\prod_r m_r!},\qquad
b(h)=\frac{\lceil1000\sqrt{E(h)}\rceil}{1000}.
\label{eq:3.9}
\end{equation}

Grouping \eqref{eq:3.7} by block sizes gives the rational upper bound

\begin{equation}
\frac1{k!}\sum_{h,g}W(h)W(g)\min\{b(h),b(g)\}.
\label{eq:3.10}
\end{equation}

Using \eqref{eq:3.8}--\eqref{eq:3.10}, its values in the required degrees are

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
\(k\) & Rational value of \eqref{eq:3.10} & Rounded upper bound \\
\midrule
5 & \(193/100\) & \(2\) \\
6 & \(293/64\) & \(5\) \\
7 & \(1475459/140000\) & \(11\) \\
8 & \(25063871/1152000\) & \(22\) \\
9 & \(263414761/5670000\) & \(47\) \\
10 & \(5043491619/44800000\) & \(113\) \\
\bottomrule
\end{tabular}
\end{center}

All entries are finite rational sums. For example, the two types in
degree five are \((5)\) and \((2,\allowbreak 3)\), with weights \(4\) and \(20\),
and \(b(2,\allowbreak 3)=385/1000\). Equation \eqref{eq:3.10} becomes
\((16+560\cdot385/1000)/120=193/100\).
This proves the table, including \(B=0\).

\end{proof}

\subsection{A bound for every degree}\label{sec:3.3}

\begin{lemma}\label{stmt:3.2}

For every real zero-margin matrix \(B\) and \(2\le k\le n\),

\begin{equation}
|\sigma_k(B)|\le (k+1)2^{k-1}\|B\|_F^k.
\label{eq:3.11}
\end{equation}

\end{lemma}

\begin{proof}

Let \(V_1,\allowbreak \ldots,\allowbreak V_n\) be independent random variables with
\(\mathbb P(V_j=1)=p\), \(\mathbb P(V_j=0)=1-p\), where \(p\in[0,\allowbreak 1]\).
Write \(V=(V_j)\), \(\zeta=V-p\mathbf1\), and \(\mathbb E\) for expectation.
For a vector \(y\), let
\(e_k(y)=\sum_{|S|=k}\prod_{i\in S}y_i\) be its elementary symmetric
polynomial. The function \(F_k(p)=\mathbb E e_k(BV)\) is a polynomial
of degree at most \(k\). Its leading coefficient is \(\sigma_k(B)\):
the terms of degree \(k\) select distinct column labels.

For a real vector \(y\) with \(\sum_i y_i=0\) and a complex number \(z\),

\begin{equation}
\left|\prod_i(1+zy_i)\right|
\le \exp\left(\frac{|z|^2}{2}\sum_i y_i^2\right).
\label{eq:3.12}
\end{equation}

Indeed, square the factors, use \(1+u\le e^u\), and cancel the linear
terms. Zero margins imply \(BV=B\zeta\) and \(\sum_i(BV)_i=0\).

If \(\mathbb EZ=0\) and \(Z\) is supported on an interval of length one, then
\(\mathbb E e^{tZ}\le e^{t^2/8}\). One proof differentiates the
logarithm of \(\mathbb E e^{tZ}\) twice. The second derivative is the
variance under probabilities proportional to \(e^{tZ}\); every probability
law on the same interval has variance at most \(1/4\), by measuring its
second moment from the interval's midpoint. The logarithm and its first
derivative vanish at zero, which proves the bound by integration.

Let \(g\) be a real vector whose coordinates are independent with density
\(e^{-x^2/2}/\sqrt{2\pi}\). Its elementary exponential integral gives
\(\mathbb E_g e^{t\langle g,y\rangle}=e^{t^2\|y\|_2^2/2}\).
Apply the preceding interval bound to the independent coordinates of
\(\zeta\) and then integrate over \(g\):

\[
\mathbb E_\zeta e^{t^2\|B\zeta\|_2^2/2}
=\mathbb E_g\mathbb E_\zeta e^{t\langle B^{\mathsf T}g,\zeta\rangle}
\le\mathbb E_g e^{t^2\|B^{\mathsf T}g\|_2^2/8}.
\]

Diagonalizing the quadratic form in the last Gaussian integral gives

\begin{equation}
\mathbb E\exp\left(\frac{t^2}{2}\|BV\|_2^2\right)
\le\det\left(I-\frac{t^2}{4}BB^{\mathsf T}\right)^{-1/2}
\le\left(1-\frac{t^2}{4}\|B\|_F^2\right)^{-1/2}
\label{eq:3.13}
\end{equation}

when \(t\|B\|_F<2\). For the last step, the nonnegative eigenvalues
\(\lambda_j\) of \(BB^{\mathsf T}\) sum to \(\|B\|_F^2\), and
\(\prod_j(1-u_j)\ge1-\sum_j u_j\) when \(u_j\ge0\) and their sum
is below one.

Cauchy's coefficient estimate applies because
\(F_k(p)\) is the coefficient of \(z^k\) in
\(\mathbb E\prod_i(1+z(BV)_i)\). Applying \eqref{eq:3.12}--\eqref{eq:3.13}, with
\(t=2\sqrt{k/(k+1)}/\|B\|_F\), gives

\[
|F_k(p)|\le
2^{-k}\sqrt{k+1}(1+1/k)^{k/2}\|B\|_F^k.
\]

The leading coefficient of a real degree-\(k\) polynomial bounded by
\(M\) on \([0,\allowbreak 1]\) has absolute value at most \(2^{2k-1}M\).
This follows from the alternating extrema of \(T_k(2p-1)\), where
\(T_k(\cos\theta)=\cos(k\theta)\). The recurrence
\(T_{k+1}(x)=2xT_k(x)-T_{k-1}(x)\) shows that
\(T_k(2p-1)\) has leading coefficient \(2^{2k-1}\).
If a larger leading coefficient
existed, subtraction of the appropriately scaled Chebyshev polynomial
would force at least \(k\) roots in a polynomial of degree at most \(k-1\).
Finally, \((1+1/k)^k<e<3\le k+1\). These estimates give \eqref{eq:3.11}.
The case \(B=0\) is immediate.

\end{proof}

\section{The high-degree tensor estimate}\label{sec:4}

Put \(Q=I-P\). This is the orthogonal projection onto
\(H=\{x\in\mathbb R^n:\mathbf1^{\mathsf T}x=0\}\); it fixes \(H\) and
annihilates \(\mathbf1\). Let \(I_H\) be the identity operator on \(H\).
For a real matrix \(B\), define its Euclidean operator norm by
\(\|B\|_{2\to2}=\sup_{x\ne0}\|Bx\|_2/\|x\|_2\).
Tensor products below use the inner product
\(\langle x_1\otimes\cdots\otimes x_k,\allowbreak 
y_1\otimes\cdots\otimes y_k\rangle=\prod_\ell\langle x_\ell,\allowbreak y_\ell\rangle\),
extended bilinearly.
For linear operators \(M_1,\allowbreak \ldots,\allowbreak M_k\), their tensor product acts by
\((M_1\otimes\cdots\otimes M_k)(x_1\otimes\cdots\otimes x_k)
=M_1x_1\otimes\cdots\otimes M_kx_k\), extended linearly;
\(M^{\otimes k}\) denotes \(k\) copies of \(M\).

\begin{lemma}\label{stmt:4.1}

If \(B\) is a real zero-margin matrix,
\(r=\|B\|_F\), and \(\eta=\|B\|_{2\to2}\), then, for \(2\le k\le n\),

\begin{equation}
|\sigma_k(B)|\le
\frac{\sigma_k(Q)}{n-1}r^2\eta^{k-2}.
\label{eq:4.1}
\end{equation}

Here \(\sigma_k(Q)\ge0\). If
\(c_{n,k}=a_{n,k}\sigma_k(Q)\), then through degree \(n\) these
numbers are the coefficients of

\begin{equation}
\exp(n\Phi(z)),\qquad
\Phi(z)=\log(1-z)+\frac{z}{1-z}
=\sum_{\ell\ge2}\frac{\ell-1}{\ell}z^\ell.
\label{eq:4.2}
\end{equation}

\end{lemma}

\begin{proof}

Write \(e_1,\allowbreak \ldots,\allowbreak e_n\) for the standard basis. For a
\(k\)-element subset \(S=\{i_1,\allowbreak \ldots,\allowbreak i_k\}\), define

\[
v_S=\frac1{\sqrt{k!}}\sum_{\pi\in S_k}
e_{i_{\pi(1)}}\otimes\cdots\otimes e_{i_{\pi(k)}},
\qquad v=\sum_{|S|=k}v_S,\qquad w=Q^{\otimes k}v.
\]

Expanding the inner product gives
\(\langle v_S,\allowbreak B^{\otimes k}v_T\rangle=\operatorname{per}B[S,\allowbreak T]\).
Zero margins imply \(B=QBQ\), so

\begin{equation}
\sigma_k(B)=\langle w,B^{\otimes k}w\rangle,\qquad
\|w\|^2=\sigma_k(Q).
\label{eq:4.3}
\end{equation}

For each tensor factor, the linear functional
\(R\mapsto\langle w,\allowbreak (R\otimes I_H^{\otimes(k-1)})w\rangle\)
on self-adjoint operators \(R\) on \(H\) is represented by a
self-adjoint matrix \(\rho\) through \(\operatorname{tr}(\rho R)\).
Here self-adjoint means equal to its transpose, and the trace is the
sum of diagonal entries in an orthonormal basis. Existence follows by
writing \(w=\sum_a h_a\otimes z_a\) in an orthonormal basis of \(H\);
then \(\rho_{ab}=\langle z_a,\allowbreak z_b\rangle\).

Coordinate permutations fix \(w\). Thus \(\rho\) commutes with every
coordinate permutation on \(H\). Extend it by zero on the line
\(\mathbb R\mathbf1\). The resulting matrix has a common diagonal
entry and a common off-diagonal entry, so its restriction to \(H\) is
scalar. Its trace is \(\|w\|^2\). In every tensor factor, therefore,

\begin{equation}
\langle w,(R\otimes I_H^{\otimes(k-1)})w\rangle
=\frac{\|w\|^2}{n-1}\operatorname{tr}R.
\label{eq:4.4}
\end{equation}

To bound \eqref{eq:4.3}, put \(B^{\mathsf T}\) on the first factor on the left and \(B\) on the
second factor on the right of the inner product, and put the remaining
\(k-2\) copies on the right. Cauchy--Schwarz and \eqref{eq:4.4}, applied to
\(BB^{\mathsf T}\) and \(B^{\mathsf T}B\), give

\[
|\langle w,B^{\otimes k}w\rangle|
\le \eta^{k-2}
\|(B^{\mathsf T}\otimes I^{\otimes(k-1)})w\|
\|(I\otimes B\otimes I^{\otimes(k-2)})w\|
=\frac{\|w\|^2}{n-1}r^2\eta^{k-2}.
\]

This proves \eqref{eq:4.1}.

For the coefficient identity, expand
\(P+zQ=zI+(1-z)P\) along the identity entries. The result is

\begin{equation}
\frac{\operatorname{per}(P+zQ)}{d_n}
=(1-z)^n\sum_{j=0}^n\frac1{j!}
\left(\frac{nz}{1-z}\right)^j.
\label{eq:4.5}
\end{equation}

Replacing the finite sum by the exponential changes no coefficient
through degree \(n\). Equations \eqref{eq:3.2} and \eqref{eq:4.5} prove \eqref{eq:4.2}.
Its power-series coefficients are nonnegative.

\end{proof}

In particular, since \(\eta\le r\), \eqref{eq:4.1} gives the homogeneous bound

\begin{equation}
|a_{n,k}\sigma_k(B)|\le\frac{c_{n,k}}{n-1}\|B\|_F^k.
\label{eq:4.6}
\end{equation}

\section{Uniform local stability}\label{sec:5}

\subsection{Controlling the difference at the zero-diagonal center}\label{sec:5.1}

Set \(B_0=U_n-P=-Q/(n-1)\). If \(A=U_n+X\in\Omega_n^0\),
then \(X\) has zero margins and zero diagonal. Put
\(s=\|X\|_F\), \(\beta^2=1/(n-1)\), and \(r=\|A-P\|_F\).
The inner product \(\langle B_0,\allowbreak X\rangle_F\) vanishes, so

\begin{equation}
r^2=\beta^2+s^2,\qquad
\|B_0+tX\|_F^2=\beta^2+t^2s^2\le r^2
\quad(0\le t\le1).
\label{eq:5.1}
\end{equation}

Write \(H_{n,k}(B)=a_{n,k}\sigma_k(B)\). This is a homogeneous
polynomial of degree \(k\) on the real inner-product space of zero-margin
matrices, with the Frobenius inner product. Let \(L_{n,k}\) be its
associated symmetric \(k\)-linear form, meaning linear in each argument
and invariant under their permutations, so
\(H_{n,k}(B)=L_{n,k}(B,\allowbreak \ldots,\allowbreak B)\).
Banach's norm theorem \cite{ref12} for symmetric forms on a real Hilbert space,
in the formulation of \cite[arXiv v1, equation (2)]{ref7}, states that the supremum of \(|L_{n,k}|\) on unit
inputs equals the supremum of \(|H_{n,k}|\) on the unit ball. Our
finite-dimensional real inner-product space satisfies its hypotheses.
Write \(DH(B)[X]\) and \(D^2H(B)[X,\allowbreak X]\) for the first and second
derivatives of \(t\mapsto H(B+tX)\) at zero.
Consequently, a bound
\(|H_{n,k}(B)|\le M\|B\|_F^k\) implies

\begin{equation}
|D^2H_{n,k}(B)[X,X]|
\le k(k-1)M\|B\|_F^{k-2}\|X\|_F^2.
\label{eq:5.2}
\end{equation}

The first derivative \(DH_{n,k}(B_0)[X]\) vanishes for each \(k\).
Indeed, simultaneous row and column permutations fix \(B_0\) and preserve
\(H_{n,k}\). Its gradient there has one common diagonal value and one
common off-diagonal value; zero diagonal and zero total sum of \(X\)
annihilate both.

Taylor's integral formula, \eqref{eq:5.1} and \eqref{eq:5.2} now give

\begin{equation}
|H_{n,k}(B_0+X)-H_{n,k}(B_0)|
\le \binom{k}{2}Mr^{k-2}s^2.
\label{eq:5.3}
\end{equation}

For the cubic, retain its exact sign information from \eqref{eq:3.3}:

\begin{equation}
\sigma_3(B_0+X)-\sigma_3(B_0)
=\frac{2s^2}{n(n-1)}+\frac23\sum_{i,j}x_{ij}^3.
\label{eq:5.4}
\end{equation}

On off-diagonal entries, \(x_{ij}\ge-1/(n-1)\). Thus the right side is
at least \(-2(n-3)s^2/[3n(n-1)]\), and hence at least
\(-2s^2/(3n)\).

\subsection{The low, middle and high degrees}\label{sec:5.2}

We prove Theorem \ref{stmt:1.2} by bounds uniform for \(n\ge600\). Put
\(K=\lfloor n/3\rfloor\), so \(K\ge200\). For \(k\le K\),

\begin{equation}
\log a_{n,k}
=\sum_{j=0}^{k-1}-\log(1-j/n)
\le\frac{k(k-1)}{2(n-k+1)}\le\frac{k}{4}.
\label{eq:5.5}
\end{equation}

Since \(e<11/4<(13/10)^4\), it follows that
\(a_{n,k}\le(13/10)^k\).

First consider the absolute estimate and put \(R=1/4\).
For \(B=A-P\), nonnegativity gives \(b_{ij}\ge-1/n\).
The cubic contribution, divided by \(\|B\|_F^2\), is therefore bounded
below by \(-2a_{n,3}/(3n)\). The quartic contribution is bounded below
by \(-(3/8)a_{n,4}R^2\), by \eqref{eq:3.4}. Use Lemma \ref{stmt:3.1} in degrees
5 through 10 and Lemma \ref{stmt:3.2} in the other degrees through 40.
Appendix \ref{sec:A} shows that the total loss from degrees 3 through 40 is less
than \(241/1000\).

For degrees 41 through \(K\), \eqref{eq:3.11} and \eqref{eq:5.5} give a loss at most

\begin{equation}
\frac1{2R^2}\sum_{k=41}^{\infty}(k+1)q^k
<\frac1{40000},\qquad q=\frac{13}{5}R=\frac{13}{20}.
\label{eq:5.6}
\end{equation}

For \(k>K\), use \eqref{eq:4.6}. Write \(z=3R/2\). The nonnegative generating
series \eqref{eq:4.2} gives a high-degree loss at most

\begin{equation}
\frac{(2/3)^K}{(n-1)R^2}\exp(n\Phi(z))
\le\frac{3}{2(n-1)R^2}
\exp\left[-n\left(\frac2{15}-\Phi(z)\right)\right],
\label{eq:5.7}
\end{equation}

because \(K\ge n/3-1\) and \(\log(3/2)\ge2/5\).
The original coefficient-loss sums have nonnegative coefficients and
increase with the actual radius. It therefore suffices to bound those sums
at \(R\); \eqref{eq:5.6}--\eqref{eq:5.7} are evaluated only at that fixed radius.
At \(z=3/8\), Appendix \ref{sec:A} proves \(\Phi(z)<13/100\).
Thus \(2/15-\Phi(z)>1/300\), and the right side of \eqref{eq:5.7} is at most

\begin{equation}
\frac{24}{599e^2}<\frac3{500}.
\label{eq:5.8}
\end{equation}

The complete loss is less than
\(241/1000+1/40000+3/500=9881/40000<1/4\).
The quadratic coefficient in \eqref{eq:3.2} is \(n/[2(n-1)]\ge1/2\).
This proves \eqref{eq:1.4}.

Now put \(R=1/12\), assume \(A\in\Omega_n^0\), and use
\eqref{eq:5.3}. The exact cubic bound \eqref{eq:5.4} supplies the same upper bound
\(2a_{n,3}/(3n)\) for the loss per \(s^2\).
For degrees 4 through 8, use \eqref{eq:3.6} with the larger convenient constants

\begin{equation}
C_4=\frac32,\quad C_5=5,\quad C_6=16,\quad
C_7=52,\quad C_8=190.
\label{eq:5.9}
\end{equation}

They follow directly from \eqref{eq:3.5}. Use \eqref{eq:3.11} in degrees 9 through 40.
Appendix \ref{sec:A} bounds this low-degree loss by \(7/50\).
The middle-degree loss has the extra factor \(\binom{k}{2}\) and is at
most

\begin{equation}
\frac1{2R^2}\sum_{k=41}^{\infty}
\binom{k}{2}(k+1)q^k<\frac1{1000},
\qquad q=\frac{13}{60}.
\label{eq:5.10}
\end{equation}

For the high degrees, multiply \eqref{eq:5.7} by the upper bound
\(n(n-1)/2\) on \(\binom{k}{2}\). Since
\(\Phi(1/8)\le1/98\), the resulting loss is at most

\begin{equation}
\frac{3n}{4R^2}e^{-n/10}
\le\frac{64800}{e^{60}}<\frac1{1000}.
\label{eq:5.11}
\end{equation}

The last inequality follows from
\(e^{60}>60^6/6!=64800000\).
Thus the total relative loss is less than
\(7/50+2/1000<1/6\).
The quadratic difference is \(ns^2/[2(n-1)]\ge s^2/2\).
Subtracting the loss proves \eqref{eq:1.5}, and completes the proof of
Theorem \ref{stmt:1.2}. \(\square\)

\section{The minimum in every order at least 600}\label{sec:6}

\begin{proposition}\label{stmt:6.1}

Theorem \ref{stmt:1.1} holds for every $n\ge600$.

\end{proposition}

\begin{proof}

Suppose \(n\ge600\),
\(A\in\Omega_n^0\), and \(\operatorname{per}A\le T_n\).
Put \(s=\|A-U_n\|_F\), \(r=\|A-P\|_F\), and
\(k=\lfloor\sqrt{2n}\rfloor\). We first show \(r<1/4\).

For every \(n\ge600\),

\begin{equation}
k\ge\frac{33}{34}\sqrt{2n},\qquad
k\ge34>33,\qquad n-k\ge\frac{16}{17}n,\qquad
\frac{n}{n-1}\le\frac{600}{599}.
\label{eq:6.1}
\end{equation}

The first inequality uses \(\sqrt{2n}\ge34\); the third uses
\(n\ge578\). Also \((n+1)!\ge6000n^2\), since it holds at
\(n=10\) and the ratio \((n+1)!/n^2\) increases thereafter.
Use
\((k-1)(k-2)/k=k-3+2/k\), together with
\(1/\sqrt2<5/7\) and \(\sqrt2<99/70\), in \eqref{eq:2.9}. Adding the
orthogonality term \(1/(n-1)\) from \eqref{eq:5.1} gives

\begin{equation}
r^2\le \frac{\alpha}{\sqrt n}-\frac{b}{n},
\label{eq:6.2}
\end{equation}

where

\begin{equation}
\begin{aligned}
\alpha&=\frac{34}{33}\frac{600}{599}\frac57
+\frac{289}{512}\frac{99}{70}<\frac{31}{20},\\
b&=\frac{289}{512}\left(3-\frac2{33}\right)
-\frac{600}{599}-\frac1{33000}>\frac{13}{20}.
\end{aligned}
\label{eq:6.3}
\end{equation}

The factorial term in \eqref{eq:2.9} is at most \(1/(33000n)\); the last term
is at most
\(\frac{289}{512n}(\sqrt{2n}-3+2/33)\).
These give precisely the constants in \eqref{eq:6.3}.

The function \(31/(20\sqrt n)-13/(20n)\) decreases for \(n\ge600\).
Since \(\sqrt{600}>122/5\), equations \eqref{eq:6.2}--\eqref{eq:6.3} imply

\begin{equation}
r^2<
\frac{31}{488}-\frac{13}{12000}<\frac1{16}.
\label{eq:6.4}
\end{equation}

Apply \eqref{eq:1.4}. To compare its conclusion with \(T_n\), use \eqref{eq:2.10} and
\((n+1)!\ge18(n-1)\) to obtain

\[
\log(T_n/d_n)\le\frac2{3(n-1)}.
\]

The elementary inequality \(e^x\le1/(1-x)\), for \(0\le x<1\),
then gives

\begin{equation}
\frac{T_n}{d_n}-1\le\frac2{3n-5}\le\frac1{n-1}.
\label{eq:6.5}
\end{equation}

Together with \(\operatorname{per}A\le T_n\), \eqref{eq:1.4} forces

\begin{equation}
r^2\le\frac4{n-1}\le\frac4{599}<\frac1{144}.
\label{eq:6.6}
\end{equation}

We may therefore apply \eqref{eq:1.5}, which gives
\(\operatorname{per}A\ge T_n+\frac13d_ns^2\).
The assumed upper bound forces \(s=0\), so \(A=U_n\).
Since \(\operatorname{per}U_n=T_n\), this proves both the minimum and
its uniqueness on the entire set \(\Omega_n^0\).

\end{proof}

\section{Orders two through six}\label{sec:7}

At order two the face consists of the transposition matrix. At order three,
the row and column equations give $A=tC+(1-t)C^{\mathsf T}$, where $C$ is
the permutation matrix of a three-cycle and $0\le t\le1$. Thus
\[
\operatorname{per}A=t^3+(1-t)^3
=\frac14+3(t-1/2)^2.
\]
At order four we apply the London--Minc theorem \cite{ref2}: on $\Omega_4^0$ the
permanent has its unique minimum at $U_4$, with value $9/3^4=1/9$.

For orders five and six we give exact weighted-square certificates. Their
coefficients are rational numbers; the full coefficient lists are supplied
in the supplement. We describe the identities, their domains and a finite verification
that proves each identity on its entire affine space.

\subsection{The identities and their positivity}\label{sec:7.1}

Let $\mathcal W_n$ be the vector space of real matrices with zero diagonal
and zero margins. Write
\[
M=x_0(J-I)+X,\qquad X\in\mathcal W_n.
\]
Let $\mathcal G_n=S_n\times\{0,\allowbreak 1\}$ act by simultaneous row and column
permutation and, for the second factor, transposition. Its size is $2n!$.
An orbit sum always includes these multiplicities, even if a summand has
a stabilizer. The two certificate identities are
\begin{equation}
\begin{aligned}
265\operatorname{per}M-11660x_0^5
 -\frac1{10}x_0^3\|X\|_F^2
 &=\sum_{\ell=1}^{34}c_\ell
       \sum_{g\in\mathcal G_5}w_\ell(gM)f_\ell(gM)^2,\\
\operatorname{per}M-265x_0^6
 -\frac1{10^6}x_0^4\|X\|_F^2
 &=\sum_{\ell=1}^{212}c_\ell
       \sum_{g\in\mathcal G_6}w_\ell(gM)f_\ell(gM)^2.
\end{aligned}
\label{eq:7.1}
\end{equation}
The coefficients $c_\ell$ in each line are strictly positive rationals.
Each $w_\ell$ is an entry monomial, and each $f_\ell$ is a homogeneous
polynomial vanishing at $X=0$. In order five there are 18 linear squares
with cubic entry weights and 16 quadratic squares with single-entry
weights. In order six there are 83 linear squares with quartic weights,
127 quadratic squares with squarefree quadratic weights, and two quadratic
squares with a repeated-entry weight. These last terms may also be written
as unweighted cubic squares.

Set $x_0=1$ and $M=(n-1)A$. Every entry weight is nonnegative, including
on the boundary of $\Omega_n^0$. Dividing \eqref{eq:7.1} by the indicated
normalizations gives
\begin{equation}
\begin{aligned}
\operatorname{per}A&\ge\frac{11}{256}
 +\frac1{169600}\|A-U_5\|_F^2 &&(n=5),\\
\operatorname{per}A&\ge\frac{53}{3125}
 +\frac1{625000000}\|A-U_6\|_F^2 &&(n=6).
\end{aligned}
\label{eq:7.2}
\end{equation}
The positive coefficients prove uniqueness.

\subsection{Verification of the complete polynomial identities}\label{sec:7.2}

For precision, the chart used to encode \eqref{eq:7.1} is as follows, with labels
numbered $0,\allowbreak \ldots,\allowbreak n-1$ in this paragraph. The free entries of $X$ are
\begin{equation}
\{(1,j):3\le j<n\}
\ \cup\ \{(i,j):2\le i<n,\ 1\le j<n,\ i\ne j\}.
\label{eq:7.3}
\end{equation}
List the free entries lexicographically, and denote their values by $z_i$.
These values determine the other entries from all row
equations and the first $n-1$ column equations. The remaining column
equation follows from the others. To see nonsingularity, the nonfree
entries form a connected tree in the bipartite row--column graph: row 0
is joined to columns 1 through $n-1$, column 0 to rows 1 through $n-1$,
and the edge $(1,\allowbreak 2)$ joins the two stars. Successively removing a leaf
solves each entry with integer coefficients. The dimensions are therefore
11 and 19. For a quadratic square the coefficient vector refers to the
ordered basis consisting first of $x_0z_i$ in increasing $i$, then of
$z_iz_j$ in lexicographic order for $i\le j$; for a linear square it refers
to the $z_i$.

In order five the verifier expands both sides as homogeneous polynomials
of degree five in the twelve variables $x_0,\allowbreak z_1,\allowbreak \ldots,\allowbreak z_{11}$.
It enumerates the 44 derangements and all 240 group elements and verifies
that every coefficient of the difference is zero. Integer arithmetic
after clearing denominators suffices.

In order six a smaller exact test uses invariant polynomials. We include
the dimension argument to distinguish this test from numerical sampling.
The off-diagonal entry representation maps onto the margin space
$\{(r,\allowbreak c):\sum r_i=\sum c_j\}$ with kernel $\mathcal W_n$. For a
permutation $p$, let $f(p)$ count fixed points and $m_2(p)$ count two-cycles.
Subtracting the margin character from the entry character gives
\begin{equation}
\operatorname{tr}_{\mathcal W_n}(p,0)=f(p)^2-3f(p)+1,\qquad
\operatorname{tr}_{\mathcal W_n}(p,1)=2m_2(p)-1.
\label{eq:7.4}
\end{equation}
For example, with transposition the full pair of row and column spaces
has trace zero; the removed difference-of-totals line has eigenvalue
$-1$, so the margin image has trace one. This gives the second formula.

For $g\in\mathcal G_n$ define $h_0(g)=1$ and
\begin{equation}
k h_k(g)=\sum_{j=1}^k\operatorname{tr}_{\mathcal W_n}(g^j)h_{k-j}(g).
\label{eq:7.5}
\end{equation}
The generating series is $\det(I-tg|_{\mathcal W_n})^{-1}$, so $h_k(g)$
is the trace on the $k$th symmetric power. Averaging over the group gives
the invariant dimension, because the average is a projection onto
invariants. The same average applies to the dual polynomial representation.
For $n=6$, these dimensions in degrees zero through six are
\[
1,\ 0,\ 2,\ 4,\ 17,\ 41,\ 148.
\]
Consequently the invariant homogeneous degree-six polynomials in $(x_0,\allowbreak X)$
vanishing to second order at $X=0$ form a space of dimension
$2+4+17+41+148=212$. Both sides of the second identity \eqref{eq:7.1} belong to
this space: invariance and homogeneity are explicit, the constant term
cancels, and the linear term vanishes by the zero margins.

The supplement gives 212 invariant orbit polynomials and 212 integral
chart points. Their evaluation matrix has rank 212 modulo the prime
$1000003$. Hence it also has rank 212 over the rationals. Evaluation at
these points is therefore injective on the entire invariant space.
Direct denominator-cleared evaluation gives zero for the difference in
\eqref{eq:7.1} at every point, proving the identity. The points need not be
nonnegative: they test a polynomial identity on the affine hull, after
which positivity of the entry weights is used only on the feasible face.

The exact files are \path{order-five-sos-certificate.json},
\path{order-six-sos-certificate.json}, and \path{order-six-unisolvence.json} in the
supplement directories specified in its README. The verifiers reconstruct
the charts, group actions, dimensions and permanent sums. Thus \eqref{eq:7.2}
rests on complete identities, not an assumed interpolation fit.

\section{The remaining finite orders}\label{sec:8}

\subsection{What a finite radius certificate proves}\label{sec:8.1}

Write $q=1/(n-1)$, $X=A-U_n$, $s=\|X\|_F$, $B=A-P$, and
$r=\|B\|_F$. Equation \eqref{eq:5.1} gives $r^2=q+s^2$. We work on the
\textbf{target sublevel}, meaning the set of $A\in\Omega_n^0$ with
$\operatorname{per}A\le T_n$. Also put $\tau_n=T_n/d_n$.

The quadratic term in the entropy inequality \eqref{eq:2.7} strengthens \eqref{eq:2.8} to
\begin{equation}
\operatorname{per}A\ge d_{n-k}G(n-1)^k
\exp\left(\frac{kc}{n}s^2+\frac{k}{6n^2}s^4\right),
\quad c=\frac12+\frac1{3(n-1)}.
\label{eq:8.1}
\end{equation}
Indeed the largest $k$ column variances have sum at least $ks^2/n$,
and their squared sum is at least $ks^4/n^2$. For $z\ge0$ define
$E_{12}(z)=\sum_{j=0}^{12}z^j/j!$. If positive rational $t$ and an
integer $k<n$ satisfy
\begin{equation}
d_{n-k}G(n-1)^kE_{12}\left(\frac{kc}{n}t+
                                  \frac{k}{6n^2}t^2\right)>T_n,
\label{eq:8.2}
\end{equation}
then every sublevel point has $s^2<t$, since the right side of \eqref{eq:8.1}
increases with $s^2$. This is a rational outer certificate.

An \textbf{inner certificate} supplies a radius and a number $\eta>0$ for
which $\operatorname{per}A\ge T_n+d_n\eta s^2$ throughout that radius.
Suppose closed annuli $L_j\le r\le R_j$ have consecutive endpoints,
their first endpoint lies in the region covered by the inner certificate
($L_1^2\le q+s_0^2$ for an $s$-radius $s_0$), their last squared
endpoint is at least $q+t$, and each annulus is disjoint from the target
sublevel. Then the only sublevel point is $U_n$. The statement includes
all joins because the annuli are closed and both inequalities at the
joins are non-strict. This implication is the finite verification
principle used below.

\subsection{Radius iteration for orders 201--599}\label{sec:8.2}

Here we refine the constants in Lemma \ref{stmt:3.1} without changing its proof.
Use \eqref{eq:3.8}--\eqref{eq:3.10} through degree 24 with upper square roots on the
$10^{-12}$ grid, and take the minimum with $(k+1)2^{k-1}$. Denote the
result by $C_k$; in higher degrees use the latter bound. Define
\[
M_{n,k}=\min\{a_{n,k}C_k,c_{n,k}/(n-1)\},
\qquad c_{n,k}=[z^k]\exp(n\Phi(z)).
\]
These are two-sided bounds on the full real zero-margin space, so \eqref{eq:5.3}
applies to them. The cubic identity, \eqref{eq:3.4}, and \eqref{eq:5.4} give, for $r\le R$,
\begin{equation}
\begin{aligned}
\frac{\operatorname{per}A}{d_n}&\ge1+m_n(R)r^2,\\
\frac{\operatorname{per}A}{d_n}&\ge\tau_n+g_n(R)s^2,
\end{aligned}
\label{eq:8.3}
\end{equation}
where
\begin{equation}
\begin{aligned}
m_n(R)&=\frac{a_{n,2}}2-\frac{2a_{n,3}}{3n}
-\min\{3a_{n,4}/8,M_{n,4}\}R^2
-\sum_{k=5}^n M_{n,k}R^{k-2},\\
g_n(R)&=\frac{a_{n,2}}2
-\frac{2a_{n,3}(n-3)}{3n(n-1)}
-\sum_{k=4}^n\binom{k}{2}M_{n,k}R^{k-2}.
\end{aligned}
\label{eq:8.4}
\end{equation}
The first inequality uses nonnegativity; the second also uses zero diagonal.
The annular certificates below may sharpen the fourth-degree constant to
$3a_{n,4}/8$ on the full zero-margin space. The lower bound is \eqref{eq:3.4}.
For the upper bound use the fourth-degree identity in Appendix \ref{sec:B.3}:
each squared line-energy sum is at least $\sum b_{ij}^4$, and
$\|BB^{\mathsf T}\|_F^2\le\|B\|_F^4$. Thus
$\sigma_4(B)\le\|B\|_F^4/8+\|B\|_F^4/4$.
In particular this refinement is two-sided and may also be polarized.

Start with a rational $R_0$ satisfying $R_0^2\ge q+t$, where \eqref{eq:8.2}
holds. If $m\le m_n(R_i)$ is positive and $\Delta\ge\tau_n-1$,
then every sublevel point has $r^2\le\Delta/m$. Choose a rational
$R_{i+1}$ with $R_{i+1}^2\ge\Delta/m$. Once $g_n(R_i)>0$, the
second inequality \eqref{eq:8.3} forces $s=0$. Each step is a finite rational
comparison, with square roots used only to propose outward-rounded
rational radii.

The data \path{exact-atlas.json} give such a terminating sequence for each
integer $201\le n\le599$. For example, at $n=201$ use $k=19$,
$t=95349597/10^9$ and the radii
\[
\frac{158390023}{500000000},\qquad
\frac{242069059}{10^9},\qquad
\frac{78163017}{10^9}.
\]
At the last radius, using $g_n$ as defined in \eqref{eq:8.4}, without the quartic
refinement, we obtain
$g_{201}(R)\ge214565902402656903/(5\cdot10^{17})>2/5$.
The verifier recomputes the partition sums, the recurrence
\[
k c_{n,k}=n\sum_{j=2}^k(j-1)c_{n,k-j},\qquad c_{n,0}=1,
\]
the outer comparisons, and every step of \eqref{eq:8.3}. It verifies all 399
orders and 1,602 margin comparisons: 396 orders use two radii and three
use three radii, with two comparisons at each radius. The supplement
includes all the bounds and rational inputs needed for this calculation.

\subsection{Inner estimates for orders 7--200}\label{sec:8.3}

For these orders it is useful to expand directly at $U_n$. Let
\[
C(m,h)=\sum_{i=0}^h(-1)^i\binom hi(m-i)!\qquad(0\le h\le m).
\]
This counts permutations on $m$ labels avoiding $h$ specified fixed
positions. A $j$-matching using row set $I$ and column set $J'$ leaves
$n-2j+|I\cap J'|$ such positions. Therefore
\begin{equation}
[z^j]\operatorname{per}(U_n+zX)
=q^{n-j}\sum_{|I|=|J'|=j}
C(n-j,n-2j+|I\cap J'|)\operatorname{per}X[I,J'].
\label{eq:8.5}
\end{equation}
There is no linear term, because all allowed edges have the same
completion count and the entries of $X$ sum to zero. For the quadratic
term, group the two chosen edges by whether their row and column label
sets overlap in zero, one or two labels. Put $T=\operatorname{tr}(X^2)$,
and let $S_h$ be the sum of two-edge matching products with overlap $h$.
Directed two-cycles give $S_2=T/2$. Summing directed paths on three
distinct labels gives
\[
S_1=\sum_j\left[
 \left(\sum_{i\ne j}x_{ij}\right)\left(\sum_{k\ne j}x_{jk}\right)
 -\sum_{i\ne j}x_{ij}x_{ji}\right]=-T.
\]
Since $S_0+S_1+S_2=\sigma_2(X)=s^2/2$, we have
$S_0=(s^2+T)/2$. Substitution in \eqref{eq:8.5} gives
\[
\frac{q^{n-2}}2\left[C(n-2,n-4)s^2+
 \big(C(n-2,n-4)-2C(n-2,n-3)+D_{n-2}\big)T\right].
\]
The coefficient of $T$ inside the brackets is $D_{n-4}$. Thus the
quadratic coefficient is
\begin{equation}
\frac{q^{n-2}}2\left(C(n-2,n-4)s^2+
                         D_{n-4}\operatorname{tr}(X^2)\right).
\label{eq:8.6}
\end{equation}
The completion count equals $D_{n-2}+2D_{n-3}+D_{n-4}$: among the two
unforbidden positions choose zero, one or two fixed points and derange
the rest. Since $|\operatorname{tr}(X^2)|\le s^2$, a lower bound for
\eqref{eq:8.6}, after division by $d_n$, is
\begin{equation}
\kappa_n s^2,\qquad
\kappa_n=\frac{D_{n-2}+2D_{n-3}}
                    {2d_n(n-1)^{n-2}}>0.
\label{eq:8.7}
\end{equation}
The recurrence $D_n=(n-1)(D_{n-1}+D_{n-2})$ also gives
$\kappa_n-\tau_n/2=nq^{n-1}D_{n-3}/(2d_n)>0$ for $n\ge5$.
Thus the simpler quadratic lower bound $\tau_n s^2/2$, used in some
of the certificates, follows from the same exact identity.
The higher coefficients are bounded by either \eqref{eq:5.3}, the expansion at
the scalar matrix $-qQ$, or the subset-projector formula in Appendix \ref{sec:F.4}.
For the scalar bound, let $w$ be the tensor in \eqref{eq:4.3} and set
$w_k=\sqrt{a_{n,k}}\,w$. This scaled tensor satisfies
\[
H_{n,k}(B)=\langle w_k,B^{\otimes k}w_k\rangle,\qquad
\|w_k\|^2=c_{n,k}.
\]
By \eqref{eq:4.4}, its one-factor reduced matrix is $c_{n,k}Q/(n-1)$.
Putting $X^{\mathsf T}$ on one factor on the left and $X$ on a second
factor on the right, as in Lemma \ref{stmt:4.1}, gives
\begin{equation}
|\text{a term with $j\ge2$ copies of $X$}|
\le\frac{c_{n,k}}{n-1}q^{k-j}s^j.
\label{eq:8.8}
\end{equation}
There are $\binom{k}{j}$ such terms. The terms with $j=2$ are instead
summed exactly in \eqref{eq:8.6}; for $j=k$ one may also use any two-sided
coefficient bound. The combined cubic refinement is proved in Appendix \ref{sec:E.4}.
Appendix \ref{sec:F.4} sums the scalar-anchor coefficients before estimating their
projectors; it is needed at the smaller orders.

After division by $s^2$, all the absolute remainder costs used in the
inner certificates are nondecreasing functions of $s\ge0$.
Consequently a positive remainder $\eta_n$ at $s=s_0$ proves
\begin{equation}
\operatorname{per}A\ge T_n+d_n\eta_n s^2\qquad(0\le s\le s_0).
\label{eq:8.9}
\end{equation}
For orders $39\le n\le200$, use the two-sided quartic estimate proved
after \eqref{eq:8.4} before applying polarization. Define
\begin{equation}
\widetilde g_n(R)=g_n(R)+6R^2
 \left(M_{n,4}-\min\{M_{n,4},3a_{n,4}/8\}\right).
\label{eq:8.10}
\end{equation}
Equations \eqref{eq:5.3} and \eqref{eq:8.4} then give
$\operatorname{per}A/d_n\ge\tau_n+\widetilde g_n(R)s^2$ for $r\le R$.
At all 162 stored inner radii $R_n$ for $39\le n\le200$, exact rational
evaluation gives $\widetilde g_n(R_n)>17/1000$. The minimum is at order
39 and lies strictly between $17039/10^6$ and $17040/10^6$.
The supplement's \path{verifiers/inner-bounds/verify.py} recomputes this finite
list using the upper-root convention of \eqref{eq:3.8}--\eqref{eq:3.10}. This single bound
suffices for uniqueness throughout the range. Larger saved margins for
39--66 also use the full-spectrum two-sided bounds of Appendix \ref{sec:C} before
polarization; the order-200 margin below uses the quartic refinement.
Each smaller-order certificate specifies its $s$-radius.
Some smaller-order constants are displayed here to make the scale and
the equality argument explicit.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcc@{}}
\toprule
$n$ & $s_0$ & Positive lower bound for $\eta_n$ \\
\midrule
7 & $3/20$ & $280573136452617/10^{16}\approx0.0281$ \\
8 & $4/25$ & $78629152997699/(2\cdot10^{15})\approx0.0393$ \\
9 & $9/50$ & $242085259921179/10^{16}\approx0.0242$ \\
10 & $19/100$ & $15039777520513/(625\cdot10^{12})\approx0.0241$ \\
11 & $1/5$ & $9228739299417/(125\cdot10^{13})\approx0.00738$ \\
12 & $41/200$ & $26361046302843/(5\cdot10^{15})\approx0.00527$ \\
13 & $41/200$ & $241435040942879/10^{16}\approx0.0241$ \\
\bottomrule
\end{tabular}
\end{center}

\subsection{The closed annuli}\label{sec:8.4}

We first describe the quantities enclosed on each cell. For $r>0$, put
$W=B/r$. Its squared Frobenius norm is one. Its singular values on
$V=\mathbf1^\perp$ are nonnegative numbers $x_1,\allowbreak \ldots,\allowbreak x_{n-1}$
with $\sum x_i^2=1$. The trace identity $\operatorname{tr}B=-1$ gives
$\sum x_i\ge1/r$. Its normalized row and column energies are the
probability vectors $p_i=\sum_jW_{ij}^2$ and $p'_j=\sum_iW_{ij}^2$.
Appendix \ref{sec:B} derives bounds on their decreasing partial sums from the
capacity inequality. The same bounds must be used for the same matrix
in all degrees. This is also true of the entry moment $z=\sum W_{ij}^4$
and the Gram power sums $P_j=\operatorname{tr}((WW^{\mathsf T})^j)$.

For reference, the complete homogeneous symmetric polynomials are
defined by
\[
\sum_{k\ge0}h_k(x)t^k=\prod_i(1-x_it)^{-1}.
\]
They are evaluated by $k h_k=\sum_{j=1}^k(\sum_i x_i^j)h_{k-j}$.
A decreasing probability vector \textbf{majorizes} another if all its initial
partial sums are at least those of the other. Such a vector bounds all
power sums of exponent at least one from above, hence also the $h_k$.
The appendices construct these vectors from the line and spectral
constraints, with outward rational rounding.

For $n\ge8$, on a closed annulus $L\le r\le R$ and a fixed cell
for these statistics, the available estimates have the form
\begin{equation}
\frac{\operatorname{per}A}{d_n}-1
\ge F(r)=a r^2+b r^4-\sum_{k\ge5}e_k r^k,
\qquad a>0,\ e_k\ge0.
\label{eq:8.11}
\end{equation}
Here coefficients may depend on the entire cell, but not on the unknown
matrix or on its radius inside that cell. Since
\[
\frac{F'(r)}{r^3}=\frac{2a}{r^2}+4b-
                                  \sum_{k\ge5}k e_k r^{k-4}
\]
is decreasing for $r>0$, the derivative can change sign only from positive
to negative. A minimum of $F$ on $[L,\allowbreak R]$ is therefore at an endpoint.
If one of the available polynomials exceeds $\tau_n-1$ at both
endpoints, the entire cell is disjoint from the sublevel. Choosing
different polynomials at the two endpoints would not justify this step;
the verifier requires the same choice at both.

At order seven the variable is $u=r^2$. Appendix \ref{sec:K} gives a floor
piecewise affine in a line-variance parameter $y$, with one possible
breakpoint. It suffices to test the endpoints of the $y$ interval and
the clipped breakpoint. At each, the result is a polynomial $f(u)$ of
degree at most four. To certify it on $[L^2,\allowbreak R^2]$, write
\begin{equation}
f(L^2+(R^2-L^2)t)=\sum_{j=0}^4 b_j\binom4j t^j(1-t)^{4-j}.
\label{eq:8.12}
\end{equation}
For $0\le t\le1$ the basis functions are nonnegative and sum to one,
so $f\ge\min_j b_j$. All coefficients are rational. Equivalently,
if the left side is $\sum_{m=0}^4c_m t^m$, then
$b_j=\sum_{m\le j}c_m\binom jm/\binom4m$.
This certifies a whole interval, including its endpoints.

\subsection{The finite data and their coverage}\label{sec:8.5}

The following is the complete cover used for $7\le n\le200$.
All counts refer to closed radial intervals. Each row includes its inner
certificate \eqref{eq:8.9} or \eqref{eq:8.10}, its outer certificate \eqref{eq:8.2}, and the intervening
annuli. The indicated appendices supply additional estimates; earlier
estimates remain available when they give smaller losses.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}lrl>{\raggedright\arraybackslash}X@{}}
\toprule
Orders & Annuli & Certificate key & Additional estimates \\
\midrule
7 & 26 & A7 & Quartic share and harmonic form, Appendix \ref{sec:K} \\
8--9 & 27 & A8 & Signed complementary minors, Appendix \ref{sec:J} \\
10--11 & 28 & A10 & Complementary full degree and marked moments, Appendix \ref{sec:I} \\
12--13 & 34 & A12 & Weighted Gram incidences, Appendix \ref{sec:H} \\
14 & 17 & A14 & Two leading modes, Appendix \ref{sec:G} \\
15--16 & 12 & A15 & Leading singular mode, Appendix \ref{sec:F} \\
17--24 & 39 & A17 & Signed column polarization, Appendix \ref{sec:E} \\
25--38 & 75 & A25 & Signed intermediate contractions, Appendix \ref{sec:D} \\
39--66 & 96 & A39 & Spectral bounds and signed pairings, Appendix \ref{sec:C} \\
67--200 & 327 & A67 & Gaussian tails and selected-line bounds, Appendix \ref{sec:B} \\
\bottomrule
\end{tabularx}
\end{center}

There are 681 annuli over 194 orders. The least saved lower bound on
$(\operatorname{per}A-T_n)/d_n$, under the sublevel hypothesis, in the
replayed bands is $5018994929/10^{15}>1/200000$. These are rational
inequalities on the cells, not evaluations of a finite list of matrices.
The supplement identifies each interval and the exact source and data
used to verify it.

Two joins within the table deserve explicit mention. At order 13 the
four bands are
\[
[354059787/10^9,37/100],\quad[37/100,14/25],\quad
[14/25,3/5],\quad[3/5,19500709/31250000].
\]
The middle endpoints are exact. At order 14 the first sixteen annuli
end at $\frac{153886057971}{256000000000}$ and the last starts at that very
number, ending at $614253831/10^9$. Conditional estimates for other
order-14 regions are unnecessary for this cover.

At order seven the outer witness is $k=3$ and
$t=175331039/500000000$. Equation \eqref{eq:8.1} becomes
\[
\operatorname{per}A\ge d_4(5/6)^{15}
                  \exp(5s^2/21+s^4/98).
\]
Its degree-12 lower Taylor polynomial exceeds $T_7$ at that $t$.
The 26 annuli span
\[
L=\frac{86986589}{200000000}\le r\le
R=\frac{89906961}{125000000}.
\]
The exact join margins are
\[
\frac16+(3/20)^2-L^2=\frac{2435237}{120000000000000000}>0,
\qquad
R^2-\frac16-t=\frac{2516563}{46875000000000000}>0.
\]
The two join margins are approximately $2.03\cdot10^{-11}$ and
$5.37\cdot10^{-11}$, respectively. The order-seven interval verification
gives the positive sublevel excess
$196261929/25000000000000$ on every accepted cell. Its rational
quadratic forms have 216 positive principal minors in 40 blocks; the
smallest is $640049862481/529420500000000$. Appendix \ref{sec:K} contains the
four rows of prices and the matrix construction. Thus the inequality
and the uniqueness step at the smallest new annular order are explicit.

For a complete example, order 200 uses the input
\path{data/orders-67-200/cutoff-orders/n-0200.json} and verifier A67.
First take $k=19$, $t=47789497/500000000$ in \eqref{eq:8.2}. This places every
target-sublevel matrix inside $r<R_{\rm out}=12687261/40000000$, since
$R_{\rm out}^2>1/199+t$. Recall that $r=\|A-J/n\|_F$, whereas
$s=\|A-U_n\|_F$.

On the annulus $[3/25,\allowbreak R_{\rm out}]$, the polynomial $F$ of \eqref{eq:8.11},
using Appendix \ref{sec:B}'s bounds and the absolute fifth-degree estimate, has
the certified endpoint floors
\[
F(3/25)\ge\frac{3534165964217}{500000000000000},\qquad
F(R_{\rm out})\ge\frac{1062569449777}{40000000000000}.
\]
Both exceed $\tau_{200}-1\le2511513287657/10^{15}$. Subtracting this
target-excess bound from the smaller floor gives exactly
$4556818640777/10^{15}>0$ (approximately $4.56\cdot10^{-3}$). The endpoint principle excludes the entire
annulus using the same polynomial at both endpoints.

For $r\le3/25$, \eqref{eq:8.10} gives the positive inner coefficient
$\widetilde g_{200}(3/25)\ge203004992513305311/(5\cdot10^{17})$,
forcing $s=0$. Section \ref{sec:8.2} starts at 201 and ends at 599;
Proposition \ref{stmt:6.1} starts at 600. These are consecutive integer ranges.

\subsection{Exact reproduction}\label{sec:8.6}

Extract \path{supplement-v2.tar.gz} and run from its \path{supplement-v2} directory:

{\small
\begin{verbatim}
python3 verify.py --full --work-dir ../verification-run
\end{verbatim}
}

The supplement README gives the setup and execution instructions,
dependencies, and measured full-run time and peak memory. The driver prints
\path{PASS} only after every required stage and the comparisons with the exact
claims printed here succeed, including all 681 annuli, 399 radius
iterations, 59 analytic constant checks, and the joins. Source hashes alone
do not count as a successful arithmetic replay.

The keys in the coverage table identify the following data directories and
verification programs. Paths are relative to the extracted supplement;
its README specifies the individual input filenames.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{0.48\linewidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Key & Data directory & Verifier \\
\midrule
A7 & \path{data/order-7/} & \path{verifiers/order-7/verify.py} \\
A8 & \path{data/orders-8-9/} & \path{verifiers/orders-8-9/verify.py} \\
A10 & \path{data/orders-10-11/} & \path{verifiers/orders-10-11/verify.py} \\
A12 & \path{data/orders-12-13/orders/} & \path{verifiers/orders-12-13/verify.py} \\
A14 & \path{data/order-14/orders/} & \path{verifiers/order-14/verify.py} \\
A15 & \path{data/orders-15-16/orders/} & \path{verifiers/orders-15-16/verify.py} \\
A17 & \path{data/orders-17-24/orders/} & \path{verifiers/orders-17-24/verify.py} \\
A25 & \path{data/orders-25-38/orders/} & \path{verifiers/orders-25-38/verify.py} \\
A39 & \path{data/orders-39-66/orders/} & \path{verifiers/orders-39-66/verify.py} \\
A67 & \path{data/orders-67-200/cutoff-orders/} & \path{verifiers/orders-67-200/verify_cutoff.py} \\
\bottomrule
\end{tabularx}
\end{center}

Order 13 additionally uses \path{data/order-14/orders/n-0013.json};
order 14 additionally uses
\path{data/orders-15-16/orders/n-0014.json}. The join verifier
\path{verifiers/joins/verify_joins.py} assembles the precise bands described in
\S{}8.5. The radius-iteration input is
\path{orders-201-599/data/radii/exact-atlas.json}, checked by
\path{orders-201-599/verifiers/radii/verify_envelopes.py}. The weighted-square
inputs are in \path{data/order-5/} and \path{data/order-6/}; their independent checks
are included in the join stage. The 59 analytic checks are implemented in
\path{verifiers/analytic-constants/independent_manuscript_checks.py}.

The supplement has a manifest of file hashes, all rational inputs, the
verification programs, and a driver that runs them in a separate working
copy. The order-five coefficient expansion and the order-six injective
evaluation test are described in Section \ref{sec:7}. For the annuli, the verifiers
reconstruct the coefficient bounds and all cell exclusions. They use
rational upper roots and exponential bounds, exact principal minors, and
the endpoint or Bernstein tests just proved. Interval subdivision may
change the enclosure, but a cell is accepted only after the corresponding
strict rational inequality passes. Exact comparisons check coverage of
the whole spectral range, all radial joins, and both inner and outer
inequalities.

Candidate searches and floating optimization are not premises of the
proof. In particular, the harmonic prices are verified by rational
positive-definiteness tests after they have been chosen. Saved reference
receipts are comparison data. Fresh verification clears replay caches and
recomputes the inequalities; independent stages compare the retained
reference data with the new results.
The mathematical implication of each check has been proved above and in
the appendices. The data are therefore finite witnesses for the stated
inequalities, with no assumption about the behavior at unsampled matrices.

\section{Proof of Theorem \ref{stmt:1.1}}\label{sec:9}

\begin{proof}

Counting derangements gives $\operatorname{per}U_n=T_n$.
It suffices to prove that every $A\in\Omega_n^0$ satisfying
$\operatorname{per}A\le T_n$ equals $U_n$.

For $2\le n\le6$, Section \ref{sec:7} proves this directly or by the cited
order-four theorem. For $7\le n\le200$, \eqref{eq:8.2} places every such matrix
inside the certified outer radius. The closed annuli of Section \ref{sec:8.5}
exclude the entire intervening region by \eqref{eq:8.11} or \eqref{eq:8.12}, with the
estimates proved in Appendices \ref{sec:B}--\ref{sec:K}. The remaining inner region satisfies
\eqref{eq:8.9} for orders 7--38 or \eqref{eq:8.10} for orders 39--200, with positive coefficient. Hence
$s^2=0$ there. For $201\le n\le599$, the terminating iterations of
Section \ref{sec:8.2} give the same conclusion. Finally, Proposition \ref{stmt:6.1} covers
every $n\ge600$. All inequalities used allow zero entries, so the
argument also covers the boundary. Thus $A=U_n$ in every order, proving
the minimum and its uniqueness.

\end{proof}

\appendix

\section{Elementary constant estimates}\label{sec:A}

The estimates here involve fixed rational expressions and elementary series.
They supply all constants used in Section \ref{sec:5}.

For \(x\ge1\),
\(\log x\ge2(x-1)/(x+1)\), as follows by differentiation.
From the first bound in \eqref{eq:5.5}, valid also without \(k\le K\), we obtain
for \(n\ge600\)

\begin{equation}
a_{n,k}\le
\begin{cases}
11/10,&k\le10,\\
5/4,&k\le16,\\
9/2,&k\le40.
\end{cases}
\label{eq:A.1}
\end{equation}

Indeed, the respective bounds on \(\log a_{n,k}\) are
\(15/197<2/21\), \(8/39<2/9\), and \(260/187<22/15\).
These are lower bounds for \(\log(11/10)\), \(\log(5/4)\),
and \(\log(9/2)\), the last because
\(\log(9/2)=2\log(3/2)+\log2\ge4/5+2/3\).
The estimate \(e<11/4\) used in \eqref{eq:5.5} follows, for example, by
bounding its Taylor-series tail from degree four by
\((1/24)/(1-1/5)\).

For integers \(m\ge2\) and \(0<q<1\), define

\begin{equation}
E_m(q)=\sum_{k=m}^{\infty}(k+1)q^k
=\frac{q^m(m+1-mq)}{(1-q)^2}.
\label{eq:A.2}
\end{equation}

When \(q(m+2)/(m-1)<1\), consecutive terms of
\(\binom{k}{2}(k+1)q^k\) have decreasing ratios
\(q(k+2)/(k-1)\). Hence

\begin{equation}
\sum_{k=m}^{\infty}\binom{k}{2}(k+1)q^k
\le F_m(q):=
\frac{\binom m2(m+1)q^m}{1-q(m+2)/(m-1)}.
\label{eq:A.3}
\end{equation}

For the absolute bound, set \(R=1/4\) and use the six constants
\((C_5,\allowbreak \ldots,\allowbreak C_{10})=(2,\allowbreak 5,\allowbreak 11,\allowbreak 22,\allowbreak 47,\allowbreak 113)\) from Lemma \ref{stmt:3.1}.
Equations \eqref{eq:A.1}--\eqref{eq:A.2} bound the low-degree loss by

\begin{equation}
\begin{aligned}
L_{\mathrm{abs}}={}&
\frac{11}{10}\left(\frac1{900}+\frac38R^2
+\sum_{k=5}^{10}C_kR^{k-2}\right)\\
&+\frac{5}{4}\frac{E_{11}(1/2)}{2R^2}
+\frac{13}{4}\frac{E_{17}(1/2)}{2R^2}\\
={}&\frac{35408699}{147456000}<\frac{241}{1000}.
\end{aligned}
\label{eq:A.4}
\end{equation}

The first tail uses \(a_{n,k}\le5/4\) through degree 16.
The extra \(13/4=9/2-5/4\) supplies the larger bound in degrees
17 through 40; extending both sums to infinity increases the bound.
Also,

\begin{equation}
\frac{E_{41}(13/20)}{2R^2}<\frac1{40000}.
\label{eq:A.5}
\end{equation}

For the high-degree estimate, the positive logarithmic series gives

\begin{equation}
\log(8/5)
>2\sum_{j=0}^{3}\frac{(3/13)^{2j+1}}{2j+1}
=\frac{1032220128}{2196198095}>\frac{47}{100}.
\label{eq:A.6}
\end{equation}

Consequently
\(\Phi(3/8)=3/5-\log(8/5)<13/100\).
Finally, \(e^2>7\), by its positive Taylor series through degree five,
and \(24/(599\cdot7)<3/500\). This proves \eqref{eq:5.8}.

For the relative bound, set \(R=1/12\) and use the five constants in
\eqref{eq:5.9}. The low-degree loss is at most

\begin{equation}
\begin{aligned}
L_{\mathrm{rel}}
&=\frac{11}{10}\left(\frac1{900}
+\sum_{k=4}^{8}\binom{k}{2}C_kR^{k-2}\right)
+\frac92\frac{F_9(1/6)}{2R^2}\\
&=\frac{470701201}{3452544000}<\frac7{50}.
\end{aligned}
\label{eq:A.7}
\end{equation}

Here the tail uses \(a_{n,k}\le9/2\) in degrees 9 through 40.
Furthermore,

\begin{equation}
\frac{F_{41}(13/60)}{2R^2}<\frac1{1000}.
\label{eq:A.8}
\end{equation}

For \(0\le z<1\),

\[
\Phi(z)=\int_0^z\frac{t}{(1-t)^2}\,dt
\le\frac{z^2}{2(1-z)^2}.
\]

Thus \(\Phi(1/8)\le1/98\) and
\(2/15-\Phi(1/8)>1/10\).
The function \(ne^{-n/10}\) decreases for \(n\ge600\).
Equation \eqref{eq:5.11} follows from
\(64800e^{-60}<1/1000\), using the single positive Taylor term
\(60^6/6!=64800000\). This completes the constant estimates.

\section{Gaussian coefficients and selected-line bounds}\label{sec:B}

This appendix supplies Gaussian tails at every degree $2\le k\le n$, line-profile partition bounds through degree 70, and signed low-degree floors for certificate key \textbf{A67} (orders 67--200) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{A finite-dimensional Gaussian bound}\label{sec:B.1}

A matrix $B$ is centered when $B\mathbf1=0$ and $\mathbf1^{\mathsf T}B=0$.

Write $\Pi=J/n$, $B=A-\Pi$, $r=\|B\|_F$, $u=r^2$,
$d_n=n!/n^n$, and $a_{n,k}=n^k/(n)_k$.
The same definitions of $r$ and $u$ apply to arbitrary centered matrices
in this section. Let $\sigma_k(B)$ be the sum of its $k\times k$
subpermanents and $H_{n,k}(B)=a_{n,k}\sigma_k(B)$. The expansion at
the all-entry uniform matrix is
\[
\frac{\operatorname{per}(\Pi+B)}{d_n}=\sum_{k=0}^n H_{n,k}(B).
\]

\begin{lemma}[Gaussian coefficients]\label{stmt:B.1}

For every complex centered $n\times n$ matrix $B$ and $1\le k\le n$, the two-sided bounds \eqref{eq:B.1} and \eqref{eq:B.2} hold. Here $s$ is its singular spectrum on $\mathbf1^\perp$ and, in \eqref{eq:B.2}, $x=s/\|B\|_F$ when $B\ne0$. No entry sign or permanent-sublevel hypothesis is required.

\end{lemma}

\begin{proof}

If $s_1,\allowbreak \ldots,\allowbreak s_{n-1}$ are the singular values of $B$ on
$\mathbf1^\perp$, including zeros, and $h_k(s)$ is their complete
homogeneous symmetric polynomial, then for every complex centered $B$
and $1\le k\le n$,
\begin{equation}
\boxed{\;
|H_{n,k}(B)|\le \frac{h_k(s)}{b_{n,k}},
\qquad b_{n,k}=\binom nk (k/n)^k(1-k/n)^{n-k}.
\;}
\label{eq:B.1}
\end{equation}
At $k=n$ the convention is $b_{n,n}=1$.

For the Gaussian reduction of Davis \cite{ref10}, take a singular value decomposition
$B=LM^*$ with $LL^*=(BB^*)^{1/2}$, $MM^*=(B^*B)^{1/2}$.
Let $Z=(G+iH)/\sqrt2$, where $G,\allowbreak H$ are independent real Gaussian
vectors with mean zero and covariance $I$. This is a standard proper
complex Gaussian vector. For the elementary symmetric polynomial $e_k$,
Wick's formula gives
$\sigma_k(B)=\mathbb E[e_k(LZ)\overline{e_k(MZ)}]$. Both Gaussian
outputs are centered in the sense of having coordinate sum zero almost
surely. Cauchy--Schwarz reduces the desired bound to each output
$Y=LZ,\allowbreak MZ$, whose covariance has nonzero eigenvalues among $s$.
For a deterministic zero-sum complex vector $y$, put $V=\sum |y_i|^2$.
On $|z|=t$, arithmetic--geometric mean gives
\[
\left|\prod_i(1+zy_i)\right|^2
\le\left(\frac{\sum_i |1+zy_i|^2}{n}\right)^n
=(1+t^2V/n)^n.
\]
Cauchy's estimate and $t^2V/n=k/(n-k)$ imply
$|e_k(y)|^2\le V^k n^{n-k}/[k^k(n-k)^{n-k}]$.
The case $V=0$ is immediate and $k=n$ follows by sending $t$ to
infinity. For $Y$ above, $\|Y\|_2^2$ has the distribution of a sum of
independent mean-one exponential variables with weights $s_i$.
Its $k$th moment is $k!h_k(s)$. Taking expectations and multiplying
by $a_{n,k}$ proves \eqref{eq:B.1}.

If $r>0$, set $x_i=s_i/r$. Then $\sum_i x_i^2=1$,
$\sum_i x_i\le\sqrt{n-1}$, and $\sum_i x_i^j\le1$ for $j\ge2$.
For each $0<z<1$, the positive generating series of $h_k$ gives
\begin{equation}
h_k(x)z^k\le\prod_i(1-zx_i)^{-1}
\le\frac{\exp(z(\sqrt{n-1}-1))}{1-z}.
\label{eq:B.2}
\end{equation}
The last inequality follows by expanding the logarithm and treating the
linear power separately. Equations \eqref{eq:B.1}--\eqref{eq:B.2} bound the normalized $k$th
coefficient directly. In particular the $k=n$ bound has neither a
factorial penalty nor a binomial probability penalty. The verifier chooses
the least upper bound from $z$ in
$\{0.60,\allowbreak 0.75,\allowbreak 0.85,\allowbreak 0.90,\allowbreak 0.94,\allowbreak 0.96,\allowbreak 0.98,\allowbreak 0.99\}$, all rational.

\end{proof}

\subsection{Line constraints at the target sublevel}\label{sec:B.2}

\begin{lemma}[Selected-line profile]\label{stmt:B.2}

Let $A\in\Omega_n^0$, $\operatorname{per}A\le T_n$, and $1/\sqrt{n-1}\le L\le\|A-\Pi\|_F\le R$. Inequality \eqref{eq:B.3} holds for every set of $k<n$ rows or columns. The rational quantities $V_k$, $\mu$, and $M_h$ in \eqref{eq:B.4}--\eqref{eq:B.5} bound each top-$k$ deviation sum, each squared line norm of $B$, and each normalized line moment of order $h/2$ for $h\ge2$, respectively, throughout this sublevel annulus.

\end{lemma}

\begin{proof}

Assume $A\in\Omega_n^0$ and $\operatorname{per}A\le T_n$.
Let $v_i$ denote the squared $U_n$-centered deviation of a row,
and use the same notation for column deviations when working by columns.
Their sum on either side is $u-1/(n-1)$.
For any set $K$ of $k<n$ columns the selected-column capacity
inequality and the column entropy estimate give
\begin{equation}
\begin{aligned}
\operatorname{per}A&\ge d_{n-k}G(n-1)^k
\exp\!\left(c\sum_{j\in K}v_j+\frac16\sum_{j\in K}v_j^2\right),\\[3pt]
c&=\frac12+\frac1{3(n-1)},\qquad G(m)=((m-1)/m)^{m-1}.
\end{aligned}
\label{eq:B.3}
\end{equation}
This holds also by rows. Davis \cite{ref10} gives another derivation of the selected-column product bound. Section \ref{sec:2} uses stable differential pairing and supplies the entropy refinement in \eqref{eq:B.3}.

If $x=T_n/[d_{n-k}G(n-1)^k]-1\ge0$, a rational upper bound $V_k$
on $(x-x^2/2+x^3/3)/c$ therefore bounds the sum of the $k$ largest
line deviations. For $r\in[L,\allowbreak R]$ with $L\ge1/\sqrt{n-1}$, the
largest $v_i$ plus the largest $k-1$ remaining $v_j$ have sum at
least $v_i+(k-1)(u-1/(n-1)-v_i)/(n-1)$. The line energy of $B$
exceeds $v_i$ by $1/[n(n-1)]$, since the corresponding line in
$U_n-\Pi$ is orthogonal to the deviation. Consequently the following
number bounds every row and column squared norm of $B$:
\begin{equation}
\mu=\frac1{n(n-1)}+
\min_k\frac{(n-1)V_k-(k-1)(L^2-1/(n-1))}{n-k}.
\label{eq:B.4}
\end{equation}
All $1\le k\le\min(n-1,\allowbreak \lfloor\sqrt{2n}\rfloor+3)$ are used.

For normalized line weights $p_i=\|B_{i,*}\|_2^2/u$, let
$p_*$ be bounded above by $\min(1,\allowbreak \mu/L^2)$. Ordered top-$k$ mass is
at most $w_k=\min(1,\allowbreak (V_k+k/[n(n-1)])/L^2)$, and each weight outside
the top $k$ is at most $\min(p_*,\allowbreak w_k/k)$. Thus for $h\ge2$,
\begin{equation}
\sum_i p_i^{h/2}\le
\min\left(p_*^{(h-2)/2},
\min_k\left[w_k p_*^{(h-2)/2}
+(1-w_k)\min(p_*,w_k/k)^{(h-2)/2}\right]\right)=:M_h.
\label{eq:B.5}
\end{equation}
The identical calculation bounds column moments. All roots in these
bounds are rounded upwards. These upper bounds use the full selected-line
profile as well as the Frobenius radius.

\end{proof}

\subsection{Centered coefficients with the line constraints}\label{sec:B.3}

\begin{lemma}[Absolute partition costs]\label{stmt:B.3}

Let $B$ be real centered with $r=\|B\|_F>0$. Suppose both normalized line-energy vectors have maximum at most $p_*$ and moments of order $h/2$ at most $M_h$. The weighted partition sum below bounds $|\sigma_k(B)|/r^k$. A shape with $b$ blocks also has contraction cost at most $p_*^{(k-2b)/2}(n)_b/n^b$. Both are two-sided bounds for $2\le k\le n$ under these line hypotheses.

\end{lemma}

\begin{proof}

Let $\alpha,\allowbreak \delta$ be set partitions of the $k$
marked edges, identifying row and column labels respectively. The
zero-margin inclusion--exclusion formula is
\[
k!\sigma_k(B)=\sum_{\alpha,\delta}\nu(\alpha)\nu(\delta)
 I_{\alpha,\delta}(B),\qquad
\nu(\alpha)=\prod_{E\in\alpha}(-1)^{|E|-1}(|E|-1).
\]
Here $I$ sums over distinct labels of the blocks on each side and only
blocks of size at least two survive. Indeed the unrestricted partition
formula uses the ordinary partition Möbius coefficients. Zero margins
kill singleton blocks before regrouping by the actual identifications.
As shown in the derivation of \eqref{eq:3.7}, the resulting weight for a block
of size $h\ge2$ is
\[
h!\,[z^h]\big((1+z)e^{-z}\big)=(-1)^{h-1}(h-1).
\]

Take absolute values, discard distinct row labels, and apply Hölder at
each row block. A block of degree $h$ costs at most the product of the
column Euclidean norms of its incident factors. Summing the resulting
product over column labels gives $|I|\le r^k\prod_{E\in\delta}M_{|E|}$.
By transposition the same bound uses $\alpha$. Their geometric mean
yields the upper constant
\[
\frac1{k!}\left(\sum_\alpha|\nu(\alpha)|
 \prod_{E\in\alpha}\sqrt{M_{|E|}}\right)^2
\]
for $|\sigma_k|/r^k$. For an explicit recurrence, put $S_0=1$, $S_1=0$, and
\[
S_k=\sum_{h=2}^k\binom{k-1}{h-1}(h-1)\sqrt{M_h}\,S_{k-h}.
\]
The block of the first labeled edge has $h-1$ other labels; choosing them
and then partitioning the remaining labels proves the recurrence. Thus
$S_k^2/k!$ is the displayed absolute coefficient bound. It is evaluated
through degree 30.
An additional bound retains distinctness on one side. For $b$ blocks
on that side, replace each factor $p_j^{h/2}$ by
$p_*^{(h-2)/2}p_j$. Maclaurin bounds the remaining sum over ordered
distinct labels by $(n)_b/n^b$. Thus the contraction costs at most
$r^k p_*^{(k-2b)/2}(n)_b/n^b$. Apply this on the side with fewer blocks. To count shapes by block number
use $S_{0,0}=1$ and
\[
S_{k,b}=\sum_{h=2}^k\binom{k-1}{h-1}(h-1)S_{k-h,b-1},
\]
with impossible indices zero. For a pair of block counts $b,\allowbreak c$, use the
cost with $\min(b,\allowbreak c)$ blocks and weight $S_{k,b}S_{k,c}/k!$.
The same marked-block argument proves this recurrence, used through
degree 70. Both estimates cover arbitrary rank and support.

\end{proof}

\begin{lemma}[Trace and operator norm]\label{stmt:B.4}

For $A\in\Omega_n^0$, put $d=n-1$ and $\eta=\|A-\Pi\|_{2\to2}$. If $1/\sqrt d\le r\le R<1$, then $\eta\le[1+\sqrt{(d-1)(dr^2-1)}]/d$. Consequently $|H_{n,k}(B)|\le c_{n,k}r^2\eta^{k-2}/d$ for $k\ge2$, with the operator-to-Frobenius ratio evaluated at $R$ for the whole annulus. This uses the zero diagonal, but not the sublevel hypothesis.

\end{lemma}

\begin{proof}

For $A\in\Omega_n^0$, set $B=A-\Pi$, where
$\Pi=J/n$. The zero row and column sums imply that $B$ preserves
$\mathbf1^\perp$ and annihilates $\mathbf1$. Since $A$ has zero diagonal,
\[
\operatorname{tr}(B|_{\mathbf1^\perp})
=\operatorname{tr}B=\operatorname{tr}A-\operatorname{tr}\Pi=-1.
\]
Let $d=n-1$ and
$\eta=\|B\|_{2\to2}$. The first singular term contributes trace of
absolute value at most $\eta$. The remaining trace has absolute
value at most $\sqrt{(d-1)(r^2-\eta^2)}$ by nuclear--Frobenius
Cauchy--Schwarz. Hence
\[
\eta\le\frac{1+\sqrt{(d-1)(d r^2-1)}}d .
\]
On $1/\sqrt d\le r\le R<1$, the corresponding upper bound for
$\eta/r$ increases with $r$. To see this, differentiate
$x+\sqrt{(d-1)(d-x^2)}$ for $x=1/r\ge1$. Thus at each degree the
existing isotropic bound
$c_{n,k}r^2\eta^{k-2}/(n-1)$ for $|H_{n,k}|$ can use the upper
operator-to-Frobenius ratio evaluated at $R$. The coefficients
$c_{n,k}$ come from
$\exp(n[\log(1-z)+z/(1-z)])$. The one-Bernoulli bound is also
replayed with its original Cauchy/Chebyshev constant
$2^{k-1}\sqrt{(k+1)(1+1/k)^k}$.

\end{proof}

\begin{lemma}[Cubic, quartic and quintic floors]\label{stmt:B.5}

For $n\ge5$ and $A\in\Omega_n^0$, suppose every squared line norm of $B=A-\Pi$ is at most $\mu$ and $r\le R$. With $u=r^2$, the exact identities below imply $\sigma_3\ge2(u^2-u)/(3n)$, $\sigma_4\ge u^2/8-5\mu u/4$, and $\sigma_5\ge-[24/(5n^3)+8\mu^{3/2}+2R\mu]u-4u^2/(3n)$. The sublevel assumption is needed only when $\mu$ is supplied by Lemma \ref{stmt:B.2}.

\end{lemma}

\begin{proof}

Write $u_i=\sum_j b_{ij}^2$ and
$v_j'=\sum_i b_{ij}^2$. For $b_{ij}\ge-a$ with $a=1/n$, sum
$(b_{ij}+a)(b_{ij}-u/n)^2\ge0$. The zero total sum gives
$\sum b_{ij}^3\ge(u^2-u)/n$, so
$\sigma_3\ge 2(u^2-u)/(3n)$.
The exact fourth identity is
\[
\sigma_4=\frac{u^2}8+\frac{\|BB^T\|_F^2}{4}
-\frac34\left(\sum_i u_i^2+\sum_j (v_j')^2-2\sum_{ij}b_{ij}^4\right).
\]
The Gram squared norm is at least either line-fourth sum and each such
sum is at most $\mu u$. Thus
$\sigma_4\ge u^2/8-5\mu u/4$.
For a signed alternative to the absolute fifth tail bound, return to the
ordinary partition expansion with unrestricted block labels. A block of
size $h$ has weight $(-1)^{h-1}(h-1)!$. Zero margins eliminate singletons,
leaving types $(5)$ and $(3,\allowbreak 2)$, with weights $24$ and $-2$.
The pair $(5),\allowbreak (5)$, divided by $5!$, contributes
$(24/5)\sum b_{ij}^5$. There are ten partitions of type $(3,\allowbreak 2)$,
so each mixed-type case contributes a term with coefficient $-4$.
For the pair $(3,\allowbreak 2),\allowbreak (3,\allowbreak 2)$ the triple blocks have the following overlaps;
each ordered pair has weight $4$ before division by $5!$.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lcl@{}}
\toprule
Triple-block overlap & Ordered pairs & Contribution \\
\midrule
One slot & 30 & $\sum_{ij}u_i v'_j b_{ij}$ \\
Two slots & 60 & $2\langle BB^{\mathsf T}B,\allowbreak B^{\circ2}\rangle$ \\
Three slots & 10 & $(u/3)\sum_{ij}b_{ij}^3$ \\
\bottomrule
\end{tabular}
\end{center}

Thus the exact fifth-degree identity is
\[
\sigma_5(B)=\frac{24}5\sum b_{ij}^5
-4\sum_i u_i\sum_j b_{ij}^3
-4\sum_j v_j'\sum_i b_{ij}^3
+\frac u3\sum b_{ij}^3
+2\langle BB^TB,B\circ B\rangle
+\sum_{ij}u_i v_j' b_{ij}.
\]
The first term is bounded below by $-24a^3u/5$.
The next two together cost at most $8\mu^{3/2}u$, using
$\max|b_{ij}|\le\sqrt\mu$ and the line-fourth sums.
The fourth and last terms cost at most $4au^2/3$.
Each entry of $BB^TB$ is bounded in absolute value by
$\eta\sqrt{u_i v_j'}\le R\mu$. Combining these gives
\[
\sigma_5\ge
-\left(\frac{24}{5n^3}+8\mu^{3/2}+2R\mu\right)u
-\frac4{3n}u^2 .
\]

\end{proof}

\section{Spectral bounds and signed pair partitions}\label{sec:C}

This appendix supplies spectral bounds at every degree, distinct-label bounds through degree 18, and signed paired improvements at even degrees 6--18 for certificate key \textbf{A39} (orders 39--66) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{Extremizing the Gaussian coefficient}\label{sec:C.1}

\begin{lemma}[Extremal Gaussian spectrum]\label{stmt:C.1}

For $d\ge2$ and $k\ge1$, the maximum $M_{d,k}$ of $h_k(x)$ on $x\ge0$, $\sum x_i^2=1$, is attained at \eqref{eq:C.1}. The positive-coefficient interval evaluation below bounds this maximum from above. Set $M_{d,0}=1$; for $d=1$ the only vector is $(1)$.

\end{lemma}

\begin{proof}

Let \(h_k\) be the complete homogeneous symmetric polynomial in \(d\) variables. On \(x_i\ge0,\allowbreak \ \sum_i x_i^2=1\), a maximum is attained at
\begin{equation}
x=(t,b,\ldots,b),\qquad d^{-1/2}\le t\le1,\quad b=\sqrt{(1-t^2)/(d-1)} .
\label{eq:C.1}
\end{equation}
The statement for one coordinate is immediate. For \(k=1,\allowbreak 2\) the equal point maximizes \(h_k\), using \(2h_2=(\sum x_i)^2+1\). For \(k\ge3\), the derivative at a zero coordinate is \(h_{k-1}(x)>0\). Adding that coordinate while scaling the other coordinates by \(\sqrt{1-\varepsilon^2}\) excludes a boundary maximum. At an interior critical point every coordinate is a positive root of the same strictly convex polynomial
\[
 f(z)=\sum_{j=0}^{k-1}h_{k-1-j}(x)z^j-\lambda z .
\]
This derivative formula follows by differentiating \(\prod_i(1-x_i z)^{-1}\). If there are two distinct roots, \(f'\) at the larger root is positive. If two coordinates equal that larger value \(a\), vary them in the tangent direction \(e_i-e_j\). The constrained second variation is \(2f'(a)>0\). Indeed the derivatives of the common coefficients cancel in the difference of the two gradient components. This excludes such a maximum and proves \eqref{eq:C.1}.

Write \(M_{d,k}\) for this maximum, with \(M_{d,0}=1\). Positive coefficients permit a rational upper enclosure on each interval \([\ell,\allowbreak h]\) of \(t\) by evaluating
\[
 \sum_{j=0}^k h^{k-j}\binom{d+j-2}{j}
                  \left(\sqrt{(1-\ell^2)/(d-1)}\right)^j .
\]
An interval with \(d h^2<1\) can be skipped. The certificate generator divides \([0,\allowbreak 1]\) into 96 equal intervals and rounds upwards. The verifier uses 192 intervals and Newton's power-sum recurrence.

\end{proof}

\subsection{Bounds on the same singular spectrum}\label{sec:C.2}

\begin{lemma}[Two-sided spectral bounds]\label{stmt:C.2}

Let $n\ge3$ and let $B$ be real centered with Frobenius norm one and $\ell\le\|B\|_{\rm op}\le h$. With $d=n-1$, $Q=I-J/n$, $a_k=n^k/(n)_k$, $H_k=a_k\sigma_k$, and the constants below, \eqref{eq:C.2} bounds $|H_k(B)|$ for $2\le k\le n$. No sublevel hypothesis is required.

\end{lemma}

\begin{proof}

Normalize \(B\) to Frobenius norm one in this section. Write \(x_i\) for its singular values on \(\mathbf1^\perp\), including zeros. If \(\ell\le\max x_i\le h\), let
\[
 G_k=\min\left(M_{d,k},\ \sum_{j=0}^k h^{k-j}(1-\ell^2)^{j/2} M_{d-1,j}\right).
\]
Separating one largest coordinate shows \(h_k(x)\le G_k\). Also \(h_k(x^2)\le V_k\), where \(V_k\) is \(h_k\) on \(\lfloor1/h^2\rfloor\) copies of \(h^2\), one remainder \(1-\lfloor1/h^2\rfloor h^2\), and zeros. Here \(x^2\) means the vector of squares. The filled vector majorizes \(x^2\). Its power sums dominate termwise, so its complete homogeneous coefficients dominate by Newton's recurrence.

Let \(b_k=\binom nk(k/n)^k(1-k/n)^{n-k}\), including \(b_n=1\). The Gaussian estimate in Appendix \ref{sec:B} gives \(|H_k(B)|\le h_k(x)/b_k\). To retain the information in the squared singular values, write
\[
 H_k(B)=\langle w,B^{\otimes k}w\rangle,\qquad
 w=\sqrt{a_k k!}\,Q^{\otimes k}\sum_{|I|=k}\ \mathop{\bigodot}_{i\in I} e_i .
\]
Here \(\odot\) averages over the slot permutations. The identity follows by expanding a subpermanent. The tensor is symmetric in its slots and invariant under simultaneous permutation of labels. Its squared norm \(c_k=H_k(Q)\) is the coefficient of \(z^k\) in \((1-z)^n\exp(nz/(1-z))\) through degree \(n\), by expanding the permanent of \(\Pi+zQ\). The reduced quadratic form on one slot is \((c_k/d)Q\) because it commutes with all label permutations, vanishes on \(\mathbf1\), and has trace \(c_k\).

For a positive semidefinite matrix \(C\) on \(\mathbf1^\perp\) with eigenvalues \(x_i\), expand \(w\) in an orthonormal eigenbasis. The weights on the products of eigenvalues are squares. Bounding each product by the arithmetic mean of the \(k\)-th powers of its factors gives \(H_k(C)\le(c_k/d)\sum x_i^k\). In particular \(H_k(C^{2/k})\le c_k/d\). A singular value decomposition and Cauchy--Schwarz allow \(B\) to split into positive powers \(\alpha,\allowbreak 2-\alpha\) on its left and right singular spaces in the two squared norms. With \(\alpha=0\) use the identity on \(\mathbf1^\perp\). With \(\alpha=2/k\), use Hölder on the positive monomials to get
\[
 h_k(x^{\,2-2/k})\le h_k(x)^{2/k}h_k(x^2)^{1-2/k}.
\]
Combining the equal split, the Gaussian bound, and the last two splits gives, for \(k\ge2\),
\begin{equation}
|H_k(B)|\le\min\left\{
 (c_k/d)h^{k-2},\quad G_k/b_k,\quad
 \sqrt{c_k V_k/b_k},\quad
 \sqrt{c_k/(d b_k)}\,G_k^{1/k}V_k^{1/2-1/k}\right\}.
\label{eq:C.2}
\end{equation}
For arbitrary \(r>0\) multiply by \(r^k\) and take \(x_i\) from \(B/r\). All these are two-sided estimates for any real centered matrix. For the final term, an upper rational \(g\) with \(g^k V_k\ge G_k\) gives \(g\sqrt{c_k V_k/(d b_k)}\) when \(G_k,\allowbreak V_k\) denote the chosen upper enclosures (by Lemmas \ref{stmt:B.1}--\ref{stmt:B.2}).

\end{proof}

\subsection{Distinct labels and signed even coefficients}\label{sec:C.3}

\begin{lemma}[Distinct labels and signed pairings]\label{stmt:C.3}

Let $A\in\Omega_n^0$ lie in a target-sublevel annulus $L\le r\le R$, with $\ell\le\|B/r\|_{\rm op}\le h$. The prefix construction below majorizes both normalized line-energy vectors and gives the absolute shape cost \eqref{eq:C.3}. At degree $2m$, the fully paired contribution has the one-sided lower bound \eqref{eq:C.4}. Combining it with the absolute costs of all other shapes gives a lower bound on $\sigma_{2m}(B)/r^{2m}$.

\end{lemma}

\begin{proof}

Assume \(\operatorname{per}A\le T_n\), \(L\le r\le R\), and \(L^2\ge1/d\). Let \(v_i\) denote the squared \(U_n\)-centered deviation of a line, on either the row or the column side. The selected-column bounds in Appendix \ref{sec:B} give \(\sum_{i=1}^k v_{(i)}\le V_k^{\rm line}\) for the decreasing rearrangement. The corresponding \(B\)-centered energy is \(v_i+e\), \(e=1/(nd)\). Every such line energy is bounded by
\[
 \mu=\max\left\{\frac{L^2}{n},\
 e+\min_k\frac{(n-1)V_k^{\rm line}-(k-1)(L^2-1/d)}{n-k}\right\}.
\]
Use all \(1\le k\le\min(n-1,\allowbreak \lfloor\sqrt{2n}\rfloor+3)\) from the preceding estimates (by Lemmas \ref{stmt:B.1}--\ref{stmt:B.2}).
Let \(p_i=(v_{(i)}+e)/u\) in decreasing order, \(P_j=\sum_{i\le j}p_i\), and \(w_k=\min(1,\allowbreak \max(k/n,\allowbreak (V_k^{\rm line}+ke)/L^2))\). Then \(P_k\le w_k\). For \(j\le k\), the largest \(k-j\) remaining masses average at least the mean of the remaining \(n-j\). For \(j\ge k\), \(P_j/j\le P_k/k\). We therefore bound \(P_j\) by the minimum \(U_j\) of 1 and all applicable quantities
\[
 \frac{(n-j)w_k-(k-j)}{n-k}\quad(j\le k),\qquad
 \frac{j w_k}{k}\quad(j\ge k).
\]
Put \(U_0=0\). The slopes \(q_i\) of the least concave majorant of the points \((j,\allowbreak U_j)\), repeated over unit intervals, form a decreasing probability vector majorizing \(p\). Hence \(M_h^{\rm line}=\sum_i q_i^{h/2}\) bounds \(\sum_i p_i^{h/2}\) for \(h\ge2\), and \(p_j\le U_j/j\). In particular write \(M=M_4^{\rm line}\). Also \(m!e_m(p)\ge m!e_m(q)=D_m^*\). Equalizing two entries with fixed sum increases their product, hence increases every elementary symmetric polynomial. This proves the needed direction of the majorization inequality.

Use the centered injective partition identity for \(k!\sigma_k\). Its terms have row and column set partitions with all block sizes \(h\ge2\), with signed block factor \((-1)^{h-1}(h-1)\). For a fixed type \(h_1\ge\cdots\ge h_b\), summing the opposite labels by Hölder bounds its contraction divided by \(r^k\) by the smaller of
\begin{equation}
\prod_{j=1}^b M_{h_j}^{\rm line},\qquad
 \frac{(n)_b}{n^b}\prod_{j=1}^b(U_j/j)^{(h_j-2)/2}.
\label{eq:C.3}
\end{equation}
For the second expression, factor one mass out of each assigned label. Distinctness and decreasing rearrangement bound the remaining powers as displayed. The sum of the products of the first powers is \(b!e_b(p)\le(n)_b/n^b\). For a pair of types use the smaller of their individual costs. Summing with the absolute partition weights gives an unsigned loss. The normalization is the centered partition identity \eqref{eq:3.7}.

For \(k=2m\) keep the sign of the part with only pairs on both sides. Its normalized combinatorial mass is \(\omega_m=\binom{2m}{m}/4^m\), before summing labels. With unrestricted block labels its contribution to \(\sigma_{2m}(B)/r^{2m}\) is
\[
 [z^m]\prod_i(1-x_i^2 z)^{-1/2}.
\]
Indeed row pairing and then Wick contraction of the columns gives \(\mathbb E\|(B/r)Z\|^{2m}/(2^m m!)\) for a real standard normal \(Z\). With \(a=\max(\ell^2,\allowbreak 1/d)\), \(b=(1-a)/(d-1)\), the coefficient is at least \(J_m=[z^m]\,(1-a z)^{-1/2}(1-b z)^{-(d-1)/2}\). The actual squared spectrum majorizes \((a,\allowbreak b,\allowbreak \ldots,\allowbreak b)\), whose power sums give this lower bound.

Requiring each paired row label to be distinct removes terms of total absolute mass at most \(\omega_m(1-D_m^*)\). For a fixed pair of pairings, sum absolute values over the opposite labels first by Cauchy--Schwarz on each degree-two block. The bound left on the collision event is the probability of a repeated label in \(m\) independent draws from \(p\). The column calculation is identical. Alternatively, keep the rows distinct and leave the columns free. After summing all column pairings each fixed row assignment gives a positive multiple of \(\mathbb E\prod_{i\in I}((B/r)Z)_i^2\ge0\). Only the column collision bound is then needed. Consequently the fully injective paired contribution is at least
\begin{equation}
\max\big\{J_m-2\omega_m(1-D_m^*),\ -\omega_m(1-D_m^*)\big\}.
\label{eq:C.4}
\end{equation}
The unsigned cost for the same type against itself in \eqref{eq:C.3} is \(\omega_m(n)_m/n^m\). Replace its negative by the better of that negative and \eqref{eq:C.4}, leaving all other terms bounded as before. Use \eqref{eq:C.3} through degree 18 and \eqref{eq:C.4} at the even degrees 6 through 18. Clip the resulting loss below at zero. Each higher coefficient also retains the two-sided bounds \eqref{eq:C.2} and the centered absolute bound of Lemma \ref{stmt:B.3}. These one-sided pairing improvements enter only the absolute comparison with the target on an annulus.

\end{proof}

\subsection{The joint low-degree floor}\label{sec:C.4}

\begin{lemma}[Joint low-degree floor]\label{stmt:C.4}

For $n\ge5$, on the cell of Lemma \ref{stmt:C.3}, let $M$ bound both normalized line fourth moments and $\mu$ bound each unnormalized squared line norm. The coefficients below give $H_2+H_3+H_4\ge c_2^\prime r^2+c_4^\prime r^4$. If $2a_3/3\ge8a_5\mu$ and $3a_4/2\ge24a_5/(5n)$, replacing $c_4^\prime$ as in \eqref{eq:C.5} gives a one-sided floor through degree five throughout the cell.

\end{lemma}

\begin{proof}

Let \(u_i,\allowbreak v_j\) now be the \(B\)-centered row and column energies, and \(t_3=\sum b_{ij}^3\). The exact third coefficient is \(2t_3/3\). Since \(b_{ij}\ge-1/n\), summing \((b_{ij}+1/n)(b_{ij}-u/n)^2\ge0\) gives \(t_3\ge(u^2-u)/n\). The fourth identity is
\[
 \sigma_4=\tfrac18 u^2+\tfrac14\|BB^\top\|_F^2
 -\tfrac34(\sum u_i^2+\sum v_j^2)+\tfrac32\sum b_{ij}^4 .
\]
Either line sum of squares is at most \(Mu^2\), and each is at most \(\|BB^\top\|_F^2\). Independently \(\|BB^\top\|_F^2/u^2\ge\gamma=a^2+(d-1)b^2\) by the same majorization used in \eqref{eq:C.4}. After retaining the positive entry-fourth term, degrees 2 through 4 therefore give coefficients
\[
 c_2'=\frac{n}{2d}-\frac{2a_3}{3n},\qquad
 c_4'=\frac{2a_3}{3n}+a_4\left(\frac18+
             \max\{-5M/4,\ \gamma/4-3M/2\}\right)
\]
on \(r^2,\allowbreak r^4\), respectively (by the cubic and quartic identities in Section \ref{sec:8.3}).
For the fifth coefficient use the complete identity
\[
 \sigma_5=\tfrac{24}5\sum b_{ij}^5
 -4\sum (u_i+v_j)b_{ij}^3+\tfrac u3 t_3
 +2\langle BB^\top B,B^{\circ2}\rangle+\sum u_i v_j b_{ij}.
\]
The joint estimate is used when \(2a_3/3\ge8a_5\mu\) and \(3a_4/2\ge24a_5/(5n)\). The retained fourth powers absorb the pure fifth powers since \(b_{ij}^5\ge-b_{ij}^4/n\). The negative cubic mass has magnitude at most \(u/n\). Thus the weighted cubic terms together with the original cubic are bounded below by
\[
 (2a_3/3-8a_5\mu)t_3-8a_5\mu\,u/n
 \ \ge\ (2a_3/3-8a_5\mu)u^2/n-(2a_3/3)u/n .
\]
The terms \(ut_3/3\) and \(\sum u_i v_j b_{ij}\) in \(\sigma_5\) cost at most \(4u^2/(3n)\) together. Finally \(|(BB^\top B)_{ij}|\le hR\sqrt{u_i v_j}\) and \(\sum b_{ij}^2\sqrt{u_i v_j}\le(\sum u_i^2+\sum v_j^2)/2\le Mu^2\). The joint degree 2 through 5 floor keeps \(c_2'\) and replaces \(c_4'\) by
\begin{equation}
c_4'-a_5\big(8\mu/n+4/(3n)+2hRM\big).
\label{eq:C.5}
\end{equation}
The other available floor uses \(c_2',\allowbreak c_4'\) and the absolute bound on the fifth degree from \eqref{eq:C.3} or \eqref{eq:C.2} (by Lemma \ref{stmt:B.5}).

\end{proof}

\section{Bounds for the intermediate matching degrees}\label{sec:D}

This appendix supplies signed graph bounds in degrees 5--14 and the joint degree-two-through-five floor for certificate key \textbf{A25} (orders 25--38) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{Centered coefficients and line constraints}\label{sec:D.1}

Put \(\Pi=J/n,\allowbreak \ Q=I-\Pi,\allowbreak \ d=n-1,\allowbreak \ B=A-\Pi,\allowbreak \ r=\|B\|_F,\allowbreak \ u=r^2,\allowbreak \ W=B/r\). On the target face \(u=1/d+\|A-U_n\|_F^2\). Write \(d_n=n!/n^n,\allowbreak \ a_k=n^k/(n)_k\), with falling factorial \((n)_k\). If \(\sigma_k\) sums all \(k\)-row, \(k\)-column subpermanents, then
\[
  \operatorname{per}A/d_n=1+\sum_{k=2}^n H_k(B),\qquad H_k=a_k\sigma_k .
\]
Throughout an annulus \(L\le r\le R\) assume \(\operatorname{per}A\le T_n\). Lemma \ref{stmt:C.3} gives a decreasing vector majorizing each of the probability vectors \(p_i=\sum_j W_{ij}^2,\allowbreak \ q_j=\sum_i W_{ij}^2\). Write \(M_h\) for the sum of its \(h/2\) powers for \(h\ge2\), \(M_0=n\), \(M=M_4\). Let \(P\) bound the largest coordinate of either probability vector, \(\bar p_j\) bound its \(j\)-th largest coordinate and \(\mu\) bound the squared norm of each line of \(B\). These constants are computed at \(L\). The singular values \(x_i\) of \(W\) on \(\mathbf1^\perp\) satisfy \(\sum x_i^2=1\). We work on intervals \(\ell\le\max_i x_i\le h\) (by Lemmas \ref{stmt:B.2} and C.2--C.3).

\begin{lemma}[Shape normalization]\label{stmt:D.1}

For real centered $W$ of Frobenius norm one, a pair of block shapes $\lambda,\allowbreak \nu$ of $k$ slots contributes $(-1)^{b+c}w_\lambda w_\nu\mathbb E I/k!$ to $\sigma_k(W)$. Under the line-profile hypotheses above, each associated absolute contraction is at most $\min(C_\lambda,\allowbreak C_\nu)$.

\end{lemma}

\begin{proof}

For degree \(k\), take two partitions of its labeled slots, identifying their row and column labels. Only block sizes at least two occur in the centered injective expansion. An \(h\)-block has signed weight \((-1)^{h-1}(h-1)\). For a shape \(\lambda=(h_1,\allowbreak \ldots,\allowbreak h_b)\) in decreasing order, with \(m_s\) blocks of size \(s\), its absolute weight is
\[
 w_\lambda=\frac{k!\prod_a(h_a-1)}{\prod_a h_a!\prod_s m_s!}.
\]
Represent a pair of shapes \(\lambda,\allowbreak \nu\), with \(b,\allowbreak c\) blocks respectively, by a uniform bijection of their \(k\) slots. It forms a bipartite multigraph. Its contraction \(I\) sums the product of its \(W\)-entries over distinct labels on each side. The shape pair contributes \((-1)^{b+c}w_\lambda w_\nu\,\mathbb E I/k!\) to \(\sigma_k(W)\). This follows by labeling the blocks and their slots before averaging. The centered expansion itself follows by deleting singleton blocks in partition Möbius inversion and regrouping according to the actual equal labels. The normalization is the centered partition identity \eqref{eq:3.7}.

Let \(I_{\rm abs}\) use the absolute entry products. The one-side bound \eqref{eq:C.3} for each graph is \(I_{\rm abs}\le C=\min(C_\lambda,\allowbreak C_\nu)\), where
\[
 C_\lambda=\min\left(\prod_{a=1}^b M_{h_a},\
       \frac{(n)_b}{n^b}\prod_{a=1}^b\bar p_a^{(h_a-2)/2}\right).
\]
The following estimates all apply to the same pair of shapes.

\end{proof}

\subsection{Eliminating vertices while retaining their line norms}\label{sec:D.2}

\begin{lemma}[Elimination recurrence]\label{stmt:D.2}

Under Lemma \ref{stmt:D.1}, every slot-bijection graph satisfies \eqref{eq:D.1}--\eqref{eq:D.2}. The integer recurrence below counts its elimination statistics $(E,\allowbreak J_0)$ exactly over all $k!$ slot bijections. Averaging \eqref{eq:D.2} with these counts gives a two-sided contraction bound for every $W$ with these line statistics.

\end{lemma}

\begin{proof}

Drop the distinct-label restrictions in \(I_{\rm abs}\). At each step choose a vertex of least residual degree. Let \(a\) be its original degree and \(t\) its residual degree. When a neighbor was eliminated, it left one factor of this vertex's line norm on the corresponding removed edge. Thus a row elimination sums
\begin{equation}
\sum_i p_i^{(a-t)/2}\prod_{j\ \mathrm{incident}}|W_{ij}|
   \ \le\ P^{(a-2-e-j_0)/2}M^{j_0/2}
       \prod_{j\ \mathrm{incident}}\sqrt{q_j},
  \qquad e=(t-2)_+ .
\label{eq:D.1}
\end{equation}
Incidences count multiplicity. Use \(j_0=\min(2,\allowbreak a-2)\) if \(t=0\), \(j_0=1\) if \(t=1\) and \(a\ge3\), and \(j_0=0\) otherwise.

For \(t\ge2\), take out \(P^{(a-t)/2}\) and apply Hölder with exponent \(t\) to each column. Its \(\ell_t\) norm is at most its Euclidean norm. For \(t=1\), Cauchy--Schwarz leaves \((\sum p_i^{a-1})^{1/2}\). This is 1 for \(a=2\) and is at most \(P^{(a-3)/2}\sqrt M\) for \(a\ge3\). For \(t=0\) the sum is \(\sum p_i^{a/2}\). At \(a=3\) it is at most \(\sqrt M\), and at \(a\ge4\) it is at most \(P^{(a-4)/2}M\). Columns obey the transposed inequalities. All powers in \eqref{eq:D.1} are nonnegative.

Let \(E\) and \(J_0\) sum \(e\) and \(j_0\) over the eliminations. Since the original degrees sum to \(2k\), the bound for a single graph is
\begin{equation}
I_{\rm abs}\le
 \min\!\left(C,\;(\sqrt P)^{\,2(k-b-c)-E-J_0}(\sqrt M)^{J_0}\right).
\label{eq:D.2}
\end{equation}
To average \eqref{eq:D.2}, attach to a vertex of original degree $a$ its fixed tag
$j=\min(2,\allowbreak a-2)$, and record its residual degree $t$. A state consists of
the multisets $\mathcal R,\allowbreak \mathcal C$ of pairs $(t,\allowbreak j)$, with equal residual
slot totals $K$. Fix a deterministic choice of a vertex of least residual
degree; ties depend only on this state. Interchanging the sides is allowed.
Let $F_{\mathcal R,\mathcal C}(x,\allowbreak y)$ count completions by their additional
$(E,\allowbreak J_0)$ statistics. If the chosen vertex is $(t,\allowbreak j)$ and the opposite
vertices are $(g_i,\allowbreak j_i)$, then
\[
F_{\mathcal R,\mathcal C}(x,y)
=x^{(t-2)_+}y^{\jmath(t,j)}
\sum_{\substack{0\le s_i\le g_i\\\sum_i s_i=t}}
t!\prod_i\binom{g_i}{s_i}\,
F_{\mathcal R\setminus\{(t,j)\},\,\{(g_i-s_i,j_i)\}_i}(x,y),
\]
where $\jmath(0,\allowbreak j)=j$, $\jmath(1,\allowbreak j)=\mathbf1_{j>0}$, and
$\jmath(t,\allowbreak j)=0$ for $t\ge2$. If one side is empty, all remaining degrees
are zero and the boundary value is $y^{\sum j_i}$; for the empty state
it is 1. Equal residual states merge by adding their counts.

There are $\prod_i\binom{g_i}{s_i}$ choices of opposite slots and $t!$
bijections to the chosen vertex's labeled slots. Each leaves the displayed
smaller state. Every completion is counted once. Conditional on revealed
edges the unrevealed bijection is uniform; a state-dependent choice reveals
no further information. Induction and Vandermonde's identity give
\[
F_{\mathcal R,\mathcal C}(1,1)=t!\binom Kt(K-t)!=K!.
\]
This also covers $t=0$, when an isolated vertex is removed. Starting with
the original shapes, put $N_{e,j}=[x^ey^j]F$. The required average is
bounded by the finite sum
\[
\mathbb E I_{\rm abs}\le\frac1{k!}\sum_{e,j}N_{e,j}
\min\!\left(C,(\sqrt P)^{2(k-b-c)-e-j}(\sqrt M)^j\right).
\]
All exponents are nonnegative by \eqref{eq:D.1}. This recurrence and the independent
one-slot exposure count the same labeled objects. Literal permutations
check the counting on small instances.

\end{proof}

\subsection{Distinct neighbors and the common entry moment}\label{sec:D.3}

\begin{lemma}[Neighbor and entry moments]\label{stmt:D.3}

Under Lemma \ref{stmt:D.1}, \eqref{eq:D.3} and its explicit hypergeometric average below bound each absolute shape contraction. The alternative entry-moment bound uses $z=\sum W_{ij}^4$. On a zero-diagonal target-sublevel cell, the stated restrictions on $z$ hold simultaneously and the fully paired term has the stated one-sided lower bound. Each retained entry-moment interval therefore supplies a joint lower bound at every degree $5\le k\le14$.

\end{lemma}

\begin{proof}

Fix distinct row labels and put \(V_{ij}=W_{ij}^2/p_i\) on nonzero rows. A zero row contributes zero. Taking out the row powers \(\prod p_i^{a/2}\), apply weighted arithmetic--geometric mean at each column block of size \(g\). Select one of its \(g\) incident slots uniformly. The remaining product is bounded by the expectation of the product of \(V_{ij}^{g/2}\) for the selected rows. The column labels must still be distinct.

Mark a largest column block of size \(g\). If its selected row is also selected by \(s\) other blocks, summing their labels costs at most
\begin{equation}
\sum_j V_{ij}^{g/2}(1-V_{ij})^s
 \le \max_{0\le x\le1}x^{(g-2)/2}(1-x)^s.
\label{eq:D.3}
\end{equation}
The other selected powers have exponent at least one and their relaxed sums are at most one. Under uniform slot bijections the marked row has original degree \(a\) with weight \(a/k\) for each row block. Given this choice, \(s\) is hypergeometric with \(a-1\) marked slots among \(k-1\), sampled \(c-1\) times. More explicitly, put $\kappa(g,\allowbreak s)=\max_{0\le x\le1}x^{(g-2)/2}(1-x)^s$.
For $g>2$ and $s>0$ the maximum is at $x=(g-2)/(g-2+2s)$; if either
exponent is zero the maximum is 1. The factor multiplying $C_\lambda$ is
\[
\sum_{a\in\lambda}\frac ak
\sum_{s=0}^{c-1}
\frac{\binom{a-1}{s}\binom{k-a}{c-1-s}}{\binom{k-1}{c-1}}\kappa(g,s).
\]
Binomial coefficients outside their natural ranges are zero. To prove the
distribution, select one slot per column block before exposing the random
bijection. Conditional on the marked slot landing in a row of size $a$,
the other $c-1$ selected slots form a uniform sample from the remaining
$k-1$ row slots, of which exactly $a-1$ belong to that row. Both terms defining \(C_\lambda\) bound the same sum of row powers over distinct row labels. Transpose to obtain another upper bound.

Put \(z=\sum W_{ij}^4\). At \(g\ge3\), the marked column instead costs at most \(\sum_j V_{ij}^{3/2}\le(\sum_j V_{ij}^2)^{1/2}\). For a marked row of degree \(a\), Cauchy--Schwarz gives
\[
 \sum_i p_i^{a/2}\Big(\sum_j V_{ij}^2\Big)^{1/2}
  =\sum_i p_i^{(a-2)/2}\Big(\sum_j W_{ij}^4\Big)^{1/2}
  \le\sqrt{M_{2a-4}z}.
\]
Multiply by the other row moments and average over the marked row with weights \(a/k\). This gives a third estimate for the shape pair, also available after transposition. The proof takes the minimum of the averaged bounds on each shape pair.

The signed fully paired term at \(k=2m\) retains the lower bound of Lemma \ref{stmt:C.3}. To state it, let \(a=\max(1/d,\allowbreak \ell^2)\), \(b=(1-a)/(d-1)\), \(\gamma=a^2+(d-1)b^2\), \(w=\binom{2m}m/4^m\), and let \(D_*\) be \(m!\) times the elementary symmetric polynomial of degree \(m\) on the line majorizer. With \(J_m=[y^m]\,(1-ay)^{-1/2}(1-by)^{-(d-1)/2}\), this contribution to \(\sigma_{2m}(W)\) is at least
\[
 \max\bigl(J_m-2w(1-D_*),\,-w(1-D_*),\,-w(n)_m/n^m\bigr).
\]
All remaining shape contributions are bounded below using their absolute costs. These graph bounds cover degrees 5 through 14. The prior signed pair and spectral bounds remain available in their proved ranges (by Lemmas \ref{stmt:C.2}--\ref{stmt:C.4}).
The same \(z\) enters every degree. Cauchy--Schwarz on the off-diagonal entries of \(W^\top W\) gives
\[
 \gamma\le\operatorname{tr}\big[(W^\top W)^2\big]
 \le\sum_j q_j^2+n\Big(\sum_i p_i^2-z\Big).
\]
Consequently \(z\le M-(\gamma-M)_+/n\). The fixed diagonal has squared mass \(\tau=1/(nr^2)\). Applying Cauchy--Schwarz to the diagonal and the remaining entries separately gives \(z\ge\tau^2/n+(1-\tau)^2/[n(n-1)]\). On the annuli under consideration \(R<1\), so \(\tau\ge1/(nR^2)>1/n\). Hence the lower bound applies with \(\tau=1/(nR^2)\) throughout the annulus. Use these restrictions to discard empty cells among the eight intervals \([jM/8,\allowbreak (j+1)M/8]\), retaining the forced lower endpoint and allowing the original interval upper endpoint in the estimates. The low and intermediate degrees use the same entry moment.

\end{proof}

\subsection{Signed low degrees on an entry interval}\label{sec:D.4}

\begin{lemma}[Floor on an entry-moment cell]\label{stmt:D.4}

On the cell of Lemma \ref{stmt:D.3}, $H_2+H_3+H_4\ge c_2r^2+c_4r^4$ with the coefficients below. If $2a_3/3\ge8a_5\mu$ and $3a_4/2\ge24a_5/(5n)$, replacing $c_4$ by \eqref{eq:D.4} gives a one-sided floor through degree five, uniformly for $L\le r\le R$ and $z_0\le\sum W_{ij}^4\le z_1$.

\end{lemma}

\begin{proof}

Write \(z_0\le z\le z_1\) on a retained interval. The exact centered cubic--quartic identities in Lemma \ref{stmt:C.4} give \(c_2r^2+c_4r^4\) as a lower bound on \(H_2+H_3+H_4\), where
\[
 c_2=\frac{n}{2d}-\frac{2a_3}{3n},\qquad
 c_4=\frac{2a_3}{3n}
  +a_4\left(\frac18+\max(-5M/4,\gamma/4-3M/2)+3z_0/2\right).
\]
For the joint bound through degree five assume \(2a_3/3\ge8a_5\mu\) and \(3a_4/2\ge24a_5/(5n)\). Replace \(c_4\) by
\begin{equation}
c_4-a_5\left(\frac{24z_0}{5n}+\frac{8\mu}{n}
  +\frac{1-L^2}{3n}
  +\min(1/n,hR(M-1/n))
  +2R\min(hM,V_6\sqrt{z_1-1/n^2})\right).
\label{eq:D.4}
\end{equation}
Here \(V_6^2=m h^6+(1-mh^2)^3,\allowbreak \ m=\lfloor1/h^2\rfloor\), an upper bound for \(\sum x_i^6\) by majorization.

For \eqref{eq:D.4}, use the joint cubic and weighted-cubic inequality in Lemma \ref{stmt:C.4} and \(b_{ij}^5\ge-b_{ij}^4/n\). The total coefficient on the retained fourth entry powers is nonnegative by hypothesis. Three terms of the fifth identity admit the following estimates. First, \(t_3=\sum b_{ij}^3\ge(u^2-u)/n\), so \(ut_3/3\ge-(1-L^2)u^2/(3n)\). Second, \(\sum (up_i)(uq_j)b_{ij}\) can be centered on both sides because \(B\) has zero margins. Its magnitude is at most \(u^2 hR(M-1/n)\), while the entry floor \(b_{ij}\ge-1/n\) gives a lower bound \(-u^2/n\). Third, \(BB^\top B\) has zero margins, so \(\langle BB^\top B,\allowbreak B^{\circ2}\rangle\) is unchanged upon subtracting \(u\,\mathbf1\mathbf1^\top/n^2\) from \(B^{\circ2}\). Its magnitude is at most \(r^5 V_6\sqrt{z_1-1/n^2}\), also subject to the prior \(r^5 hM\) estimate. Substituting these three bounds into the fifth-degree identity of Lemma \ref{stmt:B.5} yields \eqref{eq:D.4}.

\end{proof}

\section{Signed column polarization}\label{sec:E}

This appendix supplies column-polarization bounds in degrees $5\le k\le n$ and the inner quadratic remainder for certificate key \textbf{A17} (orders 17--24) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

Throughout this appendix, $\Pi=J/n$, $Q=I-\Pi$, $U=U_n$,
$B=A-\Pi$, $r=\|B\|_F$, $W=B/r$, and $s=\|A-U\|_F$.
We write $a_k=n^k/(n)_k$ and $H_k=a_k\sigma_k$.
The constants $M$, $\mu$, and the line-profile bounds are those of
Appendices \ref{sec:B} and C, on a fixed annulus and the target sublevel.

\subsection{A sharp mixed elementary-symmetric bound}\label{sec:E.1}

\begin{lemma}[Real polarization and signed row sums]\label{stmt:E.1}

For $n\ge2$ and $0\le k\le n$, the two-value formula below gives the absolute and signed extrema of $e_k$ on the real centered unit sphere. The absolute extremum equals the multilinear polarization norm. For real doubly centered $W$ of norm one, the signed row-shape identity below is exact. The line-profile and distinct-row generating bounds are therefore two-sided coefficient bounds.

\end{lemma}

\begin{proof}

Let \(E_{n,k}\) be the maximum absolute value of \(e_k(x)\) on the real
zero-sum unit sphere. Set \(v_j=(n-j,\allowbreak \ldots,\allowbreak n-j,\allowbreak -j,\allowbreak \ldots,\allowbreak -j)\), with
\(j\) positive coordinates. For \(n\ge2,\allowbreak \ 0\le k\le n\),
\[
 E_{n,k}^2=\max_{1\le j\le\lfloor n/2\rfloor}
 \frac{\bigl([t^k]\, (1+(n-j)t)^j(1-jt)^{n-j}\bigr)^2}{[nj(n-j)]^k}.
\]
The signed maximum and minimum follow by including the negatives of these
normalized vectors.

To see this, the coefficient vectors of \(\prod_i(t-x_i)\) form a compact
set with the first two nonleading coefficients fixed at \(0,\allowbreak -1/2\).
Among the maximizers of a chosen signed coefficient take one whose
coefficient vector has largest squared Euclidean norm. If it has \(a\ge3\)
distinct roots, write it as \(g(t)h(t)\) where \(h\) has these \(a\)
simple roots once each. For sufficiently small \(\epsilon>0\),
\(h+\epsilon\) and \(h-\epsilon\) still have \(a\) real roots, by sign
changes in disjoint intervals about the original roots. Both products
\(g(h\pm\epsilon)\) retain the two prescribed coefficients because
\(\deg g=n-a\le n-3\). Their average is the chosen maximizer. Linearity
forces both to maximize the same coefficient, and strict convexity of
the squared norm contradicts its choice. Two distinct roots therefore
suffice. Their multiplicities, mean and variance give the displayed vectors.

Let \(T\) be the symmetric multilinear polarization of \(e_k\) restricted
to this real hyperplane. Its multilinear norm is \(E_{n,k}\). For
completeness, among tuples of unit vectors maximizing the absolute
multilinear form choose one maximizing \(\|S\|^2,\allowbreak \ S=\sum_i x_i\).
Individual sign flips imply \(\langle S,\allowbreak x_i\rangle\ge1\). Fixing all but
two slots gives a self-adjoint operator \(C\) of norm at most the global
maximum. Equality at \(x,\allowbreak y\) implies \(Cx=\lambda y,\allowbreak \ Cy=\lambda x\),
where \(|\lambda|\) is that maximum. Since \(x+y\ne0\), putting its unit
direction in both slots preserves the absolute maximum. It increases
\(\|S\|^2\) unless \(x=y\). Thus the maximizing tuple is diagonal.
The identically zero and one-slot cases are immediate.

For a partition of \(k\) slots with row block sizes
\(\lambda=(h_1,\allowbreak \ldots,\allowbreak h_b)\), all at least two, put
\[
 w_\lambda=\frac{k!\prod_a(h_a-1)}
                  {\prod_a h_a!\prod_h m_h!},
\]
where \(m_h\) counts the blocks of size \(h\). Let \(w_i\) be row \(i\)
of \(W\), \(p_i=\|w_i\|^2\), and \(w_i^{[h]}\) denote \(h\) arguments of
the form. Keeping the distinct columns in the original permanent gives
the exact identity
\[
 \sigma_k(W)=\sum_\lambda(-1)^{k-b}w_\lambda
 \sum_{i_1,\ldots,i_b\ {\rm distinct}}
 T(w_{i_1}^{[h_1]},\ldots,w_{i_b}^{[h_b]}).
\]
Indeed \(k!T\) is the ordered distinct-column sum. Möbius inversion on
the row slots eliminates singletons by the zero column sums. Regrouping
by actual equal row labels gives block weight
\(h![z^h]\, (1+z)e^{-z}=(-1)^{h-1}(h-1)\). The initial \(1/k!\) cancels.
All the opposite-side block partitions, including all triple blocks, are
summed with their signs inside each \(T\).

Consequently the absolute coefficient is at most \(E_{n,k}\sum_\lambda
w_\lambda D_\lambda(p)\), where \(D_\lambda\) sums \(\prod_a p_{i_a}^{h_a/2}\)
over distinct labels. For \(D_\lambda\) we use both one-sided line bounds
in \eqref{eq:C.3}. An additional bound for the complete sum is
\[
 k![z^k]\prod_i\left(1+\sum_{h=2}^k
              (h-1)(o_i z)^h/h!\right),
\]
where \(o_i\) bounds the square root of the \(i\)-th largest line energy.
This follows by assigning at most one block to each ordered row label.
All coefficients in this last bound are nonnegative.

\end{proof}

\subsection{Several row pairs from one real random vector}\label{sec:E.2}

\begin{lemma}[Rademacher pair blocks]\label{stmt:E.2}

Let $W$ be real centered of norm one, $\|W\|_{\rm op}\le h$, and let $M$ bound each line fourth moment. A row shape with $m\ge2$ pairs has the collision error and Gaussian moment bounds below. Their combination bounds its signed loss; for a pure pair shape use the indicated signed extremum of $e_{2m}$. No entry-sign condition is needed.

\end{lemma}

\begin{proof}

In a row shape with \(m\ge2\) pair blocks, fix the distinct labels \(I\)
of the blocks of size at least three. Let \(T_I\) denote \(T\) with
these arguments filled and \(L_I=\prod_{a:\,h_a>2}\|w_{i_a}\|^{h_a}\).
Take independent uniform signs and put
\(Y=\sum_{i\notin I}\varepsilon_i w_i\). In
\(\mathbb E T_I(Y^{[2m]})/(2m-1)!!\), each ordered tuple of \(m\) pair
labels contributes its mixed contraction with multiplier
\(\prod_i 1/(2s_i-1)!!\), where \(s_i\) is its multiplicity.
Indeed a given even multiplicity pattern occurs
\((2m)!/\prod_i(2s_i)!\) times in the expansion, and the ordered
pair tuples occur \(m!/\prod_i s_i!\) times. Odd multiplicities vanish.
The multiplier is one on distinct tuples and at most \(1/3\) on every
collision. The resulting error in the distinct-pair sum is bounded by
\[
 \frac{E_{n,k} L_I}{3}\min\!\left(1,\binom m2 M\right),
 \qquad M\ge\sum_i p_i^2 .
\]
Here \(\sum_i p_i=1\). The union bound over equal pairs bounds the
collision mass \(\sum_{\rm collision}\prod_{j=1}^m p_{i_j}\), even after
excluding \(I\).

For an upper bound \(h\) on \(\|W\|_{\rm op}\), fill a vector \(\lambda\)
with \(\lfloor h^{-2}\rfloor\) copies of \(h^2\), the remainder to one,
and zeros, omitting an empty remainder. The Gaussian comparison gives
\[
 \frac{\mathbb E\|Y\|^{2m}}{(2m-1)!!}
 \le V_m=\frac{4^m}{\binom{2m}m}
 [z^m]\prod_i(1-\lambda_i z)^{-1/2}.
\]
To prove it, take a standard real Gaussian test vector \(Z\). Conditional
on \(Z\), the even moment of \(\sum_{i\notin I}\varepsilon_i\langle w_i,\allowbreak Z\rangle\)
is bounded by its Gaussian-sign-replacement moment. This follows by
expanding scalar even multiplicities. Including the omitted rows further
increases the Gaussian variance. Integrating and using
\(\mathbb E_Z\langle y,\allowbreak Z\rangle^{2m}=(2m-1)!!\|y\|^{2m}\) bounds the
desired norm moment by that of the Gaussian with covariance \(W^\top W\).
Its ordinary moment series uses the displayed determinant. The filled
vector majorizes the squared singular values. It dominates every power
sum and thus every coefficient of the determinant series by its logarithm.

For a shape with larger blocks, the signed loss is at most \(w_\lambda\)
times their distinct line-mass sum times
\(E_{n,k}(V_m+\min(1,\allowbreak \binom m2 M)/3)\).
For a pure pair shape \(k=2m\) the row sign is \((-1)^m\).
In the \(V_m\) term use \(\max(0,\allowbreak \max_{\|x\|=1,\,\sum x_i=0}
(-1)^{m+1}e_{2m}(x))\), given by the same two-value formula. The
collision term keeps the absolute norm. Group by the pair count and take
the better bound there. Also retain the full distinct-row generating
bound above, and Lemmas \ref{stmt:C.2}--\ref{stmt:C.3} and D.2--D.3 degree by degree. The signed versions supply lower bounds on \(H_k\).

\end{proof}

\subsection{Keeping the third and fifth coefficients on each line}\label{sec:E.3}

\begin{lemma}[Linewise cubic credit]\label{stmt:E.3}

Let $n\ge5$, $A\in\Omega_n^0$, and let $\mu$ bound every squared line norm of $B$. If $a_3/3\ge4a_5\mu$, the weighted cubic expression below has the displayed lower bound. With $3a_4/2\ge24a_5/(5n)$ this improves the quartic coefficient of Lemma \ref{stmt:D.4} by $8a_5/n^2$.

\end{lemma}

\begin{proof}

For \(u=\|B\|^2_F\), let \(u_i\) be its squared row norms and \(v_j\) its
squared column norms. On one row,
\(\sum_j(b_{ij}+1/n)(b_{ij}-u_i)^2\ge0\) gives
\(\sum_j b_{ij}^3\ge u_i^2-u_i/n\). Apply the same argument to columns.
Let \(\mu\) bound every \(u_i,\allowbreak v_j\) on an annulus. When \(a_3/3\ge4a_5\mu\),
multiply each line's cubic inequality by its own nonnegative weight
\(a_3/3-4a_5u_i\) or \(a_3/3-4a_5v_j\). The sum gives
\[
 \sum_{ij}\big(2a_3/3-4a_5(u_i+v_j)\big)b_{ij}^3
 \ \ge\ \frac{2a_3}{3n}(u^2-u)
             +\frac{8a_5}{n}(1/n-\mu)u^2 .
\]
Indeed the sum of squared line energies on the two sides is at least
\(2u^2/n\), the sum of their cubes is at most \(\mu\) times their squared
sum, and \(a_3/3+4a_5/n-4a_5\mu\ge0\). This increases the prior joint
degree-two-through-five quartic coefficient by \(8a_5/n^2\).
Its other hypothesis \(3a_4/2\ge24a_5/(5n)\) and all other terms in
Appendix \ref{sec:D} still apply. An absolute fifth-degree bound is available
on every annulus.

\end{proof}

\subsection{Inner estimate at the uniform matrix}\label{sec:E.4}

\begin{lemma}[Inner quadratic remainder]\label{stmt:E.4}

Let $n\ge4$, $A\in\Omega_n^0$, and $s=\|A-U_n\|_F$. The mixed-term and joint cubic bounds below need no sublevel hypothesis. If their sum at $S$ leaves a positive quadratic remainder $\delta_n$, then $\operatorname{per}A\ge T_n+d_n\delta_ns^2$ for all $0\le s\le S$. The recorded positive remainders for orders 17--24 resolve equality throughout their inner regions.

\end{lemma}

\begin{proof}

Put \(q=1/(n-1),\allowbreak \ Q=I-\Pi,\allowbreak \ X=A-U\). In the scalar-anchor
expansion of Section \ref{sec:8.3} at \(U-\Pi=-qQ\) let \(c_k=H_k(Q)\). Each mixed term with
\(j\ge3\) copies of \(X\) is at most
\(\binom{k}{j}q^{k-j}c_k s^j/(n-1)\) in absolute value. For the pure
term \(j=k\), also use the two-sided bounds of Lemmas \ref{stmt:B.1}, B.3 and C.2 on \(|H_k(X)|\).
The full quadratic coefficient in \(\operatorname{per}A/d_n\) is at least
\[
 s^2\,\frac{D_{n-2}+2D_{n-3}}{2d_n(n-1)^{n-2}}.
\]
This follows from the two quadratic modes, or from the exact quadratic
formula and \(\operatorname{tr}X^2\ge-s^2\).
The quadratic coefficient is the smaller mode in \eqref{eq:8.7}; the mixed-term bound is the scalar-anchor estimate \eqref{eq:8.9}.
The cubic at degree three is \(2\sum x_{ij}^3/3\) before normalization.
Since \(x_{ij}\ge-q\), \(\sum x_{ij}^3\ge-\min(s,\allowbreak q)s^2\).
At degree four the exact centered quartic gives
\[
 [t^3]\sigma_4(-qQ+tX)
       =\frac{6q}{n}\sum_{ij}x_{ij}^3-q\langle X,X^\top X\rangle_F.
\]
Each squared line norm and the squared Frobenius norm have zero linear
term because \(X\) has zero margins and zero diagonal. In the entry fourth
powers the off-diagonal anchor is \(q/n\). In the Gram fourth trace,
\(B^\top B=q^2Q-qt(X+X^\top)+t^2X^\top X\); its cubic term, after
the factor \(1/4\), gives the displayed inner product.
Thus the combined normalized cubic loss from these two degrees, divided
by \(s^2\), is at most
\((2a_3/3+6qa_4/n)\min(s,\allowbreak q)+qa_4s\).
The verifier takes the smaller of this and the separate bound, then adds the
remaining mixed and pure losses. All resulting costs increase with \(s\).
For the recorded \(S\), the certified positive remainder \(\delta_n\)
therefore gives \(\operatorname{per}A\ge T_n+d_n\delta_ns^2\) for
\(s\le S\). Among orders 17--24 the least recorded \(\delta_n\) is
\(1047541564071/(5\cdot10^{14})\).

\end{proof}

\section{Leading singular modes and the inner expansion}\label{sec:F}

This appendix supplies leading-mode bounds in degrees $5\le k\le n$; its scalar-reference inner estimate is also used at order 14 for certificate key \textbf{A15} (orders 15--16) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{The spectrum of a split matching tensor}\label{sec:F.1}

Put \(\Pi=J/n,\allowbreak \ Q=I-\Pi,\allowbreak \ V=\mathbf1^\perp,\allowbreak \ d=n-1,\allowbreak \ d_n=n!/n^n\),
and \(a_k=n^k/(n)_k\), with \((n)_k\) the falling factorial.
For a real centered matrix \(C\), write \(\sigma_k(C)\) for the sum of all
its \(k\)-by-\(k\) subpermanents. If \(T\) is the symmetric polarization
of \(e_k\) on \(V\), regard \(w_k=\sqrt{a_k k!}\,T\) as a tensor. Expansion
on distinct indices gives
\[
 H_k(C)=a_k\sigma_k(C)=\langle w_k,C^{\otimes k}w_k\rangle,\qquad
 \operatorname{per}(\Pi+C)/d_n=1+\sum_{k=2}^n H_k(C).
\]
Write \(c_k=\|w_k\|^2=H_k(Q)\). Appendix \ref{sec:E} gives the
real multilinear norm \[
E_{n,k}=\max_{\|v\|=1,v\in V}|e_k(v)|
\] and both
signed extrema by testing the centered unit vectors with two distinct
coordinate values (see Appendices \ref{sec:C} and E).
Split the slots into groups of sizes \(a,\allowbreak b\), where \(a+b=k\). For an
\(a\)-set \(S\), let \(X_a e_S\) be \(1/\sqrt{a!}\) times the sum of
all ordered tensors of the \(Qe_i\) with \(i\in S\). Before projection
these form an orthonormal set. With \(D_{ab}(S,\allowbreak J)=\mathbf1_{S\cap J=\varnothing}\),
the matrix of \(w_k\) across this split is
\[
 M_a=\sqrt{a_k/\binom{k}{a}}\,X_aD_{ab}X_b^\top .
\]
The entry of \(X_a^\top X_a\) at sets with intersection size \(i\) is
\(\operatorname{per} Q[S,\allowbreak J]=\sum_{h=0}^i\binom ih(a-h)!(-1/n)^{a-h}\).

\begin{lemma}[Split spectrum]\label{stmt:F.1}

For $2\le k\le n$ and $a+b=k$ with $a,\allowbreak b\ge1$, the squared singular values of $M_a$ are \eqref{eq:F.1}, with multiplicities $d_t=\binom nt-\binom n{t-1}$. Its squared operator norm is $L_a$, and $\sum_t d_t\lambda_{a,b,t}=c_k$. These identities are independent of any matrix or sublevel cell.

\end{lemma}

\begin{proof}

For clarity, a harmonic vector on \(t\)-sets has zero sum over all extensions
of any \((t-1)\)-set. At \(t=0\) take the constant space. Its lift to \(a\)-sets
is \(f_a(S)=\sum_{T\subset S,\,|T|=t} f(T)\).
For a function on sets of a fixed size, define the raising and lowering
operators by
\[
(Uf)(S)=\sum_{i\in S}f(S\setminus\{i\}),\qquad
(Df)(S)=\sum_{i\notin S}f(S\cup\{i\}),
\]
where \(S\) ranges over sets one size larger or smaller, respectively.
Counting the included sets gives \(U f_a=(a+1-t)f_{a+1}\) and
\(D f_{a+1}=(n-a-t)f_a\), by counting the included \(t\)-sets and using
the zero sums. On \(a\)-sets the commutator \(DU-UD=(n-2a)I\) follows
by matching the terms that exchange a single label. It implies \(U\) is
injective for \(a<n/2\). Each degree \(t\) thus has dimension
\(d_t=\binom nt-\binom n{t-1}\), with \(\binom n{-1}=0\). The lifted
spaces for \(0\le t\le\min(a,\allowbreak n-a)\) are mutually orthogonal by adjunction,
have nonzero lift by the one-step formulas, and their dimensions sum to
\(\binom na\).

The kernel \(\binom{|S\cap J|}{h}\) factors through \(h\)-set incidence.
Iterating the one-step formulas gives eigenvalue
\(\binom{a-t}{h-t}\binom{n-h-t}{a-h}\) for \(h\ge t\), and zero for \(h<t\).
Consequently the centered Gram eigenvalue is
\[
 g_{a,t}=\sum_{h=t}^a (a-h)!(-1/n)^{a-h}
             \binom{a-t}{h-t}\binom{n-h-t}{a-h}.
\]
Disjointness sends \(f_b\) to \((-1)^t\binom{n-a-t}{b-t}f_a\).
Indeed, each \(t\)-set disjoint from \(S\) has that many extensions and
inclusion-exclusion leaves \((-1)^t f_a(S)\). Applying the transpose gives
the other binomial factor. The squared singular values on the common
lifted spaces and their maximum are therefore
\begin{equation}
\lambda_{a,b,t}=\frac{a_k}{\binom ka}\,
    g_{a,t}g_{b,t}\binom{n-a-t}{b-t}\binom{n-b-t}{a-t},
 \qquad L_a=\max_{0\le t\le\min(a,b)}\lambda_{a,b,t}.
\label{eq:F.1}
\end{equation}
The multiplicities are \(d_t\) for the nonzero values. Directions outside
the image have value zero. In particular \(\sum_t d_t\lambda_{a,b,t}=c_k\).

\end{proof}

\subsection{Keeping signs and counting residual slots}\label{sec:F.2}

\begin{lemma}[Residual-slot losses]\label{stmt:F.2}

Let $W:V\to V$ be real with Frobenius norm one and largest singular value $\alpha$. For $5\le k\le n$, let $p_m$ be the negative matching-tensor mass with $m$ nonleading slots. These masses are independent of the split. Formula \eqref{eq:F.2}, the individual-sector bounds, and \eqref{eq:F.3} below bound these masses for arbitrary left and right frames. The optional relative residual cap is used only when explicitly assumed.

\end{lemma}

\begin{proof}

On \(V\) write \(W=\alpha v z^\top+R\) in real singular coordinates, with
\(Rz=R^\top v=0,\allowbreak \ \rho=\|R\|_F=\sqrt{1-\alpha^2}\).
For a general spectral cell use \(b_2=\min(\alpha,\allowbreak \rho)\) as an upper
bound on \(\|R\|_{\rm op}\). Under the additional hypothesis
\(\|R\|_{\rm op}\le t\rho\), use \(b_2=\min(\alpha,\allowbreak t\rho)\).

In orthonormal symmetric-power bases indexed by singular-coordinate
multisets \(I,\allowbreak J\) of sizes \(a,\allowbreak b\), let \(M^u,\allowbreak M^v\) be the two matrices
of the same tensor in the left and right singular frames. A tuple in an
ordinary slot basis gets its multinomial multiplicity on passing to these
symmetric bases. If \(x_I\) is the product of the indicated singular
values, then
\[
 H_k(W)=\sum_{I,J}x_I x_J M^u_{IJ}M^v_{IJ}.
\]
The pure leading term equals \(a_k k!\alpha^k e_k(v)e_k(z)\).
Let \(p_m\) be the sum of the negative parts of the individual signed terms
using exactly \(m\) residual slots. These masses are independent of the split. Write
$t^L_{i_1\ldots i_k},\allowbreak t^R_{i_1\ldots i_k}$ for the coordinates of $w_k$ in
the ordinary ordered bases. Symmetry makes each coordinate constant over
permutations of a multiset. For a multiset $I$ of $a$ slots put
$\nu(I)=a!/\prod_i m_i(I)!$, where $m_i(I)$ is its coordinate multiplicity.
Then $M^L_{IJ}=\sqrt{\nu(I)\nu(J)}\,t^L_{I\cup J}$, and similarly on the
right. Each $(I,\allowbreak J)$ term is the sum of the $\nu(I)\nu(J)$ ordered terms
that it represents. Their singular product and sign agree, so taking a
negative part commutes with grouping. Thus $p_m$ is the sum over all
ordered tuples with $m$ residual occurrences, independently of $a,\allowbreak b$. It remains
to bound \(\sum p_m\), which majorizes \(-H_k(W)\).

Every row and column sum of \(K_{IJ}=(-M^u_{IJ}M^v_{IJ})_+\) is at most
\(L_a\), by Cauchy--Schwarz and \eqref{eq:F.1}. The Schur bound
\(\|K\|_{\rm op}\le L_a\) follows. For nonnegative weights \(f_s,\allowbreak h_j\)
depending on the numbers of residual slots in each group, this gives
\begin{equation}
\begin{aligned}
 \sum_{m=0}^k q_m p_m&\le L_a
 \left(\sum_{s=0}^{a} f_s^2\alpha^{2(a-s)}H_s^{\rm res}\right)^{1/2}
 \left(\sum_{j=0}^{b} h_j^2\alpha^{2(b-j)}H_j^{\rm res}\right)^{1/2},
\\[4pt]
 q_m&=\sum_s\frac{\binom as\binom b{m-s}}{\binom km}f_s h_{m-s}.
\end{aligned}
\label{eq:F.2}
\end{equation}
Here \(H_s^{\rm res}=h_s(x_{\rm res}^2)\) is the complete homogeneous
polynomial of the squared residual singular values, including \(h_0=1\).
For each fixed signed multiset, its ordered realizations distribute the
$m$ residual occurrences uniformly over $\binom km$ choices of positions.
Exactly $\binom as\binom b{m-s}$ choices put $s$ in the first group. The
common sign and singular product permit this counting after taking negative
parts, proving $q_m$ separately for each multiset. The squared norm of the
vector with entries $f_sx_I$ is
$\sum_s f_s^2\alpha^{2(a-s)}h_s(x_{\rm res}^2)$: the symmetric monomial
basis has one unit vector per multiset. Applying the Schur bound to the two
weighted vectors proves \eqref{eq:F.2}, including its normalization.

We use \(H_s^{\rm res}\le\rho^{2s}\). Under the relative cap \(t\), the
normalized squared residual spectrum is majorized by \(\lfloor1/t^2\rfloor\)
copies of \(t^2\) and the remainder to one. Its complete homogeneous
coefficients bound \(H_s^{\rm res}/\rho^{2s}\), by the power-sum generating
function. The bound extends to \(\rho=0\) by homogeneity. The same filled
vector bound applies to the full spectrum when only \(\alpha\) is capped.

With single-count indicators, \eqref{eq:F.2} gives, for every
$\max(0,\allowbreak m-b)\le s\le\min(a,\allowbreak m)$,
\[
p_m\le
L_a\alpha^{k-m}
\sqrt{H_s^{\rm res}H_{m-s}^{\rm res}}\,
\frac{\binom km}{\binom as\binom b{m-s}}.
\]
Taking the least such cost bounds $p_m$. With
$H_s^{\rm res}\le\rho^{2s}$ this amounts to maximizing the
hypergeometric probability. An additional bound comes
from fixing all \(a\) slots to the leading vector. This occupies a single
row of \(K\), of total mass at most \(L_a\). For \(m\le b\) it gives
\(p_m\le L_a\binom km\alpha^{k-m}b_2^m/\binom b m\). Removing the
restriction and using Cauchy--Schwarz on all ordered tuples gives the
alternative \(c_k\alpha^{k-m}b_2^m\).

When both weight vectors are indicators of at least one residual slot,
\(q_0=q_1=0,\allowbreak \ q_2=2ab/[k(k-1)],\allowbreak \ q_3=3ab/[k(k-1)]\), and \(q_m\)
is nondecreasing. Indeed
\[
q_m=1-\frac{\binom am+\binom bm}{\binom km}.
\]
Each ratio on the right decreases with $m$, since its consecutive
ratio is $(a-m)/(k-m)$ or $(b-m)/(k-m)$ until it becomes zero.
If \(C\) is the right side of \eqref{eq:F.2}, either \(C/q_2\)
bounds the whole mass above one or \(p_2/3+C/q_3\) does. For the
balanced split we also use \(f=h=(x,\allowbreak 1,\allowbreak z,\allowbreak z,\allowbreak \ldots)\). For \(u\) with
\(q_u>0\), the full loss is at most
\begin{equation}
C/q_u+\sum_m (1-q_m/q_u)_+p_m.
\label{eq:F.3}
\end{equation}
The rational triples \((x,\allowbreak z,\allowbreak u)\) used are \((1/4,\allowbreak 3/4,\allowbreak 2),\allowbreak (1/8,\allowbreak 3/4,\allowbreak 2),\allowbreak 
(1/4,\allowbreak 1/2,\allowbreak 2),\allowbreak (1/8,\allowbreak 3/2,\allowbreak 3)\). All estimates apply to signed matching
contractions with arbitrary left and right singular frames.

\end{proof}

\subsection{Bounds for zero, one and two residual slots}\label{sec:F.3}

\begin{lemma}[Leading-vector derivatives]\label{stmt:F.3}

In Lemma \ref{stmt:F.2} suppose both leading vectors have squared coordinates at most $C$, with $1/n\le C\le(n-1)/n$. The power-sum intervals, finite gradient and Hessian sums, and joint credit inequalities below bound $p_0,\allowbreak p_1,\allowbreak p_2$. A sublevel line cap supplies $C=\min((n-1)/n,\allowbreak \mu/(r^2\alpha^2))$; the derivative bounds themselves need only the coordinate cap.

\end{lemma}

\begin{proof}

Let \(P\) project orthogonally off \(\mathbf1,\allowbreak v\), using the right leading
vector on the other side. Given a sublevel bound \(\mu\) on the squared
row and column norms of \(B\), set
\(C=\min((n-1)/n,\allowbreak \mu/(r^2\alpha^2))\) and \(\eta=\sqrt{C-1/n}\).
Every squared coordinate of either leading vector is at most \(C\) by
the coordinate projection onto \(V\) and the corresponding line energy.
The line bound is from Appendix \ref{sec:C}.

The squared coordinates differ from their mean by Euclidean norm at most
\(\eta\). Thus the even power sum \(p_{2h}(v)\) lies between \(n^{1-h}\)
and \(C^{h-1}\), while
\[
 |p_{2h+1}(v)|\le C^{h-1}\min(\sqrt C,h\eta),\qquad
 |p_3(v)|\le\sqrt C-1/(n\sqrt C).
\]
For the first odd bound subtract \(n^{-h}\) from the powers \((v_i^2)^h\)
before applying Cauchy--Schwarz. The last bound follows by expanding
\(\sum_i(\sqrt C-v_i)(v_i+1/(n\sqrt C))^2\ge0\) and its reflected
version. Newton's identities with outward endpoints, intersected with
the two-value signed extrema, give intervals for every \(e_j(v)\).
In particular the pure loss uses the product of the positive and negative
extrema, with zero loss if the admissible interval has only one sign.

Contracting \(T\) with \(k-1\) copies of \(v\) gives \(\nabla e_k(v)/k\).
With \(k-2\) copies it gives \(\nabla^2e_k(v)/[k(k-1)]\). Both norms on the residual directions
are at most \(E_{n,k}\). A direct refinement follows from
\(L(z)=\prod_i(1+zv_i)\), \(b_i(z)=(1+zv_i)^{-1}\). The gradient and
Hessian are the respective coefficients of \(z^{k-1}\) in \(L b\) and
\(z^{k-2}\) in \(L(bb^\top-\operatorname{diag} b^2)\).
The projected vectors satisfy
\[
 \|P v^{\circ 2h}\|\le h C^{h-1}\eta,\qquad
 \|P v^{\circ(2h+1)}\|\le \sqrt C\,h C^{h-1}\eta .
\]
Subtract a constant in the first formula and a multiple of \(v\) in
the second. The first two coefficients of \(Pb(z)\) vanish. Here are the finite coefficient bounds used in each degree. Let
$[e_j^-,\allowbreak e_j^+]$ be the Newton interval above and put
$E_j^*=\max(|e_j^-|,\allowbreak |e_j^+|)$, with $E_0^*=1$. Set $A_0=A_1=0$ and
\[
A_{2h}=hC^{h-1}\eta,\qquad
A_{2h+1}=hC^{h-1/2}\eta,\qquad
D_i=(i+1)C^{i/2}+\sum_{j=2}^{i-2}A_jA_{i-j}\quad(h\ge1).
\]
An empty sum is zero. Define
\[
\begin{aligned}
G_k&=\min\left(E_{n,k},\frac1k\sum_{i=2}^{k-1}E_{k-1-i}^*A_i\right),\\
J_k&=\min\left(E_{n,k},\frac1{k(k-1)}
                   \sum_{i=0}^{k-2}E_{k-2-i}^*D_i\right).
\end{aligned}
\]
Then $\|P\nabla e_k(v)/k\|\le G_k$ and
$\|P\nabla^2e_k(v)P/[k(k-1)]\|_{\rm op}\le J_k$, on either frame.
Indeed $Pb(z)=\sum_{i\ge2}(-z)^iPv^{\circ i}$; its outer product has
degree-$i$ norm at most $\sum_{j=2}^{i-2}A_jA_{i-j}$. The degree-$i$
coefficient of $\operatorname{diag}b(z)^2$ has norm at most
$(i+1)C^{i/2}$. Multiply by $L(z)=\sum e_j(v)z^j$ and use the triangle
inequality. The alternative $E_{n,k}$ bound follows by fixing all other
slots of the multilinear form.

Explicitly, the interval recurrence is
\[
I_0=[1,1],\qquad
I_j=\frac1j\sum_{i=1}^j(-1)^{i-1}I_{j-i}\mathcal P_i,
\]
with outward interval operations and the power-sum intervals $\mathcal P_i$
above, including $\mathcal P_1=[0,\allowbreak 0]$. Intersect every $I_j$ with the
signed two-value interval of Lemma \ref{stmt:E.1}. Newton's identity inductively
shows containment of $e_j(v)$; no independence of power sums is assumed.

The explicit costs are
\[
\begin{aligned}
p_0&\le a_k k!\alpha^k\max(0,-e_k^-)\max(0,e_k^+),\\
p_1&\le a_k k!k\alpha^{k-1}b_2G_k^2,\\
p_2&\le a_k k!\binom k2\alpha^{k-2}\rho^2J_k^2.
\end{aligned}
\]
Write \(M=a_k k!E_{n,k}^2\). The separate gradient cost for \(p_1\) is
\(a_k k! k\alpha^{k-1}b_2\) times the product of the two projected
gradient norms after division by \(k\). The Hessian cost for \(p_2\)
is \(a_k k!\binom k2\alpha^{k-2}\rho^2\) times the corresponding product
of projected, normalized Hessian operator norms. The second statement
again follows from the row and column sum bound for the absolute entrywise
product of the two matrices. Both estimates bound the sum of negative
parts, as required in \eqref{eq:F.2}.

For nonnegative credits \(u_0,\allowbreak u_1,\allowbreak u_2\) on the first three masses one also has
\[
 u_0p_0+u_1p_1\le M\max(u_0\alpha^k,u_1k\alpha^{k-1}b_2),\qquad
 u_0p_0+u_1p_1+u_2p_2\le M\alpha^{k-2}(D+N\rho^2)
\]
whenever \(D\ge u_0\alpha^2,\allowbreak \ N\ge u_2\binom k2,\allowbreak \ DN\ge(u_1k\alpha/2)^2\).
For the first comparison use the norm of the one-free-slot tensor.
For the second, fix \(k-2\) leading slots. Use the two-free-slot matrix
in the full singular frames. Test its absolute entrywise product with
the vector \((\sqrt D,\allowbreak \sqrt N\,x_2,\allowbreak \ldots,\allowbreak \sqrt N\,x_d)\) on both sides.
The leading/residual off-diagonal entries occur twice, giving the factor
\(1/2\) in the condition on \(DN\).

\end{proof}

\subsection{Scalar reference and equality}\label{sec:F.4}

\begin{lemma}[Scalar-reference coefficients]\label{stmt:F.4}

For $A\in\Omega_n^0$ and $X=A-U_n$, for $2\le j\le n$ the coefficient of $z^j$ in $\operatorname{per}(U_n+zX)/d_n$ is \eqref{eq:F.4}. The projector estimates below are two-sided coefficient bounds without a sublevel hypothesis. A positive quadratic remainder after these losses gives the stated inner-region inequality and equality conclusion for orders 14--16.

\end{lemma}

\begin{proof}

For \(X=A-U\) and \(q=1/(n-1)\), the center in \(\Pi\)-coordinates is
\(-qQ\). The same subset spaces allow the contributions with \(j\) copies
of \(X\) to be summed before taking absolute values. If \(P_{j,t}\)
projects onto the image under \(X_j\) of the lifted degree-\(t\) space,
the coefficient of \(z^j\) in \(\operatorname{per}(U+zX)/d_n\) is
\begin{equation}
\sum_t b_{j,t}\operatorname{tr}(P_{j,t}X^{\odot j}),\qquad
 b_{j,t}=\sum_{\ell=t}^{n-j}
     \binom{j+\ell}{j}(-q)^\ell\lambda_{j,\ell,t}.
\label{eq:F.4}
\end{equation}
Here \(X^{\odot j}\) is the restriction of \(X^{\otimes j}\) to symmetric
tensors. For \(\ell=0\) the only eigenvalue is \(c_j\) at \(t=0\).
Equation \eqref{eq:F.4} follows by placing the other \(\ell\) slots at \(-qQ\)
and contracting them, which produces \(M_j M_j^\top\). The left
eigenspaces are the same for every \(\ell\). For \(j=3\) the verifier
keeps Lemma \ref{stmt:E.4}'s exact \(k=3,\allowbreak 4\) cubic estimate and applies \eqref{eq:F.4}
only to \(\ell\ge2\). The coefficientwise bounds of Lemma \ref{stmt:E.4} remain available.

The trivial space contributes \(b_{j,0}H_j(X)/c_j\).
For a normalized \(X\) its absolute coefficient is bounded using both
the two-sided constants of Lemmas \ref{stmt:B.1}, B.3 and C.2 and \(\min_a L_a\), the latter from \eqref{eq:F.2}
applied to absolute products with unit weights. Each other projector
has rank at most \(d_t\) and one-slot partial trace proportional to \(Q\)
by permutation invariance. A singular decomposition and Cauchy--Schwarz
bound \(|\operatorname{tr}(P_{j,t}X^{\odot j})|\) by the geometric mean
of the two positive singular-frame evaluations. In either evaluation,
bound a product of \(j\) singular values by the mean of their \(j\)-th
powers. For \(j\ge2,\allowbreak \ \|X\|_F=1\), this gives \(d_t/(n-1)\).
Alternatively, for any group of the orthogonal projectors its cost
is at most \((\sum d_t b_{j,t}^2)^{1/2}\) by Hilbert--Schmidt, since
\(\|X^{\odot j}\|_F^2=h_j(\sigma(X)^2)\le1\).
The verifier takes the better split between these estimates and restores
\(s^j\). The verifier independently obtains \eqref{eq:F.4} from the permanent
completions of \(U\). Its \(j\)-set kernel at overlap \(h\) counts
permutations on \(n-j\) labels avoiding \(n-2j+h\) specified fixed
points, with normalization \(q^{n-j}/d_n\).

The original quadratic modes and the retained cubic bound now give
\(\operatorname{per}A\ge T_n+d_n\delta_n s^2\) for \(s\le21/100\).
The certificate generator's \(\delta_n\) for \(n=14,\allowbreak 15,\allowbreak 16\) are respectively
\(37033779595767/10^{16},\allowbreak \,156524402130483/10^{16},\allowbreak \,
33453369767367/(125\cdot10^{13})\). The costs after division by \(s^2\)
increase with \(s\), as in the expansion in Section \ref{sec:8.3}. These
positive margins resolve equality throughout the inner regions.

\end{proof}

\section{Two leading modes and Gram contractions}\label{sec:G}

This appendix supplies two-mode bounds and marked Gram estimates for splits with at most four slots on either side for certificate key \textbf{A14} (orders 14) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{The binary polynomial and the remaining modes}\label{sec:G.1}

Put \(\Pi=J/n,\allowbreak \ Q=I-\Pi,\allowbreak \ V=\mathbf1^\perp,\allowbreak \ d=n-1,\allowbreak \ B=A-\Pi,\allowbreak \ r=\|B\|_F,\allowbreak \ W=B/r\). Put $s=\|A-U_n\|_F$. Thus \(r^2=1/(n-1)+s^2\). Write \(d_n=n!/n^n,\allowbreak \ a_k=n^k/(n)_k\) with falling factorial, and \(\sigma_k(C)\) for the sum of all \(k\)-by-\(k\) subpermanents. Counting the \((n-k)!\) completions gives
\[
 \operatorname{per}A/d_n=1+\sum_{k=2}^n H_k(W)r^k,\qquad H_k=a_k\sigma_k.
\]
The linear term vanishes by centering.

\begin{lemma}[Two leading singular modes]\label{stmt:G.1}

Let $W$ be real centered of norm one with leading singular values $\alpha,\allowbreak \beta$. Its plane contribution is \eqref{eq:G.1}, the remaining contribution has the two-sided bound \eqref{eq:G.2}, and \eqref{eq:G.3} gives the stated one-sided bound and same-sign credits. These statements hold at arbitrary rank; coordinate caps are needed only for the signed extrema in a credit.

\end{lemma}

\begin{proof}

Write \(W=\alpha v z^\top+\beta u y^\top+R\) in real singular coordinates on \(V\), with leading singular values \(\alpha,\allowbreak \beta\), orthonormal left and right frames, and \(\tau^2=\|R\|_F^2=1-\alpha^2-\beta^2\). For each fixed \(k\), put
\[
 c_m(v,u)=[x^{k-m}t^m]\prod_i(1+xv_i+tu_i).
\]
The contribution \(H_k^{\mathrm{plane}}\) using only the two leading modes is exactly
\begin{equation}
H_k^{\mathrm{plane}}=a_k\sum_{m=0}^k (k-m)!\,m!\,\alpha^{k-m}\beta^m c_m(v,u)c_m(z,y).
\label{eq:G.1}
\end{equation}
Choose the marked left and right labels, then biject the labels of each color. This gives the two factorials and also proves the formula for unnormalized vectors with the corresponding coefficients.
Let \(w_k=\sqrt{a_k k!}\,\operatorname{pol}(e_k|_V)\) be the normalized matching tensor. At a slot split \(a+b=k\), denote its matrices in the left and right singular frames by \(M^L,\allowbreak M^R\), in orthonormal symmetric monomial bases. Write \(x_I\) for the product of the singular values in a multiset \(I\). Then \(H_k(W)=\sum_{I,J}x_Ix_J M^L_{IJ}M^R_{IJ}\). The squared operator norm of either matrix is the subset eigenvalue maximum \(L_a\) (by Lemma \ref{stmt:F.1}).
For an absolute bound on the terms involving \(R\), put \(\pi_j=h_j(\alpha^2,\allowbreak \beta^2)\), where \(h_j\) is complete homogeneous, and \(o_j=\sum_{i=1}^j \pi_{j-i}\tau^{2i}\). These bound the sums of \(x_I^2\) on words in the plane and outside the plane, respectively. The outside estimate uses \(h_i(\sigma(R)^2)\le\tau^{2i}\). Each row and column sum of \((|M^L_{IJ}M^R_{IJ}|)\) is at most \(L_a\) by Cauchy--Schwarz. Its operator norm is therefore at most \(L_a\). Applying this to the three blocks with an outside word gives
\begin{equation}
|H_k-H_k^{\mathrm{plane}}|\le L_a\big(\sqrt{\pi_a o_b}+\sqrt{o_a \pi_b}+\sqrt{o_a o_b}\big).
\label{eq:G.2}
\end{equation}
This bound vanishes at rank two. The minimum over splits is valid at arbitrary rank.

For a signed bound put \(G_L=WW^\top,\allowbreak \ G_R=W^\top W\). Define \(F_a(G_L)=\sum_{I,J}x_I^2(M^L_{IJ})^2\) and \(F_b(G_R)=\sum_{I,J}x_J^2(M^R_{IJ})^2\). Cauchy--Schwarz on the complement of \eqref{eq:G.1} bounds its magnitude by the geometric mean of these sums after removing from each the entries with both words in the plane. For the complete coefficient and every \(t>0\),
\begin{equation}
H_k=-\frac{t F_a(G_L)+F_b(G_R)/t}{2}
  +\frac12\sum_{I,J}\left(\sqrt t\,x_I M^L_{IJ}+x_J M^R_{IJ}/\sqrt t\right)^2 .
\label{eq:G.3}
\end{equation}
A plane entry with \(i,\allowbreak j\) occurrences of the second mode in the two groups is \(\sqrt{a_k k!\binom ai\binom bj}\,c_{i+j}/\binom{k}{i+j}\) in its own frame. Thus \(-H_k\le\sqrt{U_a U_b}\) when \(F_a\le U_a,\allowbreak \ F_b\le U_b\). At equal splits take \(t=1\) and keep the two diagonal squares of \eqref{eq:G.3} that use only the first or only the second singular mode. If \(e_k\) on the admissible unit vectors lies in \([l,\allowbreak h]\), each such mode of size \(x\) reduces the loss bound by \(2a_k k!x^k\max(0,\allowbreak l,\allowbreak -h)^2\). All other squares are nonnegative. The signed estimate uses \eqref{eq:G.3} to control all interactions with the residual.

\end{proof}

\subsection{A subset formula for each squared norm}\label{sec:G.2}

\begin{lemma}[Marked completion kernel]\label{stmt:G.2}

Let $G\succeq0$, $G\mathbf1=0$, $\operatorname{tr}G=1$. Its marked sums satisfy \eqref{eq:G.4} and are nonnegative. For $a+b=k\le n$ and $2a\le n$, the squared tensor norm is $F_a(G)=\sum_{j=0}^a b_jZ_{a,j}(G)$, where \eqref{eq:G.5} gives the exact rational coefficients. Dropping negative coefficients gives an upper bound.

\end{lemma}

\begin{proof}

Let \(G\) denote either Gram matrix. Represent it by vectors \(g_i\) with \(G_{ij}=\langle g_i,\allowbreak g_j\rangle\), \(\sum_i g_i=0\), \(\sum_i\|g_i\|^2=1\). Let \(m\) be an upper bound on every \(\|g_i\|^2\). Throughout an annulus \(r_0\le r\le r_1\) on the target sublevel we may take \(m=\min(d/n,\allowbreak \mu(r_0)/r_0^2)\), using \(G\preceq Q\) and the selected-line capacity bound (by Lemmas \ref{stmt:C.2}--\ref{stmt:C.4}).
For \(0\le j\le a\) define
\[
 Z_{a,j}(G)=\sum_{|S|=|T|=a}\binom{|S\cap T|}{j}\operatorname{per}G[S,T].
\]
Write \(\odot\) for orthogonally symmetrized tensor multiplication, and evaluate the elementary polynomials in that algebra. Expand the minor permanent of a Gram matrix, then sum over the common marked subsets to get
\begin{equation}
Z_{a,j}=a!\sum_{|J|=j}
   \left\|\left(\mathop{\bigodot}_{i\in J}g_i\right)\odot
                    e_{a-j}((g_i)_{i\notin J})\right\|^2 .
\label{eq:G.4}
\end{equation}

The squared norm is \(F_a(G)=\sum_{j=0}^a b_j Z_{a,j}(G)\). To see this, expand the normalized matching tensor over disjoint \(a\)- and \(b\)-sets in the centered distinct-coordinate tensors of Lemma \ref{stmt:F.1}. The squared \(a\)-set kernel at \(S,\allowbreak T\) is \(a_k/\binom ka\) times the sum of \(\operatorname{per}Q[U,\allowbreak V]\) over \(b\)-sets \(U\) avoiding \(S\) and \(V\) avoiding \(T\). Contracting \(G\) in the retained slots produces \(\operatorname{per}G[S,\allowbreak T]\), since \(QGQ=G\).

The certificate generator expands the kernel eigenvalues on the lifted harmonic subset spaces in the triangular basis of binomial intersection kernels. It uses the disjointness and centered Gram eigenvalues in Lemma \ref{stmt:F.1}. Independently, count a common marked \(h\)-set of \(U,\allowbreak V\) and choose its completions on each side. For the splits used in the certificates \(n\ge2a\), so Vandermonde's identity gives
\begin{equation}
b_j=\frac{a_k}{\binom ka}\sum_{h=j}^{b}
 \binom{n-2a}{h-j}\binom{n-a-h}{b-h}^{\!2}(b-h)!(-1/n)^{b-h}.
\label{eq:G.5}
\end{equation}
Indeed the number of common \(h\)-sets before expanding in \(|S\cap T|\) is \(\binom{n-2a+|S\cap T|}{h}\). By \eqref{eq:G.4}, only \(b_j>0\) need be retained for an upper bound.

\end{proof}

\subsection{Incidence bounds through four slots}\label{sec:G.3}

\begin{lemma}[Incidences through four slots]\label{stmt:G.3}

Under Lemma \ref{stmt:G.2} suppose $G_{ii}\le m$, and put $P_h=\operatorname{tr}G^h$. For $1\le a\le4$, the diagonal, one-remaining-slot, and other marked bounds below, including \eqref{eq:G.6}, bound $Z_{a,j}$ from above. They hold throughout this centered positive-semidefinite domain; a sublevel assumption is needed only to sharpen $m$.

\end{lemma}

\begin{proof}

Set \(S=\sum_i g_i^{\odot2}\) regarded as a positive matrix, \(p_i=\|g_i\|^2\), and \(P_h=\operatorname{tr}S^h=\sum_i\sigma_i(W)^{2h}\). Write \(D_a=\min(h_a(\sigma^2),\allowbreak \,a!\binom na/n^a)\). For \(1\le a\le4\),
\[
 Z_{a,a}\le D_a,\qquad Z_{1,0}=0,\qquad
 Z_{a,a-1}\le a!m^{a-1}\binom{n-2}{a-2}\quad(a\ge2).
\]
For the first inequality \(Z_{a,a}\) is the trace of the positive operator \(G^{\odot a}\) on the distinct-coordinate tensors, bounded by its total trace \(h_a(\sigma^2)\). Its other bound follows from \(\|\odot_{i\in J}g_i\|^2\le\prod_{i\in J}p_i\) and Maclaurin's inequality. For the last inequality, \(e_1(g_{\notin J})=-\sum_{i\in J}g_i\). Counting diagonal and off-diagonal products gives \(\sum_{|J|=j}\|\sum_{i\in J}g_i\|^2=\binom{n-2}{j-1}\) for \(j\ge1\).

The remaining entries needed for the two balanced halves and their alternative splits satisfy
\begin{equation}
\begin{array}{c|ccc}
 a& Z_{a,0}\text{ upper}& Z_{a,1}\text{ upper}& Z_{a,2}\text{ upper}\\ \hline
 2&P_2/2&&\\
 3&2mP_2/3&(P_2+2P_3)/2&\\
 4&(P_2^2+2P_4)/8+3m^2P_2/2&50mP_2/3&
       3(n-1)P_2/n+24(n-2)m^3
\end{array}
\label{eq:G.6}
\end{equation}

Put \(T_j=\sum_i g_i^{\odot j}\) in the rest of this paragraph. Centering gives \(e_2=-S/2,\allowbreak \ e_3=T_3/3,\allowbreak \ e_4=S^{\odot2}/8-T_4/4\). Also \(\|T_j\|^2=\sum_{i,h}G_{ih}^j\le m^{j-2}P_2\) for \(j\ge2\), by \(|G_{ih}|\le m\). In the fourth-degree square the cross product \(\langle S^{\odot2},\allowbreak T_4\rangle=\sum_i\langle g_i,\allowbreak Sg_i\rangle^2\) is nonnegative, and \(\|S^{\odot2}\|^2=(P_2^2+2P_4)/3\). These identities give the first column.

For \(Z_{3,1}\), deleting \(i\) leaves \(e_2(g_{\ne i})=g_i^{\odot2}-S/2\). Symmetrization gives \(3\|g_i\odot S\|^2=p_iP_2+2\langle g_i,\allowbreak S^2g_i\rangle\). Hence
\[
 Z_{3,1}=(P_2+2P_3)/2+6\sum_i\big[p_i^3-p_i\langle g_i,Sg_i\rangle\big]
 \le(P_2+2P_3)/2.
\]
For \(Z_{4,1}\), multiplying the deleted cubic by \(g_i\) gives \(g_i\odot T_3/3+g_i^{\odot2}\odot(S/2-g_i^{\odot2})\), with \(T_3=\sum_i g_i^{\odot3}\). The squared norm of \(S/2-g_i^{\odot2}\) is at most \(P_2/4\) because \(\langle g_i,\allowbreak Sg_i\rangle\ge p_i^2\). The triangle inequality in the direct sum over \(i\) and \(\sum_i p_i^2\le m\) give \(\sqrt{Z_{4,1}/24}\le(1/3+1/2)\sqrt{mP_2}\).

Finally put \(b_J=\sum_{i\in J}g_i\) for a pair \(J\). Twice its outside quadratic is \(b_J^{\odot2}-S_{\notin J}\), where the latter matrix sums \(g_i^{\odot2}\) outside \(J\). Both matrices are positive. The squared norm of the difference is at most \(\|b_J\|^4+P_2\). Use \(\|b_J\|^2\le4m\), the pair sum \(\sum_J\|b_J\|^2=n-2\), and \(\sum_{i<j}p_i p_j\le\binom n2/n^2\) in \eqref{eq:G.4}. This proves the last entry of \eqref{eq:G.6}.

\end{proof}

\section{Weighted Gram incidences}\label{sec:H}

This appendix supplies weighted Gram estimates for splits with at most $\min(6,\allowbreak \lfloor n/2\rfloor)$ slots on either side for certificate key \textbf{A12} (orders 12--13) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{Line energies and the cubic and quartic terms}\label{sec:H.1}

Write \(\Pi=J/n,\allowbreak \ Q=I-\Pi,\allowbreak \ d=n-1,\allowbreak \ q=1/d,\allowbreak \ d_n=n!/n^n\). Put \(X=A-U_n,\allowbreak \ B=A-\Pi=-qQ+X,\allowbreak \ s=\|X\|_F,\allowbreak \ r=\|B\|_F,\allowbreak \ W=B/r\). Then \(r^2=q+s^2\). For \(a_k=n^k(n-k)!/n!\) and the sum \(\sigma_k\) of all \(k\)-row, \(k\)-column subpermanents, put \(H_k=a_k\sigma_k\). Completing a partial matching gives
\[
 \operatorname{per}A/d_n=1+\sum_{k=2}^n H_k(W)r^k .
\]
All annular estimates below are applied assuming \(\operatorname{per}A\le T_n\) and \(L\le r\le R<1\).

\begin{lemma}[Line and low-degree floors]\label{stmt:H.1}

For $A\in\Omega_n^0$ and $L\le r\le R<1$, \eqref{eq:H.1} needs no sublevel assumption. On the target sublevel intersect it with Lemma \ref{stmt:C.3} to obtain $m,\allowbreak M$. In a spectral cell $\ell\le\|W\|_{\rm op}\le H$, the floor \eqref{eq:H.2} holds throughout the annulus.

\end{lemma}

\begin{proof}

Let \(p_i\) denote the squared norms of the rows of \(W\), or of its columns. On either side \(\sum p_i=1\). In each row of \(B=-qQ+X\) the two summands are orthogonal, since \(X\) has zero diagonal and zero margins. The squared row norm of \(-qQ\) is \(e=q/n\). Set \(v_i=\|X_{i,*}\|^2\). Centering the columns gives \(v_i\le(d/n)s^2\) by projection of the coordinate vector onto \(\mathbf1^\perp\). Hence, for \(s>0\), the vector \(w_i=v_i/s^2\) is a probability vector with \(\max w_i\le d/n\). Writing \(f=1-q/r^2,\allowbreak \ f_R=1-q/R^2\) gives
\begin{equation}
p_i=(1-f)/n+fw_i,\qquad
 \max p_i\le 1/n+(n-2)f_R/n,\qquad
 \sum p_i^2\le 1/n+(n-2)f_R^2/n.
\label{eq:H.1}
\end{equation}
Indeed \(\sum p_i^2=1/n+f^2(\sum w_i^2-1/n)\) and \(\sum w_i^2\le d/n\). For \(s=0\) both bounds hold by direct evaluation. Transposition proves the column version. We take the smaller of these bounds and the selected-line capacity bounds, denoting the resulting upper bounds by \(m\) and \(M\), respectively (by Lemmas \ref{stmt:C.2}--\ref{stmt:C.4}).
Let \(x\) be the mean of the two actual values of \(\sum p_i^2\), and put \(z=\sum W_{ij}^4,\allowbreak \ P_h=\operatorname{tr}[(WW^\top)^h]\). For a spectral interval \(\ell\le\alpha=\|W\|_{\rm op}\le H\), set \(u=\max(\ell^2,\allowbreak 1/d)\) and \(\gamma=u^2+(1-u)^2/(d-1)\). The singular squares sum to one, so \(P_2\ge\gamma\). The row and column Gram matrices also give \(P_2\ge x\). The diagonal of \(W\) has total squared mass \(1/(nr^2)\). Cauchy--Schwarz on the diagonal and its complement gives \(z\ge z_0=\tau^2/n+(1-\tau)^2/[n(n-1)]\) with \(\tau=1/(nR^2)>1/n\).

On a row of \(B\) with squared norm \(u_i\), summing \((b_{ij}+1/n)(b_{ij}-u_i)^2\ge0\) gives \(\sum_j b_{ij}^3\ge u_i^2-u_i/n\). Average the row and column inequalities before using \(x\le M\). The exact identities \(\sigma_2(B)=r^2/2,\allowbreak \ \sigma_3(B)=2\sum b_{ij}^3/3,\allowbreak \ \sigma_4(W)=1/8+P_2/4-3x/2+3z/2\) yield
\begin{equation}
\begin{aligned}
 \sum_{k=2}^4 H_k(B)&\ge c_2r^2+c_4r^4,\\[3pt]
 c_2&=\frac{a_2}{2}-\frac{2a_3}{3n},\\[3pt]
 c_4&=\frac{2a_3M}{3}+a_4\left(\frac18+\frac{\max(M,\gamma)}4
                            -\frac{3M}{2}+\frac{3z_0}{2}\right).
\end{aligned}
\label{eq:H.2}
\end{equation}
The function of \(x\) obtained before substituting \(M\) is decreasing on both linear pieces since \(a_4>a_3\). This allows one polynomial per spectral interval (by Lemmas \ref{stmt:C.2}--\ref{stmt:C.4}).

\end{proof}

\subsection{The marked Gram sums}\label{sec:H.2}

\begin{lemma}[Weighted marked incidences]\label{stmt:H.2}

Let $G\succeq0$, $G\mathbf1=0$, $\operatorname{tr}G=1$, $G_{ii}\le m$, $\sum G_{ii}^2\le M$, and $\|G\|_{\rm op}\le H^2$. For $0\le j\le a\le n$, \eqref{eq:H.3}--\eqref{eq:H.6} and the generating-function bound below bound the marked sums. They use actual spectral powers $P_i$ and homogeneous coefficients $h_i$, or their upper enclosures. No sublevel hypothesis is intrinsic to these tensor inequalities.

\end{lemma}

\begin{proof}

Take either \(G=WW^\top\) or \(G=W^\top W\), represented by real vectors \(g_i\) with \(G_{ih}=\langle g_i,\allowbreak g_h\rangle,\allowbreak \ \sum g_i=0,\allowbreak \ p_i=\|g_i\|^2\). Products \(\odot\) below are orthogonally symmetrized tensor products. For a set \(J\), put \(V_J=\bigodot_{i\in J}g_i,\allowbreak \ y_J=\sum_{i\in J}g_i,\allowbreak \ w_J=\|V_J\|^2\). The empty product has norm one. For \(0\le j\le a\), the marked sum is
\begin{equation}
Z_{a,j}=\sum_{|S|=|T|=a}\binom{|S\cap T|}{j}\operatorname{per}G[S,T]
 =a!\sum_{|J|=j}\|V_J\odot e_{a-j}(g_{\bar J})\|^2 .
\label{eq:H.3}
\end{equation}
The equality follows by marking the common \(j\)-set first and expanding each squared tensor norm. In particular each \(Z_{a,j}\) is nonnegative.

\textbf{The mass of distinct labels.} Let \(\lambda\) be the eigenvalues of \(G\), and let \(h_j(\lambda)\) be the complete homogeneous polynomial, with \(h_0=1\). Put \(D_j^*=(n)_j/n^j\), where \((n)_j\) is falling. Then
\begin{equation}
j!\sum_{|J|=j} w_J=Z_{j,j}\le D_j^* h_j(\lambda).
\label{eq:H.4}
\end{equation}
To prove this, take a centered circular complex Gaussian vector \(Y\) with covariance \(G\). Writing \(Y\) in independent standard complex Gaussians, terms with unequal exponents of a coordinate and its conjugate have mean zero, and \(\mathbb E|Z|^{2t}=t!\). Thus \(\mathbb E\prod_{i\in J}|Y_i|^2=\operatorname{per}G[J,\allowbreak J]\), including for singular \(G\). Maclaurin's inequality gives \(e_j(|Y_i|^2)\le\binom nj(\|Y\|^2/n)^j\) pointwise. In eigen-coordinates \(\|Y\|^2\) is a sum of independent mean-one exponentials weighted by \(\lambda\), so its \(j\)-th moment is \(j!h_j(\lambda)\). Taking expectations proves \eqref{eq:H.4}. For every even \(n\), a rank-one projection onto a flat centered sign vector attains equality simultaneously in all degrees. The absolute diagonal trace \(h_j(\lambda)\le1\) also follows by expanding \((\sum\lambda_i)^j\).

\textbf{The first power sum after marking.} Define \(K_j=j!\sum_{|J|=j}w_J\|y_J\|^2\) and \(C_j=\min(j^2m,\allowbreak H^2j(n-j)/n)\). Then \(\|y_J\|^2\le C_j\) by the triangle inequality and by testing \(G\) on \(Q\mathbf1_J\). In particular \(K_j\le C_jD_j^*h_j(\lambda)\). Another bound is
\begin{equation}
K_j\le jM+j(j-1)H^2(M-1/n).
\label{eq:H.5}
\end{equation}
Indeed \(w_J\le\prod_{i\in J}p_i\). Draw \(j\) independent labels with probabilities \(p_i\). The distinct draws bound \(K_j\), and including all draws gives \(\mathbb E\|\sum g_{i_t}\|^2=jv+j(j-1)\|\sum p_i g_i\|^2\), where \(v=\sum p_i^2\). Centering gives \(\|\sum p_i g_i\|^2=p^\top Gp\le H^2(v-1/n)\). For \(j=2\), subtract the equal-label contributions \(4\sum p_i^3\ge4v^2\). Thus in \eqref{eq:H.5} we may also use \(2[(1+H^2)b-2b^2-H^2/n]\), with \(b=\min(M,\allowbreak (1+H^2)/4)\).

\textbf{All remaining slots.} Write \(t=a-j\), \(T_i=\sum_{h\notin J}g_h^{\odot i}\). Here \(T_1=-y_J\). For \(i\ge2\),
\[
\|T_i\|^2\le\sum_{h,l}|G_{hl}|^i\le m^{i-2}P_2.
\]
The generating function for the elementary tensors is \(\exp(\sum_{i\ge1}(-1)^{i-1}T_i z^i/i)\) in the symmetric tensor algebra. Since orthogonal symmetrization contracts norms, an upper bound on \(\|e_t(g_{\bar J})\|\) is
\[
 N_{j,t}=[z^t]\exp\left(\sqrt{C_j}\,z+
                 \sum_{i=2}^{t}\sqrt{m^{i-2}P_2}\,z^i/i\right).
\]
Consequently \(Z_{a,j}\le(a!/j!)D_j^*h_j(\lambda)N_{j,t}^2\). For \(t=1\) also use \((a!/j!)K_j\). For \(t=2\), \(2e_2(g_{\bar J})=y_J^{\odot2}-T_2\). Both matrices on the right before subtraction are positive semidefinite, so
\begin{equation}
Z_{a,j}\le\frac{a!}{4j!}
        \big(C_j K_j+D_j^*h_j(\lambda)P_2\big).
\label{eq:H.6}
\end{equation}
This follows by summing \(w_J(\|y_J\|^4+\|T_2\|^2)\) and using \(\|T_2\|^2\le P_2\). The computation intersects these upper bounds with Lemma \ref{stmt:G.3}. It uses all splits with at most \(\min(6,\allowbreak \lfloor n/2\rfloor)\) slots on each side 

\end{proof}

\subsection{From the incidences to a signed permanent bound}\label{sec:H.3}

\begin{lemma}[Signed split on a closed cell]\label{stmt:H.3}

For $n\ge4$, on a sublevel cell as in Lemma \ref{stmt:H.1}, \eqref{eq:H.7}, Lemma \ref{stmt:H.2}, and the same-sign credits below give one-sided losses for $H_k(W)$. The trace-constrained spectrum bounds hold throughout the cell. With $c_2>0$ and nonnegative higher-degree losses, the resulting radial polynomial has its minimum at an endpoint.

\end{lemma}

\begin{proof}

For \(k=a+b\) let \(F_{k,a}(G)\) be the squared norm of the normalized elementary matching tensor with \(G^{1/2}\) applied in its first \(a\) slots. The normalization is \(w_k=\sqrt{a_k k!}\operatorname{pol}(e_k|_{\mathbf1^\perp})\), so \(H_k(W)=\langle w_k,\allowbreak W^{\otimes k}w_k\rangle\). Lemma \ref{stmt:G.2} gives \(F_{k,a}(G)=\sum_{j=0}^a b_j Z_{a,j}\). For \(2a\le n\) the marked-completion formula is
\begin{equation}
b_j=\frac{a_k}{\binom ka}
   \sum_{h=j}^b\binom{n-2a}{h-j}\binom{n-a-h}{b-h}^{\!2}
           (b-h)!(-1/n)^{b-h}.
\label{eq:H.7}
\end{equation}
Indeed the two omitted \(b\)-sets must avoid their respective retained \(a\)-sets. Counting a common marked \(h\)-set in their centered Gram kernel gives \(\binom{n-2a+|S\cap T|}{h}\). Expanding this last binomial in \(\binom{|S\cap T|}{j}\) gives \eqref{eq:H.7}. Only positive \(b_j\) are required for an upper bound.

In the left and right singular frames, Cauchy--Schwarz across the split gives \(-H_k(W)\le\sqrt{F_{k,a}(WW^\top)F_{k,b}(W^\top W)}\). For \(a=b\) we also retain the two nonnegative squares from \eqref{eq:G.3}. For each of the first two modes with certified squared size at least \(z>0\), this subtracts \(2a_k k!z^a\operatorname{dist}(0,\allowbreak I_k)^2\) from the common upper norm bound. Here \(I_k\) encloses \(e_k\) for centered unit vectors with squared coordinates at most \(\min(d/n,\allowbreak m/z)\). We use \(z=\max(\ell^2,\allowbreak 1/d)\) and \(z=(1-H^2)/(d-1)\), omitting a zero lower bound (by Lemma \ref{stmt:G.1}).
For the power sums and \(h_j\), the trace of \(W\) is \(-1/r\). The first two singular values sum to at most \(c=\min(\sqrt2,\allowbreak H+\sqrt{1-\max(\ell^2,1/d)})\). The remaining singular squares have sum at least \(\delta=(1/R-c)_+^2/(d-2)\) by Cauchy--Schwarz and the trace norm inequality. The first \(i\) singular squares sum to at most \(\min(1,\allowbreak iH^2)\), improved to at most \(1-\delta\) for \(i=1,\allowbreak 2\). Sorting differences of these prefix bounds gives a vector majorizing the squared spectrum. Its power sums and complete homogeneous coefficients bound the corresponding actual quantities. Indeed each original prefix is bounded by the sum of the corresponding unsorted differences, which is no greater than the sum of the same number of largest differences. Majorization and the nonnegative power-sum recurrence then give the claim.
In each degree \(k\ge5\) take the smallest available nonnegative loss \(b_k'\) from the new splits, Lemmas \ref{stmt:E.1}--\ref{stmt:E.2} and F.2--F.3, and the two-sided centered spectral estimates. The new splits at order 13 cover degrees 5 through 12. The earlier bounds supply degree 13. Together with \eqref{eq:H.2} this gives
\[
 \operatorname{per}A/d_n-1\ \ge\
       c_2 r^2+c_4r^4-\sum_{k=5}^n b_k' r^k .
\]
The coefficients apply to the entire cell. The derivative of the right side divided by \(r^3\) is decreasing because \(c_2>0\) and \(b_k'\ge0\). Consequently the polynomial attains its minimum on the annulus at an endpoint To see the endpoint claim, the derivative divided by $r^3$ is $2c_2/r^2+4c_4-\sum_{k\ge5}kb_k^\prime r^{k-4}$, which decreases strictly. It can cross zero only from positive to negative, so any interior critical point is a maximum.

\end{proof}

\section{Complementary matching minors}\label{sec:I}

This appendix supplies the full-degree bound, improved marked bounds used in degrees 5--8, and a coupled low-degree floor for certificate key \textbf{A10} (orders 10--11) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{Two bounds on the full degree}\label{sec:I.1}

Put \(d_n=n!/n^n,\allowbreak \ B=A-J/n,\allowbreak \ r=\|B\|_F,\allowbreak \ W=B/r\) and \(\alpha=\|W\|_{\rm op}\). Then \(r^2=1/(n-1)+s^2\) for \(s=\|A-U_n\|_F\). Write \(\sigma_k(W)\) for the sum of all \(k\)-row, \(k\)-column subpermanents, \(a_k=n^k(n-k)!/n!\), and \(H_k=a_k\sigma_k\). Completing partial matchings gives \(\operatorname{per}A/d_n=1+\sum_{k=2}^n r^k H_k(W)\).

\begin{lemma}[Full-degree complement bounds]\label{stmt:I.1}

Let $W$ be real centered with norm one and squared singular spectrum $\lambda$. Put $a=\lfloor n/2\rfloor$, $b=n-a$. Then \eqref{eq:I.1} and \eqref{eq:I.2} are two-sided bounds on $H_n(W)$ without a sublevel hypothesis. Bound \eqref{eq:I.2} requires only zero row sums.

\end{lemma}

\begin{proof}

Take \(a+b=n\), with \(a=\lfloor n/2\rfloor\). For the matrices \(M_j[I,\allowbreak J]=\operatorname{per} W[I,\allowbreak J]\) of square minors on \(j\)-sets, every choice of \(I\) gives the Laplace expansion \(\operatorname{per}W=\sum_J M_a[I,\allowbreak J]M_b[I^c,\allowbreak J^c]\). Summing over \(I\) and using Cauchy--Schwarz on the complementary pairs gives
\[
 \binom na|\operatorname{per}W|\le \|M_a\|_F\|M_b\|_F.
\]
Let \(G=WW^\top\), with eigenvalues \(\lambda_i\) summing to one. For fixed \(I\), the entries \(M_j[I,\allowbreak J]\) are the inner products of \(\sqrt{j!}\,\bigodot_{i\in I}W_{i,*}\) with the orthonormal tensors \(\sqrt{j!}\,\bigodot_{h\in J}e_h\). Here \(\odot\) denotes orthogonal symmetrization. Bessel's inequality bounds the squared row sum by \(\operatorname{per}G[I,\allowbreak I]\). Summing and applying \eqref{eq:H.4} yields
\[
 \|M_j\|_F^2\le \sum_{|I|=j}\operatorname{per}G[I,I]
 \le \frac{(n)_j}{n^j}h_j(\lambda).
\]
Here \(h_j\) is complete homogeneous and \((n)_j=n!/(n-j)!\). Thus
\begin{equation}
|H_n(W)|\le a_n\sqrt{\frac{a!b!}{n^n}\,h_a(\lambda)h_b(\lambda)}.
\label{eq:I.1}
\end{equation}
The complement bijection applies also when \(2b>n\). It allows the six retained labels at order 11 to be indexed by the omitted five (by Lemma \ref{stmt:H.2}).
A second bound keeps the signs of the complete sum. If \(T\) is the symmetric multilinear polarization of \(x_1\cdots x_n\) on the real zero-sum hyperplane, then \(\operatorname{per}W=n!T(W_{1,*},\allowbreak \ldots,\allowbreak W_{n,*})\). Its norm is the largest absolute product on the centered unit sphere. At a nonzero maximum, Lagrange multipliers for the logarithm of the product give \(1/x_i=c+d x_i\), hence two coordinate values. For multiplicities \(j,\allowbreak n-j\), \(1\le j\le n/2\), the product has magnitude \(n^{-n/2}(j/(n-j))^{(n-2j)/2}\). The latter factor increases to its value at \(j=a\). The product of the row norms is at most \(n^{-n/2}\). The real Hilbert-space polarization theorem therefore gives
\begin{equation}
|H_n(W)|\le \sqrt{a/b}.
\label{eq:I.2}
\end{equation}
Identical rows in the maximizing direction attain \eqref{eq:I.2} on the row-centered domain. The proof uses both \eqref{eq:I.1} and \eqref{eq:I.2} on the doubly centered domain (by Lemma \ref{stmt:E.1}).

\end{proof}

\subsection{Retaining the omitted labels in small Gram contractions}\label{sec:I.2}

\begin{lemma}[Complement-marked contractions]\label{stmt:I.2}

Let $G$ be either normalized centered Gram matrix in a spectral cell, with $G_{ii}\le m$, $\sum G_{ii}^2\le M$, $\|G\|_{\rm op}\le H^2$, and the spectral lower bounds below. Then \eqref{eq:I.3} are identities, $D,\allowbreak E$ are the stated lower bounds, and \eqref{eq:I.4}--\eqref{eq:I.6} bound the marked contractions. The quadratic simplification of \eqref{eq:I.4} additionally requires $m\le2/3$. Only these Gram statistics are needed.

\end{lemma}

\begin{proof}

Take either \(G=WW^\top\) or \(W^\top W\) and centered Gram vectors \(g_i\), so \(G_{ih}=\langle g_i,\allowbreak g_h\rangle\) and \(\sum_i g_i=0\). Put \(p_i=G_{ii}\), \(q_i=(G^2)_{ii}\), \(P_j=\operatorname{tr}(G^j)\), \(v=\sum p_i^2\), \(s_j=\sum p_i^j\), \(h=1/n\). In a spectral cell \(\ell\le\alpha\le H\), Lemmas \ref{stmt:C.3} and H.1 give \(p_i\le m,\allowbreak \ v\le M\) on the target sublevel. Write \(l=\max(\ell^2,\allowbreak 1/(n-1))\), \(\gamma=l^2+(1-l)^2/(n-2)\). Spreading the remaining singular squares equally gives \(P_2\ge\gamma,\allowbreak \ P_3\ge l^3+(1-l)^3/(n-2)^2\).

Let \(J\) be a marked set, \(V_J=\bigodot_{i\in J} g_i,\allowbreak \ w_J=\|V_J\|^2,\allowbreak \ y_J=\sum_{i\in J}g_i\), and \(K=\sum_i g_i g_i^\top\). The \(e_t\) in the next formula are elementary symmetric tensors. The marked sums \(Z_{a,j}=a!\sum_{|J|=j}\|V_J\odot e_{a-j}(g_{\bar J})\|^2\) are nonnegative. Lemma \ref{stmt:H.3} use these sums with explicit intersection coefficients. The new bounds tighten their positive coefficients.

First,
\begin{equation}
Z_{2,2}=(1+P_2)/2-v,\qquad
 Z_{3,1}=P_2/2+P_3-6\sum_i p_i(q_i-p_i^2).
\label{eq:I.3}
\end{equation}
The first identity sums the two terms of each principal two-permanent. For the second, \(e_2(g_{\bar i})=g_i^{\odot2}-K/2\). The cross inner product \(\langle g_i^{\odot3},\allowbreak g_i\odot K\rangle\) is \(p_iq_i\), and \(\sum_i\|g_i\odot K\|^2=(P_2+2P_3)/3\).

The estimates use the following lower bounds, with \(D\) denoting a scalar here:
\[
\begin{aligned}
 D&=\frac1n\max\left\{\frac{\gamma^2}{H^2},\,l^3+\frac{(1-l)^3}{(n-2)^2}\right\}
 \le\sum p_iq_i,\\
 E&=\max\{0,D-\min(mM,h^2+(2h+m)(M-h))\}\le \sum p_i(q_i-p_i^2).
\end{aligned}
\]
Indeed \(q_i\le H^2p_i\) and \(\sum q_i^2\ge P_2^2/n\). In an eigenbasis \(u_t\), \(\sum_i p_iq_i\ge\sum_t\lambda_t^3\sum_i u_{it}^4\ge P_3/n\). Also \(q_i\ge p_i^2\), \(s_3\le mv\), and expanding about \(h\) gives \(s_3\le h^2+(2h+m)(v-h)\).

For three marked labels, center the single remaining slot and use \(w_J\le\prod_{i\in J}p_i\). Expanding the diagonal and off-diagonal contributions gives
\begin{equation}
\frac{Z_{4,3}}{24}
 \le \sum_{|J|=3}\left(\prod_{i\in J}p_i\right)\|y_J\|^2
 = \frac{1-v}{2}v-2s_3+3s_4+(p-2p^{\circ2})^\top Gp .
\label{eq:I.4}
\end{equation}
The diagonal weight of label \(i\) is \(p_i^2(e_2(p)-p_i+p_i^2)\). For an ordered pair \(i\ne j\) the remaining weight is \(p_i p_j(1-p_i-p_j)\). To bound the last term in \eqref{eq:I.4}, \(x-2x^2\) has Lipschitz constant \(L=\max(1,\allowbreak |1-4m|)\) on \([0,\allowbreak m]\). The pairwise formula for variance and \(G\mathbf1=0\) bound that term by \(LH^2(v-h)\). When \(m\le2/3\), \(s_4\le m s_3\) and \(s_3\ge v^2\) leave a concave quadratic, maximized on \(h\le v\le M\).

For two marked labels at degree four put \(K_{\bar J}=\sum_{h'\notin J}g_{h'}g_{h'}^\top\). Then \(2e_2(g_{\bar J})=y_Jy_J^\top-K_{\bar J}\). The following are bounds on the two terms which depend on the complement:
\begin{equation}
\begin{split}
 2\sum_{|J|=2}w_J\|K_{\bar J}\|_F^2
   &\le Z_{2,2}P_2-(1-m)D,\\
 2\sum_{|J|=2}w_J\, y_J^\top K_{\bar J}y_J
   &\ge (1-3m)_+ E .
\end{split}
\label{eq:I.5}
\end{equation}
For \(J=\{i,\allowbreak j\}\), \(2w_J=p_ip_j+G_{ij}^2\). The terms removed from \(\|K\|_F^2=\sum_{i,j}G_{ij}^2\) have mass at least \(q_i+q_j\). Summing \(p_i p_j(q_i+q_j)\) gives \(\sum_i p_i(1-p_i)q_i\). For the second inequality fix an outside label \(t\). With \(z_i=G_{it}\),
\[
 \sum_{i<j,\ i,j\ne t}p_i p_j(z_i+z_j)^2
 =\sum_{i\ne t}p_i(1-p_t-2p_i)z_i^2
    +\Big(\sum_{i\ne t}p_i z_i\Big)^2.
\]
Sum over \(t\) and use nonnegativity when \(1-3m<0\).

Finally \(C=\min(4m,\allowbreak 2(n-2)H^2/n)\) bounds \(\|y_J\|^2\). The pair-draw calculation gives
\(2\sum w_J\|y_J\|^2\le K_2^*=\min(CZ_{2,2},\allowbreak \,2[(1+H^2)v_0-2v_0^2-H^2h])\), with \(v_0=\min(M,\allowbreak (1+H^2)/4)\). Indeed replacing \(w_J\) by \(p_i p_j\) and summing yields \(2(v-2s_3+p^\top Gp)\), with \(s_3\ge v^2\). Symmetrization contracts norms, so \eqref{eq:I.5} yields
\begin{equation}
Z_{4,2}\le 3\{CK_2^*+Z_{2,2}P_2-(1-m)D-2(1-3m)_+E\}.
\label{eq:I.6}
\end{equation}
The evaluator uses upper spectral power bounds for positive terms and the lower bounds above for deductions. Equations \eqref{eq:I.3}--\eqref{eq:I.6} enter the balanced splits in degrees 5 through 8. Lemma \ref{stmt:H.2} remains available degree by degree.

\end{proof}

\subsection{Coupling the cubic and quartic entry moments}\label{sec:I.3}

\begin{lemma}[Coupled cubic and quartic floor]\label{stmt:I.3}

Let $A\in\Omega_n^0$, $h=1/n$, $d=2a_3/3$, $c=3a_4/2$, and $d\ge2hc$. On a cell with the statistics of Lemma \ref{stmt:I.2} and $L_r\le r\le R_r$, the coefficients below give $H_2+H_3+H_4\ge C_2r^2+C_4r^4$. At orders 10 and 11, $C_2>0$ and the stated monotonicity condition holds, so the higher-degree polynomial may be checked at its two radial endpoints.

\end{lemma}

\begin{proof}

Write \(u=r^2,\allowbreak \ d=2a_3/3,\allowbreak \ c=3a_4/2\). On each row of \(B\) let \(e=\sum b_j^2\). When \(d\ge2hc\), as at orders 10 and 11, every entry \(x=b_j\ge-h\) satisfies
\[
 (x+h)(x-e)^2[d+c(x+2e-h)]\ge0.
\]
Subtracting this polynomial from \(dx^3+cx^4\) leaves a quadratic. Its row sum depends only on \(n,\allowbreak 0,\allowbreak e\), the zeroth, first, and second row moments. Evaluating on the two-point law of mean zero supported at \(-h,\allowbreak e\) gives the same moments after multiplication by \(n\). Thus
\[
 \sum_j (db_j^3+cb_j^4)\ge d(e^2-he)+ce(e^2-he+h^2).
\]
This includes \(e=0\) by continuity. Apply the same bound to columns and average. Let \(x\) be the mean of the two values \(\sum p_i^2\). The mean of the two values \(\sum p_i^3\) is at least \(h^2\). On \(L_r\le r\le R_r\), the exact second, third and fourth matching identities therefore give \(\sum_{k=2}^4 H_k(B)\ge C_2u+C_4u^2\), where
\[
 C_2=a_2/2-dh+ch^2,\qquad
 C_4=a_4(1/8+\max(M,\gamma)/4)+[d-c(1+h)]M+cL_r^2h^2 .
\]
Replacing \(x\le M\) by \(M\) is valid because \(d-c(1+h)+a_4/4<0\). Each cell also retains \eqref{eq:H.2}. For either polynomial the higher-degree losses \(b_k\) are nonnegative and \(C_2>0\). The derivative of \(C_2 r^2+C_4r^4-\sum_{k\ge5}b_k r^k\), divided by \(r^3\), decreases on \(r>0\). The polynomial therefore attains its minimum on a closed radial interval at an endpoint (by the endpoint argument in Lemma \ref{stmt:H.3}).

\end{proof}

\section{Joint harmonic forms in orders eight and nine}\label{sec:J}

This appendix supplies the signed harmonic form for degrees 5--8, with the full-degree bound supplying degree 9 for certificate key \textbf{A8} (orders 8--9) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{The omitted pair and the degree-eight test}\label{sec:J.1}

Put \(q=1/(n-1)\), \(d_n=n!/n^n\), \(Q=I-J/n\), \(B=A-J/n\), \(r=\|B\|_F\), \(W=B/r\), \(s=\|A-U_n\|_F\). Then \(r^2=q+s^2\), both margins of \(W\) vanish, \(\|W\|_F=1\), and \(\operatorname{tr}W=-1/r\). Write \(\sigma_k(W)\) for the sum of all \(k\)-by-\(k\) subpermanents, \(a_{n,k}=n^k(n-k)!/n!\), and \(H_k=a_{n,k}\sigma_k\). Completing the other edges against \(J/n\) gives
\[
 \operatorname{per}A/d_n=1+\sum_{k=2}^n r^k H_k(W).
\]

\begin{lemma}[Signed complementary spectrum]\label{stmt:J.1}

For real centered $W$ of norm one, \eqref{eq:J.1} holds for every split $a+b=k\le n$. At order nine, the signed four-slot spectrum below gives $-H_8(W)\le(a_{n,8}/70)(116/81)h_4(\lambda)$. This is a one-sided bound on the full centered space.

\end{lemma}

\begin{proof}

For \(a+b=k\) let \(D_{ab}\) be the disjointness matrix from \(b\)-sets to \(a\)-sets. Let \(N_a[I,\allowbreak J]=\operatorname{per}W[I,\allowbreak J]\). Each matching has \(\binom{k}{a}\) ordered splits into an \(a\)-matching and a \(b\)-matching, so
\begin{equation}
\binom{k}{a}\sigma_k(W)=\langle N_a,D_{ab}N_bD_{ab}^{\mathsf T}\rangle_F.
\label{eq:J.1}
\end{equation}
When \(n=9,\allowbreak \ a=b=4\), every contributing pair of disjoint four-sets determines the omitted label. The two copies of \(D_{44}\) retain the row and column omissions separately.

On \(V=\mathbf 1^\perp\), write \(W_a\) for \(W^{\otimes a}\) acting on the symmetric tensors of order \(a\). Let \(X_a e_I\) be the sum of all ordered tensors of the \(Qe_i,\allowbreak \ i\in I\), divided by \(\sqrt{a!}\). Then \(N_a=X_a^{\mathsf T}W_a X_a\). On harmonic level \(t\) of the \(a\)-set space the Gram matrix \(X_a^{\mathsf T}X_a\) has eigenvalue
\[
 g_{a,t}=\sum_{j=t}^a (a-j)!(-1/n)^{a-j}
                 \binom{a-t}{j-t}\binom{n-j-t}{a-j}.
\]
The corresponding eigenvalue of \(X_aD_{aa}X_a^{\mathsf T}\) is \(e_{a,t}=(-1)^t\binom{n-a-t}{a-t}g_{a,t}\). The orthogonal complement of the image contributes eigenvalue zero. The harmonic spaces are the lifts of functions on \(t\)-sets whose sums over the extensions of each \((t-1)\)-set vanish, using constants at level zero. The one-step inclusion and summation calculation gives these formulas at every represented level \(0\le t\le\min(a,\allowbreak n-a)\) (by Lemma \ref{stmt:F.1}).
At order nine the five signed values for \(a=4\) are
\[
 25/81,\quad -152/243,\quad 29/27,\quad -4/3,\quad 1 .
\]
Diagonalizing the two copies in \eqref{eq:J.1} weights squared entries of \(W_4\) by products of these signed values. The smallest product is \(-116/81\). For the squared singular values \(\lambda\) of \(W\), \(\|W_a\|_F^2=h_a(\lambda)\), the complete homogeneous polynomial of degree \(a\). Consequently
\[
 -H_8(W)\le \frac{a_{n,8}}{70}\frac{116}{81}h_4(\lambda).
\]
This inequality uses only the two zero margins.

\end{proof}

\subsection{A quadratic form for degrees five through eight}\label{sec:J.2}

\begin{lemma}[Coupled harmonic prices]\label{stmt:J.2}

For real centered $W$ and represented splits $a+b\le n$, \eqref{eq:J.2} and the budgets \eqref{eq:J.3} hold. For $n\in\{8,\allowbreak 9\}$, use the four splits specified below. Any nonnegative rational prices satisfying all the positive-semidefinite conditions \eqref{eq:J.4} give the joint one-sided floor \eqref{eq:J.5}. The listed rational choices satisfy those conditions by exact principal-minor verification.

\end{lemma}

\begin{proof}

Fix an orthonormal basis in each underlying harmonic space \(\mathcal H_t\). Lift it to the \(a\)-sets, normalize that lift, then apply \(X_a/\sqrt{g_{a,t}}\) to get an isometry \(U_{a,t}\) into \(\operatorname{Sym}^a V\). The represented Gram eigenvalues used here are positive. For a rectangular split, \(X_aD_{ab}X_b^{\mathsf T}\) sends the isometric copy of \(\mathcal H_t\) at level \(b\) to its copy at level \(a\) by the scalar
\[
 l_{ab,t}=(-1)^t
 \sqrt{g_{a,t}g_{b,t}\binom{n-a-t}{b-t}\binom{n-b-t}{a-t}} .
\]
Indeed disjointness on unnormalized harmonic lifts has scalar \((-1)^t\binom{n-a-t}{b-t}\). The transpose gives the second binomial and normalization preserves the sign. With the same basis of \(\mathcal H_t\) for every \(a\), define the blocks and write the contraction as
\begin{equation}
Y_{a,ts}=r^a U_{a,t}^{\mathsf T} W_a U_{a,s},\qquad
 r^{a+b}H_{a+b}(W)=
 \frac{a_{n,a+b}}{\binom{a+b}{a}}\sum_{t,s} l_{ab,t}l_{ab,s}
             \langle Y_{a,ts},Y_{b,ts}\rangle_F .
\label{eq:J.2}
\end{equation}
The sum in \eqref{eq:J.2} runs over all ordered pairs of common levels. It follows by substitution into \eqref{eq:J.1}.

Use the splits \((2,\allowbreak 3),\allowbreak (3,\allowbreak 3),\allowbreak (3,\allowbreak 4),\allowbreak (4,\allowbreak 4)\) for degrees \(5,\allowbreak 6,\allowbreak 7,\allowbreak 8\). At fixed \(t,\allowbreak s\), \eqref{eq:J.2} is a tridiagonal form in the three blocks at \(a=2,\allowbreak 3,\allowbreak 4\), omitting nonexistent levels. Write \(K_{ts}\) for its real symmetric coefficient matrix. Its diagonal is zero at \(a=2\) and \(a_{n,2a}l_{aa,t}l_{aa,s}/\binom{2a}{a}\) at \(a=3,\allowbreak 4\). Its off-diagonal entry at adjacent \(a,\allowbreak b\) is \(a_{n,a+b}l_{ab,t}l_{ab,s}/(2\binom{a+b}{a})\).

For a Gram matrix \(G=WW^{\mathsf T}\) or \(W^{\mathsf T}W\), the marked sums are
\[
 Z_{a,j}(G)=\sum_{|I|=|J|=a}\binom{|I\cap J|}{j}\operatorname{per}G[I,J].
\]
The intersection kernel factors through incidence with \(j\)-sets. After centering its eigenvalue at level \(t\le j\) is
\[
 w_{a,j,t}=g_{a,t}\binom{a-t}{j-t}\binom{n-j-t}{a-j},
\]
and it vanishes for \(j<t\). Thus \(Z_{a,j}(G)\) is the sum of these nonnegative eigenvalues times \(\operatorname{tr}(U_{a,t}^{\mathsf T}G^{\otimes a}U_{a,t})\). Put \(w_{a,*,t}=1\) and use \(h_a(\lambda)\) for the additional budget (by Lemma \ref{stmt:H.2}).
Let \(z_{a,j}\) bound the corresponding marked sum on both sides, and \(z_{a,*}\ge h_a(\lambda)\). Bessel's inequality applied first to the columns of a block row and then to the rows of a block column gives
\begin{equation}
\sum_{t,s}\frac{w_{a,j,t}+w_{a,j,s}}{2}\|Y_{a,ts}\|_F^2
 \le r^{2a} z_{a,j}.
\label{eq:J.3}
\end{equation}
For \(j=*\) this is the ordinary squared Frobenius norm bound. Choose nonnegative rational coefficients \(p_{a,j}\) such that for every \(t,\allowbreak s\)
\begin{equation}
K_{ts}+\operatorname{diag}_{a}
   \left(\sum_j p_{a,j}(w_{a,j,t}+w_{a,j,s})/2\right)\succeq0.
\label{eq:J.4}
\end{equation}
Applying \eqref{eq:J.4} to each matrix entry in the common harmonic bases, summing, and using \eqref{eq:J.3} proves
\begin{equation}
\sum_{k=5}^8 r^kH_k(W)\ \ge\ -\sum_{a=2}^4 r^{2a} b_a,\qquad
 b_a=\sum_j p_{a,j}z_{a,j}.
\label{eq:J.5}
\end{equation}
In particular the shared three-slot and four-slot terms can be used with their actual signs before summing the degree bounds.

The rational prices are \path{PRICE_NUMERATORS[8]} and \path{PRICE_NUMERATORS[9]}
in the supplement's \href{https://doi.org/\supplementdoi}{near-full-degree bounds},
with every entry divided by 1000. Each choice contains groups for
\(a=2,\allowbreak 3,\allowbreak 4\); within each group the marks run from zero to \(a\), followed by \(*\). Floating-point optimization supplied candidates. Their validity follows from \eqref{eq:J.4} in rational arithmetic. Every principal determinant of these tridiagonal matrices of size at most three uses only diagonal entries and squared off-diagonal entries, all rational. The certificate generator checks the leading determinants. The independent verifier evaluates disjointness on literal alternating-pair vectors and checks all nonempty principal determinants. Eight choices at order eight and two at nine give 150 matrices and 590 such determinants.

\end{proof}

\subsection{Bounds on a closed cell}\label{sec:J.3}

\begin{lemma}[Closed-cell budgets]\label{stmt:J.3}

Let $A\in\Omega_n^0$, $n\in\{8,\allowbreak 9\}$, $\operatorname{per}A\le T_n$, $L\le r\le R<1$, and $\ell\le\|W\|_{\rm op}\le H$. The trace test below excludes any cell that fails it. On a remaining cell all the displayed marked and low-degree bounds hold, and either resulting polynomial combined with Lemma \ref{stmt:J.2} may be checked at the radial endpoints.

\end{lemma}

\begin{proof}

The annular proof assumes \(\operatorname{per}A\le T_n\) and \(L\le r\le R\). It partitions \(\ell\le\alpha=\|W\|_{\rm op}\le H\). Since \(W\) has rank at most \(n-1\), the trace requires
\[
 1/R\le H+\sqrt{(n-2)(1-u)},\qquad u=\max(\ell^2,1/(n-1)).
\]
This follows by bounding the sum of the singular values after the largest one by Cauchy--Schwarz. It certifies emptiness of a cell when the displayed inequality fails.

For a nonempty cell the complete homogeneous upper bounds use the trace-constrained majorizer of Lemma \ref{stmt:H.3} of the squared spectrum. Write \(P_j=\operatorname{tr}G^j\), \(\gamma=u^2+(1-u)^2/(n-2)\), \(p_i=G_{ii}\), \(q_i=(G^2)_{ii}\). The selected-line and zero-diagonal bounds give \(\sum p_i^2\le M\) for each side. Each unnormalized line of \(B\) is the orthogonal sum of its line in \(-qQ\) and its line in \(A-U_n\). The latter has zero diagonal and zero sum. Hence every \(p_i\ge q/(nR^2)\). Since \(q_i-p_i^2\ge0\) and \(P_2\ge\gamma\), the exact identity for \(Z_{3,1}\) gives
\[
 Z_{3,1}=P_2/2+P_3-6\sum_i p_i(q_i-p_i^2)
 \ \le\ P_2/2+P_3-\frac{6q}{nR^2}(\gamma-M)_+ .
\]
The remaining marked bounds come from the weighted Gram and complement-split estimates (see Appendices \ref{sec:G} and I).
For clarity the two low-degree floors take the following form. Write \(h=1/n,\allowbreak \ d=2a_{n,3}/3,\allowbreak \ e=3a_{n,4}/2,\allowbreak \ \tau=h/R^2,\allowbreak \ z_0=\tau^2/n+(1-\tau)^2/[n(n-1)]\). Set
\[
 A_2=a_{n,2}/2-dh,\qquad A_4=a_{n,4}(1/8+\max(M,\gamma)/4)+(d-e)M .
\]
Lemmas \ref{stmt:H.1} and I.3 bound \(\sum_{k=2}^4r^kH_k\) below by either \(A_2r^2+(A_4+ez_0)r^4\) or \((A_2+eh^2)r^2+[A_4+e(L^2h^2-hM)]r^4\). At eight and nine \(d\ge2he\) as required by Lemma \ref{stmt:I.3}. At nine the full-degree bound contributes at most \(\sqrt{4/5}\,r^9\) in absolute value. Coupling either low-degree floor with \eqref{eq:J.5} gives a polynomial with positive quadratic coefficient, unrestricted quartic coefficient, and nonpositive coefficients on degrees six, eight and nine. Its derivative divided by \(r^3\) decreases on \(r>0\), so checking both endpoints certifies the full radial interval for that one polynomial (by Lemma \ref{stmt:H.3}).

\end{proof}

\section{The quartic and harmonic form in order seven}\label{sec:K}

This appendix supplies the shared quartic and harmonic form covering all degrees 2--7 for certificate key \textbf{A7} (orders 7) in Section \ref{sec:8.5}. Earlier bounds remain available in their proved ranges. Each lemma specifies whether it holds on the full centered space or requires the zero-diagonal target sublevel. Cell statistics are fixed throughout each closed cell.

\subsection{Expansion and the quartic split}\label{sec:K.1}

In this proof \(n=7,\allowbreak \ h=1/7,\allowbreak \ q=1/6,\allowbreak \ v=hq=1/42,\allowbreak \ d=7!/7^7,\allowbreak \ T=D_7/6^7=103/15552\). Set \(B=A-J/7,\allowbreak \ X=A-U_7,\allowbreak \ u=\|B\|_F^2,\allowbreak \ S=\|X\|_F^2=u-q,\allowbreak \ r=\sqrt u\). Let \(a_{7,k}=7^k(7-k)!/7!\) and \(H_k(B)=a_{7,k}\sigma_k(B)\), where \(\sigma_k\) sums the permanents of all \(k\)-by-\(k\) submatrices. Completing the other entries against \(J/7\) gives
\[
 \operatorname{per}A/d=1+\sum_{k=2}^7 H_k(B).
\]
We assign a fraction \(f\) of \(H_4\) to the harmonic form for degrees five through seven. The exact low-degree identities, with \(b_i,\allowbreak b'_j\) the squared norms of the rows and columns of \(B\), give
\[
\begin{aligned}
 H_2&=a_{7,2}u/2,& H_3&=(2a_{7,3}/3)\sum B_{ij}^3,\\
 H_4/a_{7,4}&=u^2/8+\|BB^\top\|_F^2/4
       -\tfrac34\big(\sum b_i^2+\sum {b'_j}^2\big)
       +\tfrac32\sum B_{ij}^4 .
\end{aligned}
\]
The rows and columns of \(B\) and \(X\) sum to zero (by Lemmas \ref{stmt:C.2}--\ref{stmt:C.4}).

\subsection{Two linked moment bounds}\label{sec:K.2}

\begin{lemma}[Linked moments and the quartic floor]\label{stmt:K.1}

Let $A\in\Omega_7^0$, $0\le f\le1$, $0\le k\le1$, with the notation of K.1. Then \eqref{eq:K.1}--\eqref{eq:K.2} hold. If $w\ge2qe\ge0$, \eqref{eq:K.3} is a lower bound for $H_2+H_3+(1-f)H_4$. No sublevel assumption is needed.

\end{lemma}

\begin{proof}

Write \(G=BB^\top/u\) or \(B^\top B/u\), \(p_i=G_{ii}\), and \(P_j=\operatorname{tr}(G^j)\), so \(P_1=1\). Both Gram matrices have the same power sums. For either one,
\begin{equation}
P_2\ \ge\ q+\tfrac75\left(\sum_i p_i^2-h\right).
\label{eq:K.1}
\end{equation}
Indeed, let \(Q_0=I-J/7,\allowbreak \ D=G-qQ_0,\allowbreak \ \xi=\operatorname{diag}D\). Then \(\sum \xi_i=0\), \(\|D\|_F^2=P_2-q\), and
\(\|Q_0\operatorname{diag}(\xi)Q_0\|_F^2=(5/7)\|\xi\|^2\) by expanding the two projections. Its inner product with \(D\) is \(\|\xi\|^2\). Cauchy--Schwarz proves \eqref{eq:K.1}, including \(\xi=0\).

Let \(t_i=\sum_j X_{ij}^2,\allowbreak \ w_j=\sum_i X_{ij}^2\), \(x=(\sum t_i^2+\sum w_j^2)/2\). Put \(y=(x-S^2/7)/u^2\). Since \(b_i=v+t_i\) and \(b'_j=v+w_j\), the average of the row and column values of \(\sum p_i^2\) is \(h+y\). Thus \(y\ge0\) and \(P_2\ge q+7y/5\).

For each \(i,\allowbreak j\), let \(E_i\) and \(E_j\) project onto \(Q_0 e_i\) and \(Q_0 e_j\). Their defining vectors have squared length \(6/7\). Expand \(\|(I-E_i)X(I-E_j)\|_F^2\ge0\), using \(Q_0XQ_0=X\). This gives
\begin{equation}
t_i+w_j\le \tfrac67S+\tfrac76 X_{ij}^2,\qquad
 x\le \tfrac37 S^2+\tfrac7{12}\sum_{ij}X_{ij}^4.
\label{eq:K.2}
\end{equation}
The second inequality follows by multiplying the first by \(X_{ij}^2/2\) and summing. It controls the two line losses by the same fourth powers that occur positively in \(H_4\).

Set \(a=(1-f)a_{7,4},\allowbreak \ c=3a/2,\allowbreak \ b=2a_{7,3}/3,\allowbreak \ w=b+4cv\). For \(0\le k\le1\) apply \eqref{eq:K.2} to the fraction \(k\) of the negative term \(-cx\). The remaining coefficient of \(\sum X_{ij}^4\) is \(e=c(1-7k/12)\). In each row of \(X\) the six off-diagonal entries have sum zero, squared sum \(t\), and lower bound \(-q\). For each entry \(z\),
\[
 (z+q)(z-t)^2[\,w+e(z+2t-q)\,]\ge0 .
\]
The prices used below satisfy \(w\ge2qe\ge0\). Subtracting this polynomial from \(wz^3+ez^4\) leaves a quadratic. Its row sum is determined by the mass, mean and second moment. The two-point law at \(-q,\allowbreak t\) with mass six and mean zero has squared sum \(6qt=t\) and makes the subtracted nonnegative polynomial vanish. Thus the row sum of \(wz^3+ez^4\) is at least \(w(t^2-qt)+e(t^3-qt^2+q^2t)\). The formula also holds at \(t=0\). Apply it to both orientations and average. The mean of the two line sums of cubes of the energies is at least \(2Sx/7-S^3/49\), by summing \(t_i(t_i-S/7)^2\) and the corresponding column expression.

Writing \(C_3=42v^3-7h^3,\allowbreak \ C_4=42v^4+7h^4\), the resulting lower bound for \(H_2+H_3+(1-f)H_4\) is
\begin{equation}
\begin{aligned}
 L(u,y,P_2)={}&a_{7,2}u/2+b(C_3+3vS)
   +a u^2(1/8+P_2/4)+c(C_4+6v^2S-7v^2-2vS)\\
 &+w(x-qS)+e(2Sx/7-S^3/49-qx+q^2S)\\
 &-c\big[(1-k)x+3k S^2/7\big],\qquad x=S^2/7+yu^2.                 \end{aligned}
\label{eq:K.3}
\end{equation}
Indeed \(B_{ii}=-h\), \(B_{ij}=X_{ij}+v\) for \(i\ne j\). These substitutions account for the constants and for \(4cv\sum X_{ij}^3\). Formula \eqref{eq:K.3} retains the dependence on line variance and Gram purity throughout.

\end{proof}

\subsection{The harmonic form and its scalar component}\label{sec:K.3}

\begin{lemma}[Harmonic quartic share]\label{stmt:K.2}

For real centered $7\times7$ matrix $B$, the scalar identity \eqref{eq:K.4} holds. Each rational price row below makes the harmonic forms positive definite. Thus \eqref{eq:K.5} bounds $fH_4+H_5+H_6+H_7$ from below whenever $b_a$ bounds the corresponding marked budgets. The result is valid at arbitrary rank.

\end{lemma}

\begin{proof}

For \(a_0=2,\allowbreak 3,\allowbreak 4\), let \(N_{a_0}[I,\allowbreak J]=\operatorname{per} B[I,\allowbreak J]\). If \(D_{ab}\) is disjointness between \(a\)-sets and \(b\)-sets, then \(\binom{a+b}{a}\sigma_{a+b}(B)=\langle N_a,\allowbreak D_{ab}N_bD_{ab}^{\top}\rangle\). Each matching has precisely that many ordered splits. Center the squarefree symmetric tensors on the hyperplane \(\mathbf1^\perp\), decompose the subset spaces into harmonic levels, and use a common orthonormal basis of level \(t\) at every represented degree. Call the resulting blocks of \(\operatorname{Sym}^a B\) between levels \(s,\allowbreak t\) \(Y_{a,ts}\). For reference the centered subset Gram eigenvalues at the represented levels, starting at zero, are
\[
 (1/7,2/7,1),\qquad (4/49,13/49,4/7,1),\qquad
 (39/343,94/343,27/49,6/7)
\]
at \(a=2,\allowbreak 3,\allowbreak 4\), respectively. Denote them by \(g_{a,t}\). The scalar of centered rectangular disjointness between the isometric copies of level \(t\) is
\[
 l_{ab,t}=(-1)^t\sqrt{g_{a,t}g_{b,t}
               \binom{7-a-t}{b-t}\binom{7-b-t}{a-t}} .
\]
Consequently \(H_{a+b}=(a_{7,a+b}/\binom{a+b}{a})\sum_{t,s} l_{ab,t}l_{ab,s}\langle Y_{a,ts},\allowbreak Y_{b,ts}\rangle\). The lifts, disjointness normalization, and Bessel bounds are given by the general identities \eqref{eq:J.2}--\eqref{eq:J.3}.
Use the splits \((2,\allowbreak 2),\allowbreak (2,\allowbreak 3),\allowbreak (3,\allowbreak 3),\allowbreak (3,\allowbreak 4)\) for \(fH_4,\allowbreak H_5,\allowbreak H_6,\allowbreak H_7\). At a pair \(t,\allowbreak s\) the resulting form \(K_{ts}\) in \(Y_2,\allowbreak Y_3,\allowbreak Y_4\) is tridiagonal, with the coefficients just displayed on the diagonal and half the corresponding coefficients off diagonal. In degree two the trivial tensor is \(\pm Q_0/\sqrt6\) under the matrix identification of symmetric two-tensors. This follows by summing the distinct pairs of \(Q_0e_i\) and using \(\sum_iQ_0e_i=0\). Therefore
\begin{equation}
Y_{2,00}=\operatorname{tr}(BB^\top)/6=u/6.
\label{eq:K.4}
\end{equation}

For \(W=B/r\), define \(Z_{a,j}(G)=\sum_{I,J}\binom{|I\cap J|}{j}\operatorname{per}G[I,\allowbreak J]\), with \(|I|=|J|=a\). The price of this mark adds \((m_{a,j,t}+m_{a,j,s})/2\) times its coefficient to the \(a\)-diagonal, where \(m_{a,j,t}=g_{a,t}\binom{a-t}{j-t}\binom{7-j-t}{a-j}\) for \(t\le j\), zero otherwise. A price on \(h_a\), the complete homogeneous polynomial of the squared singular values of \(W\), adds its coefficient on every \(a\)-diagonal. By Bessel's inequality the total charge is bounded by \(u^a\) times the corresponding upper bound on the mark averaged over the row and column Grams, or by \(u^a h_a\) for the unmarked price.

The following integers have common denominator 1000. The column \(\rho\) is subtracted from the two-slot diagonal only at \(t=s=0\).

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrlll@{}}
\toprule
\(1000 f\) & \(1000\rho\) & \(Z_{2,1},\allowbreak h_2\) & \(Z_{3,1},\allowbreak Z_{3,2},\allowbreak Z_{3,3},\allowbreak h_3\) & \(Z_{4,4},\allowbreak h_4\) \\
\midrule
50 & 604 & 292, 79 & 97, 0, 0, 2044 & 2946, 1 \\
0 & 102 & 33, 68 & 0, 2040, 320, 1 & 3143, 1 \\
0 & 182 & 0, 199 & 399, 0, 0, 1936 & 3477, 1 \\
0 & 392 & 201, 93 & 0, 825, 1626, 1 & 3214, 1 \\
\bottomrule
\end{tabular}
\end{center}

Every resulting matrix is positive definite. To check this, multiply diagonal entries and subtract the squared edges times the remaining diagonal for each principal submatrix. At most three consecutive slots occur. The squared edges are rational. Independent literal disjoint-set actions give 216 positive principal minors in 40 matrices, with smallest determinant \(640049862481/529420500000000\). The cases \(s<t\) follow by interchange. If \(b_a\) is the sum of that row's prices times upper bounds for its masses at slot \(a\), \eqref{eq:K.4} and the positive forms give
\begin{equation}
fH_4+H_5+H_6+H_7\ge \rho u^2/36-u^2b_2-u^3b_3-u^4b_4.
\label{eq:K.5}
\end{equation}
Exploratory fitting supplied the prices. Only the rational table and the determinant inequalities enter the proof.

\end{proof}

\subsection{Bounds used on each closed cell}\label{sec:K.4}

\begin{lemma}[Order-seven cell bounds]\label{stmt:K.3}

Let $A\in\Omega_7^0$ lie on the target sublevel and in the closed radial and spectral cell below. The trace exclusions, moment bounds, and all eight marked-budget bounds hold simultaneously. On each retained $P_2$ interval, Lemmas \ref{stmt:K.1} and K.2 together with the stated line-variance breakpoints and Bernstein coefficients certify the entire cell.

\end{lemma}

\begin{proof}

Assume \(\operatorname{per} A\le T\), \(\ell_r\le r\le R\), and \(\ell\le\alpha=\|W\|_{\rm op}\le H\). Write \(m=\max(q,\allowbreak \ell^2)\). The squared singular values \(\lambda_i\) have sum one, with six slots including zeros. Hence \(P_2\ge m^2+(1-m)^2/5\). Their square roots sum to at least \(1/r\) by \(\operatorname{tr}B=-1\). The maximum of \(\alpha+\sqrt{5(1-\alpha^2)}\) on the possible interval occurs at its left endpoint restricted to \(\alpha\ge1/\sqrt6\). This excludes some cells. For upper bounds on \(P_j\), take the successive differences of upper bounds on the decreasing prefix sums. For prefixes one and two use
\[
 \min\{iH^2,\,1-(1/R-\min(\sqrt2,H+\sqrt{1-m}))_+^2/4\}.
\]
Indeed the first two singular values sum to at most the inner minimum, and the remaining four must carry the trace shortfall. For \(i=3,\allowbreak \ldots,\allowbreak 6\) use \(\min(1,\allowbreak iH^2)\). The sorted differences majorize the true spectrum, so their power sums bound \(P_j\). Square roots in upper bounds are rounded outwards as in the majorization argument of Lemma \ref{stmt:H.3}.
For each side use the established selected-line bound \(M_{\ell_r,R}\) for \(\sum p_i^2\). To recall its inputs, the largest \(j\) line energies of \(X\) have sum at most \(\log(T/[d_{7-j}G(6)^j])/(1/2+1/18)\), \(1\le j\le6\), where \(d_m=m!/m^m\) and \(G(6)=(5/6)^5\). Adding \(jv\) and dividing by \(\ell_r^2\) bounds the corresponding prefix for normalized \(B\)-line energies. Concavifying the resulting prefix bounds gives a majorizing probability vector. Its squared norm bounds \(\sum p_i^2\). The implementation also takes the smaller orthogonal line bound \(1/7+(5/7)(1-q/R^2)^2\). All uses of these selected-line bounds are within the target sublevel (see Appendices \ref{sec:B} and H).
Subdivide the range of \(P_2\) into closed intervals \([g_-,\allowbreak g_+]\) as needed. Set \(M=\min(M_{\ell_r,R},\allowbreak h+5(g_+-q)/7)\), using \eqref{eq:K.1}. Both line fourth moments are at most \(M\). The polynomial \eqref{eq:K.3} uses \(0\le y\le M-h\) and \(P_2\ge\max(g_-,\allowbreak q+7y/5)\). On the same cell use the smaller of these power bounds and \(P_3\le H^2 g_+\), \(P_4\le\min(H^4g_+,\allowbreak g_+^2)\). Newton's recurrence \(j h_j=\sum_{i=1}^j P_i h_{j-i}\) has nonnegative coefficients.

The eight masses in the table use the following bounds, with the indicated upper powers and \(h_a\).

\begin{itemize}
\item \(Z_{2,1}=2\sum p_i^2\le2M\).
\item Write \(q_i=(G^2)_{ii}\). Then \(Z_{3,1}=P_2/2+P_3-6\sum_i p_i(q_i-p_i^2)\). Each \(p_i\ge v/R^2\) because \(b_i=v+t_i\). Since \(q_i\ge p_i^2\), the subtraction is at least \(6v(g_--M)_+/R^2\).
\item With centered Gram vectors \(g_i\), the marked expression for \(Z_{3,2}\) is at most \(6\sum_{i<j}p_ip_j\|g_i+g_j\|^2\), by contractivity of symmetrization. The sum without the factor six is \(z-2\sum p_i^3+p^\top Gp\), \(z=\sum p_i^2\). Here \(\sum p_i^3\ge z^2\) and \(p^\top Gp\le H^2(z-h)\). Thus \(Z_{3,2}\le6[(1+H^2)z_*-2z_*^2-H^2h]\), \(z_*=\min(M,\allowbreak (1+H^2)/4)\).
\item \(Z_{a,a}\le (7)_a h_a/7^a\) at \(a=3,\allowbreak 4\). For a proper complex Gaussian vector of covariance \(G\), the expected elementary symmetric polynomial of the squared coordinates is \(Z_{a,a}\). Apply Maclaurin pointwise and use the moment \(a!h_a\) of its squared norm.
\end{itemize}

The verifier uses the four price rows in Appendix \ref{sec:K.3}, each paired with
$k\in\{0,\allowbreak 29/40\}$ in \eqref{eq:K.3}. For each fixed pair, it combines \eqref{eq:K.3} and
\eqref{eq:K.5}, checks the endpoints and any breakpoint in the line-variance
parameter, and applies the Bernstein test \eqref{eq:8.12} over the radial interval.
A cell is accepted when one such pair certifies a strict excess over the
target throughout the cell.

The marked tensor identities and the Gaussian moment normalization have
separate derivations and tests in Appendices \ref{sec:G}--\ref{sec:I}.

\end{proof}

\section*{Acknowledgments}

The proofs in this paper were developed by OpenAI's GPT models (Sol and Astra) and Anthropic's Claude Fable models under the author's guidance. The author has reviewed the resulting proof arguments. The author takes full responsibility for the contents of this paper.

\begingroup

\hypersetup{urlcolor=referenceblue}

\endgroup

\end{document}